\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Every d-Dimensional Polytope with at Most d+2 Facet Directions Satisfies Hadwiger's (1957) Illumination Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\E}{\mathbb E}

\title[Illumination with at most $d+2$ facet directions]{Every $d$-Dimensional Polytope with at Most $d+2$ Facet Directions Satisfies Hadwiger's (1957) Illumination Conjecture}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25724870}{December 28, 2026, 18:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WGNQP.XFDPW}{mathpreprints.org/WGNQP.XFDPW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture asks whether the boundary of every $d$-dimensional convex body can be illuminated by at most $2^d$ directions, with equality precisely for parallelotopes. We prove this conjecture, including its equality statement, for every real $d$-polytope ($d\ge1$) with at most $d+2$ facet directions (counting parallel facets once; allowing up to $2d+4$ facets), using one vector in each of $2^d-1$ open orthants for every nonparallelotope. Under full coordinate range (each coordinate attaining $0$ and $1$), we settle the conjecture for common-value positively weighted disjoint block-sum cube sections, determine the exact illumination number $b+\nu$ of a single positively weighted hyperplane section, split locally simple three-level polytopes with parallel facet mates into products of segments and such sections, and prove the conjecture for compact convex constraints on positively weighted disjoint block sums (normalized to maximum weight $1$ per block) inside the block-sum image whenever the constraint contains a translated unit cube. For a surjective linear map $A\colon\R^d\to\R^r$ and a compact convex body $Y\subset\R^r$ containing a common translate $c+Z_B$ of every column-basis box ($c\in A(\intr C)$), $K=C\cap A^{-1}(Y)$ satisfies $I(K)\le 2^d$ with equality precisely for axis-parallel boxes, face-omission savings under additional image or shifted-box hypotheses, exact equality $I(K)=\tau(K)$ under doubled basis boxes (versus exponential separation below factor two), and sharp rank-one bounds $I(K)\le(d+1)\tau(K)$ in general and $I(K)\le(1+d/(d+2))\tau(K)$ when $c=0$ or $Y\subseteq A(C)$. Beyond $d+2$ facet directions, for full-range $d$-polytopes cut from a unit cube by three normalized slabs we prove the full conjecture when all $|a_{ij}|\le 2/3+\eta$ (for an absolute $\eta>0$) or $|a_{ij}|<1$ with any two moduli in the same row summing to at most $1$, and prove $I(K)\le 2^d$ when all $|a_{ij}|\le 8/11$ or when in each column the two largest moduli sum to at most $32/25$. For full-range, nonempty-interior polytopes over a $(d-1)$-cube cut by four moving intervals of constant lengths, the full conjecture holds whenever every coordinate spread is at most the shortest length (with separate weighted spread-sum tests for $m\ge4$ intervals); for $m\ge2$ slabs we obtain $I(K)\le 2^d$ when the column sums of absolute values are at most $(1+1/\sqrt{\nu})^2/\max(2,m-1)$ ($\nu=\min(d,m-1)$), derived from a sharp one-sided rounding theorem with optimal bound $(1+1/\sqrt{\nu})^2$ on column sums of absolute values. Finally, we prove the full conjecture for every full-range cube section cut by at most three independent linear equations whose nonzero maximal minors share one absolute value (including all totally unimodular matrices with arbitrary real right-hand sides), and hence for every $d$-polytope with $d+3$ facet directions whose normalized height relations have this property, via full-range graph allocation polytopes with at most six vertices, outerplanar underlying graphs, at most five nonintegral totals (or six whose fractional parts are not all equal), or fractional spanning tree packings of weight nine (four when centered). The general conjecture, including for arbitrary polytopes with $d+3$ facet directions, remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WGNQP.XFDPW}{mathpreprints.org/WGNQP.XFDPW} and \href{https://github.com/david44hello/paper_hadwiger_illumination_facet_directions/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 18:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25724870}{doi:10.5281/zenodo.25724870} (latest \href{https://doi.org/10.5281/zenodo.25724869}{25724869}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_facet_directions/tree/v1}{GitHub v1}
\item \textbf{2026-12-29, 00:55 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25733973}{doi:10.5281/zenodo.25733973} \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_facet_directions/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_facet_directions/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $K$ be a real convex body of dimension $d\ge1$, that is, a compact convex
set with nonempty interior in its affine hull $\R^d$. A nonzero vector $v$ is a
\emph{light} that \emph{serves} (or \emph{illuminates}) a boundary point $x\in\partial K$
if $x+sv\in\intr K$ for some $s>0$; all sufficiently small positive steps then
work. Write $I(K)$ for the \emph{illumination number} of $K$, the least number
of directions serving its whole boundary. We always work in the affine hull of
$K$ and count a point once in products. A \emph{parallelotope} (or \emph{box})
is an invertible affine image of the cube $[0,1]^d$; its illumination number is
$2^d$ because distinct corners impose incompatible sign conditions.

Hadwiger's illumination conjecture asserts that $I(K)\le 2^d$ for every
$d$-dimensional convex body $K$, with equality precisely for parallelotopes.
Hadwiger \cite{H} formulated the question in 1957 for coverings by translates
of the interior, Gohberg and Markus \cite{GM} stated the equivalent conjecture
for coverings by smaller positive homothetic copies, and Boltyanski \cite{Bo}
established the equivalence with illumination by directions. Levi \cite{L}
settled dimension two, and Aiger, Har-Peled and \v{Z}u\v{z}i\'c \cite{AHZ}
proved the upper bound $8$ in dimension three. In general dimension, Gorodzha
\cite{Go} proved the sharp bound $2^d$ and its equality characterization for
fractional illumination, while Korsky \cite{Ko} obtained the upper bound
$I(K)\le Cd\,2^d$ for an absolute constant $C$. The general conjecture remains
open.

This paper develops a self-contained cube-section and direction-selection
framework for Hadwiger's conjecture across four main settings: polytopes with
at most $d+2$ facet directions (together with weighted cube sections and
locally simple three-level polytopes whose facets come in parallel pairs),
convex bodies obtained by imposing a general convex constraint on linear
measurements of a cube, broad classes of polytopes with $d+3$ or more facet
directions via three slabs, moving intervals, and sharp one-sided rounding, and
graph allocation polytopes together with cube sections cut by at most three
totally unimodular equations.

\subsection*{Polytopes with at most $d+2$ facet directions}
For a $d$-polytope $K$, we count one \emph{facet direction} per class of
parallel facet hyperplanes. Each class can have one or two facets, so a
polytope with at most $d+2$ facet directions may have as many as $2d+4$
individual facets (the converse inference from the raw facet count fails).
This finite-direction hypothesis is distinct from the primitive polytopes treated
by Ivanov \cite{Iv}, where omitting any defining facet makes the intersection
unbounded (for instance, cutting one corner off a cube preserves boundedness
upon removing the extra plane yet uses only $d+1$ facet directions), and it
prescribes no retained cube corners as in Schejter \cite{S}. Our first theorem assumes no central symmetry,
no bound on vertex levels, and no simplicity.

\begin{theorem}\label{thm:main}
If $K$ is a real polytope of dimension $d\ge1$ with at most
$d+2$ facet directions,
then $I(K)\le 2^d$, with equality exactly for parallelotopes.
\end{theorem}

Choose one affine height (an affine functional constant on each facet in that
class, normalized to range $[0,1]$ on $K$) for each facet direction. Choose
$d$ of the heights as coordinates so that the absolute determinant
of their linear parts is maximal, and write $x$ for these coordinates.
A vector is \emph{strictly inward} at a corner $v\in\{0,1\}^d$ of the unit cube
if its $i$th entry is positive when $v_i=0$ and negative when $v_i=1$.
If $K$ is not a parallelotope we prove the following stronger
form of Theorem~\ref{thm:main}: among the corners of the $x$-cube,
omit any one with greatest excess of a remaining height beyond
$[0,1]$, maximizing over the corners and remaining heights.
One vector strictly inward at each other cube corner can be
chosen so that together they illuminate $K$.

\subsection*{Weighted block sections, hyperplane matchings, and local splitting}
Our next theorem allows arbitrarily many equations on disjoint blocks. Partition
$m$ coordinates into $g\ge1$ nonempty blocks $J$. Let $K$ be the
section of $[0,1]^m$ given by requiring a common value of the
affine functions
\[
 t_J(x)=b_J+\sum_{i\in J} a_i x_i
 \qquad (a_i>0,\ b_J\in\R).
\]
We assume that each coordinate attains both endpoints $0$ and $1$ on this
section. In particular $K$ meets the open cube, by averaging
witnesses for the endpoints.

\begin{theorem}\label{thm:blocks}
For the common-value section above, $d=\dim K=m-g+1$ and
$I(K)\le 2^d$, with equality exactly for parallelotopes.
\end{theorem}

Two points of $K$ are \emph{antipodal} if they lie on opposite parallel
supporting hyperplanes of $K$. For an exact count, consider a single hyperplane equation
$\sum_{i=1}^m a_i x_i=c$ in the unit cube $[0,1]^m$, with $m\ge2$,
$a_i>0$, and each coordinate attaining both endpoints on the
section. Let $b$ count the binary points on the hyperplane.
Keep the edges of the cube whose endpoints lie strictly on
opposite sides of the hyperplane, and let $\nu$ be the maximum number of such
edges with pairwise disjoint endpoints.

\begin{theorem}\label{thm:one}
The illumination number of this hyperplane section is $b+\nu$.
It has $b+\nu$ pairwise antipodal vertices. These illumination
numbers multiply in products of such sections and segments.
\end{theorem}

Call a polytope \emph{three-level} if every facet height (an affine functional
constant on a facet and ranging over $[0,1]$ on $K$) takes at most three
distinct values on its vertices. A facet has a \emph{parallel mate} if its
parallelism class contains a second opposite facet. A vertex is
\emph{simple} if it belongs to exactly $d$ facets in dimension $d$. Only the
following local splitting result assumes a bound on vertex levels.

\begin{theorem}\label{thm:simple}
Let $K$ be a three-level polytope of dimension $d\ge1$ with
a parallel mate for every facet. Suppose some vertex and all
its edge neighbors are simple. Then $K$ is affinely a product
of segments and sections as in Theorem~\ref{thm:one}. In particular
$I(K)\le 2^d$, with equality precisely for parallelotopes.
If every vertex is simple, the section factors can be taken
in the form
\[
 \sum_{i=1}^m x_i=k+\theta,\qquad
 m\ge3,\quad 1\le k\le m-2,\quad k\in\mathbb Z,\quad 0<\theta<1.
\]
Each such factor has illumination number
$\min\{\binom{m}{k},\binom{m}{k+1}\}$.
\end{theorem}

We also obtain a direct orthant-rounding theorem when disjoint block sums vary
over a curved convex body. Partition $\{1,\ldots,d\}$ ($d\ge1$) into nonempty
blocks $J\in\mathcal{J}$ as above, with positive weights $a_i>0$ satisfying
$\max_{i\in J}a_i=1$ in each block, and write
\[
 T(x)=\Big(\sum_{i\in J}a_i x_i\Big)_{J\in\mathcal{J}},\qquad
 Q=T([0,1]^d).
\]

\begin{theorem}\label{thm:curves}
Let $Y\subseteq Q$ be compact and convex and contain a translate
of the axis-parallel unit cube in the block coordinates. Then the convex body
\[
 K=[0,1]^d\cap T^{-1}(Y)
\]
satisfies $I(K)\le2^d$, with equality precisely when $Y=Q$.
If $Y\ne Q$, all but one of the open coordinate orthants suffice
with one suitable light in each.
\end{theorem}

\subsection*{Convex constraints on general linear measurements of a cube}
Our second group of results replaces disjoint block sums by an arbitrary
surjective linear measurement map $A\colon\R^d\to\R^r$, without assuming
symmetry, polyhedrality, or proximity to the cube in Banach--Mazur distance
(compare Livshyts and Tikhomirov \cite{LT}). Let $1\le r\le d$, let
$C=[-1/2,1/2]^d$ be the centered unit cube, and let $a_1,\ldots,a_d\in\R^r$ be
the columns of $A$. For each index set $B\subseteq\{1,\ldots,d\}$ forming a
column basis of $A$, put
\[
 Z_B=\Big\{\sum_{i\in B}t_i a_i:\ |t_i|\le 1/2\Big\}.
\]
Let $Y\subset\R^r$ be a compact convex body and set
$K=C\cap A^{-1}(Y)$. Throughout this setting we assume that there is a common
translation vector $c\in A(\intr C)$ (so $c$ has an open cube preimage) such that
the same translation of every basis box lies in $Y$:
\begin{equation}\label{eq:base}
 c+Z_B\subseteq Y\qquad\text{for every column basis }B.
\end{equation}
Thus any preimage of $c$ in $\intr C$ lies in $\intr K$. A light $D$ is
\emph{inward} at a corner $b$ of $C$ if $b_iD_i<0$ for every $i$. On any face
$H$ of $C$, a coordinate is \emph{fixed} if it is constant (equal to $1/2$ or
$-1/2$) on $H$ and \emph{free} otherwise. A corner of $C$ not belonging to $K$
is called a \emph{missing corner}.

\begin{theorem}\label{thm:omit}
Under \eqref{eq:base} one inward light at each cube corner suffices
to illuminate $K$. Moreover, $I(K)=2^d$ if and only if $K$ is
an axis-parallel box. Let $H$ be a nonempty face of $C$ disjoint
from $K$. If for each coordinate $i$ fixed on $H$ both
$c+a_i/2$ and $c-a_i/2$ belong to $A(C)$, we can illuminate $K$
by choosing one inward light at each corner outside $H$.
The lights may depend on $H$. Thus
\[
 I(K)\le 2^d-2^{\dim H}.
\]
In particular, if $c=0$ or $Y\subseteq A(C)$, the conclusion
holds for every such $H$, and $I(K)=2^d$ exactly when $K=C$.
\end{theorem}

Since every parallelotope needs $2^d$ lights, Theorem~\ref{thm:omit} also
implies that every parallelotope arising under \eqref{eq:base} is
axis-parallel. For arbitrary translations the equality case can be a proper
axis-parallel box: in dimension one, with $A$ the identity and $Y=c+C$ for
$0<c<1/2$, the intersection $K$ is a proper segment needing two lights.

For a set $X\subseteq C$, let $\tau(X)$ be the minimum number
of corners of $C$ meeting every face of $C$ that meets $X$, including
$C$ itself among its faces. The chosen corners need not belong to $X$.
We always have $\tau(K)\le I(K)$ by the fixed coordinate signs.

\begin{theorem}\label{thm:exact}
Suppose $c+2Z_B\subseteq Y$ for every column basis $B$. Then
\[
 I(K)=\tau(K).
\]
In particular $I(K)<2^d$ if $K\ne C$. For comparison, for every $1\le\lambda<2$
and every rank $r\ge1$ there are examples with $d=2r$, $c=0$,
and $\lambda Z_B\subseteq Y$ for all $B$ for which
$I(K)=3^r$ and $\tau(K)=2^r$.
\end{theorem}

\begin{theorem}\label{thm:ratio}
In rank one under \eqref{eq:base}, $I(K)\le(d+1)\tau(K)$.
If $c=0$ or $Y\subseteq A(C)$, then
\[
 I(K)\le \left(1+\frac{d}{d+2}\right)\tau(K).
\]
For each $1\le\lambda<2$, even assuming $c+\lambda Z_B\subseteq Y$
for all $B$, the first bound is attained in every dimension and
the second bound is attained in every even dimension.
Indeed, in the second case there are centered ($c=0$) examples in
dimension $2m$ with ratio $I(K)/\tau(K)=2-1/(m+1)$ for every $m\ge1$.
Their products give ratios tending to $2^r$ for every fixed rank $r$.
\end{theorem}

\begin{corollary}\label{cor:small}
Under the doubled hypothesis of Theorem~\ref{thm:exact}, let $r\le2$.
Count the corners belonging to $K$ by $N$. Among the cube edges
meeting $K$ with neither endpoint in $K$, let $\nu_{\mathrm{edge}}$ be the
maximum number with pairwise disjoint endpoints. Then $I(K)=N+\nu_{\mathrm{edge}}$,
with $\nu_{\mathrm{edge}}=0$ for $r=1$. There are $N+\nu_{\mathrm{edge}}$
pairwise antipodal points in $K$. Illumination numbers multiply for products
of bodies satisfying these hypotheses.
\end{corollary}

For simultaneous savings without doubling we obtain the following intermediate
criterion. Write $v^i$ for the corner obtained by flipping coordinate $i$ at $v$.

\begin{theorem}\label{thm:many}
Under \eqref{eq:base} let $S$ be a set of missing corners of $C$, and for
$v\in S$ put $J_v=\{i:v^i\in S\}$. Suppose the face through
$v$ free on $J_v$ and fixed elsewhere misses $K$ for every
$v\in S$. Suppose also that for every $v\in S$, every column basis $B$,
and every $j\in B\setminus J_v$,
\[
 c+2v_j a_j+\sum_{i\in B\cap J_v}u_i a_i\in Y
 \qquad\text{whenever } |u_i|\le 1/2.
\]
Then one light inward at each corner outside $S$ suffices.
In particular, if $c\pm a_i\in Y$ for all $i$, any set of
pairwise nonadjacent missing corners can be omitted, giving
a saving of at least half the missing corners, rounded up.
\end{theorem}

For example, the face condition holds for any union of missing faces whose
corner sets have pairwise cube-graph distance at least two. Section~\ref{sec:equality}
also records a matrix test for \eqref{eq:base}, and Section~\ref{sec:exact}
gives a version of the exact count for restricted target subsets together with
a three-dimensional counterexample for arbitrary subsets.

\subsection*{Polytopes with $d+3$ facet directions and more}
Write Hadwiger's full statement as
\begin{equation*}
 I(K)\le 2^d,\qquad I(K)=2^d\ \Longleftrightarrow\
 K\text{ is a parallelotope}.
 \tag{H}\label{H}
\end{equation*}
\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.49\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
Polytopes & Result & Source\\
\midrule
\multicolumn{3}{@{}l}{\emph{At most $d+2$ facet directions}}\\
at most $d+2$ facet directions & \eqref{H} & Theorem~\ref{thm:main}\\
\midrule
\multicolumn{3}{@{}l}{\emph{$d+3$ facet directions: a cube cut by three slabs}}\\
all $|a_{ij}|\le 2/3+\eta$, for an absolute $\eta>0$ & \eqref{H}, $2^d-1$ suffice if $K\ne C$ & Theorem~\ref{V:strict}(i)\\
all $|a_{ij}|<1$, and $|a_{ij}|+|a_{ik}|\le1$ for $j\ne k$ & \eqref{H}, $2^d-1$ suffice if $K\ne C$ & Theorem~\ref{V:strict}(ii)\\
all $|a_{ij}|\le 8/11$, or a condition on unequal bounds for the three heights & $I(K)\le2^d$ & Theorem~\ref{W:main}\\
in each column the two largest $|a_{ij}|$ have sum at most $32/25$ & $I(K)\le2^d$ & Theorem~\ref{X:pairs}\\
\midrule
\multicolumn{3}{@{}l}{\emph{$d+3$ facet directions: four moving intervals}}\\
all spreads $c_j\le\min_i s_i$ & \eqref{H}, saving $\lceil h/6+f_0/8\rceil$ & Theorem~\ref{four}(a)\\
all spreads $c_j<\min_i s_i$ & \eqref{H}, saving $\lceil (h+f_0)/3\rceil$ & Theorem~\ref{four}(b)\\
\midrule
\multicolumn{3}{@{}l}{\emph{Any number of facet directions}}\\
$m\ge4$ moving intervals, bounded sums of spreads & \eqref{H}, saving $h+f_0$ & Theorem~\ref{Z:weighted}\\
$m\ge5$ moving intervals, another such condition & \eqref{H} & Theorem~\ref{Z:many}\\
$m\ge2$ slabs, column sums of $|a_{ij}|$ at most $(1+1/\sqrt\nu)^2/\max(2,m-1)$, $\nu=\min(d,m-1)$ & $I(K)\le2^d$ & Theorem~\ref{X:lights}\\
$m$ slabs, stronger column conditions & \eqref{H}, saving $\lceil |Z|/2^{\lceil\log_2(d+1)\rceil}\rceil$ & Theorem~\ref{X:omit}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Totally unimodular and graph allocation sections}}\\
$d+3$ facet directions, nonzero maximal minors equal in modulus & \eqref{H} & Corollary~\ref{Y:facets}\\
full-range cube section by $\le3$ equations, nonzero maximal minors equal in modulus (incl.\ TU) & \eqref{H} & Corollary~\ref{Y:tu}\\
full-range graph allocation $K(G,b)$ ($n\le6$, outerplanar, $\le5$ nonintegral totals or $6$ with fractional parts not all equal, or the packing conditions in (4)--(5)) & \eqref{H} & Theorem~\ref{Y:main}\\
\bottomrule
\end{tabular}
\caption{Classes of $d$-polytopes for which we prove Hadwiger's bound $I(K)\le2^d$ or the full
statement \eqref{H}. A saving of $n$ means $I(K)\le2^d-n$. The numbers $s_i$, $c_j$, $h$ and $f_0$
are the interval lengths, the spreads of the slopes, and two counts of corners, defined
before Theorem~\ref{four}. The set $Z$ consists of the corners of $C$ outside $K$.}
\label{tab:results}
\end{table}

Theorem~\ref{thm:main} proves \eqref{H} for every $d$-polytope with at most $d+2$ facet directions. We next study polytopes with $d+3$ facet directions and more. Table~\ref{tab:results} summarizes the classes treated below.

For each facet direction take one affine function that is constant on the
facets of this direction and has range $[0,1]$ on the polytope. We call it the
\emph{normalized height} of the direction. The inequalities $0\le f\le1$ for
all these heights $f$ describe the polytope, since they include every facet
inequality. Boundedness makes the linear parts of the heights span the dual
space. So we can use $d$ independent heights as coordinates $x_1,\dots,x_d$. The
polytope is then a cube cut by $m$ slabs,
\begin{equation}\label{slabs}
 K=\{x\in C:\ 0\le f_i(x)\le1,\quad 1\le i\le m\},\qquad C=[0,1]^d ,
\end{equation}
where the $f_i$ are the remaining heights. Write $a_{ij}$ for the coefficient
of $x_j$ in $f_i$. A polytope with $d+3$ facet directions gives $m=3$.
Throughout, whenever we use \eqref{slabs}, we assume that
$K$ has nonempty interior and that every coordinate $x_j$ and every height
$f_i$ takes both values zero and one on $K$. For the heights of a polytope
this holds by the normalization. The conditions below concern the
coefficients $a_{ij}$. For a given polytope it suffices that one choice of $d$
independent heights as coordinates satisfies them.

The \emph{orthant} of a corner $b$ of $C$, also called an open coordinate orthant, consists of the vectors that point
strictly into $C$ at $b$. They are positive in the coordinates where $b$ is
zero and negative in the coordinates where $b$ is one. Distinct corners have
disjoint orthants, so a parallelotope needs $2^d$ directions. For slabs we
choose at most one direction in each orthant.

\subsection*{A cube cut by three slabs}
\begin{theorem}\label{V:strict}
Let $K$ be as in \eqref{slabs} with $m=3$.
There is an absolute $\eta>0$ such that $I(K)\le 2^d$, with
equality exactly when $K=C$, under either of these hypotheses.
\begin{enumerate}
\item[(i)] $|a_{ij}|\le 2/3+\eta$ for all $i,j$.
\item[(ii)] $|a_{ij}|<1$ for all $i,j$ and
$|a_{ij}|+|a_{ik}|\le 1$ for all $i$ and all $j\ne k$.
\end{enumerate}
If $K\ne C$, choose any corner of $C$ maximizing the greatest
distance of the three values $f_i$ from $[0,1]$. We can omit its
orthant and use one light in each remaining orthant.
\end{theorem}

We do not quantify $\eta$. Condition (i) permits two entries of modulus $2/3$
in one row, and condition (ii) allows an individual modulus arbitrarily near one.
There is no dimension-independent bound on the sum of
absolute values in a row. For example, repeat the height
$1/2+(\sum_j x_j-d/2)/2$ three times for $d\ge2$.
It satisfies both conditions with row sum $d/2$.
The section $\sum_j x_j=d/2$ meets each coordinate end
and the height attains both endpoints on the cube diagonal.

\begin{theorem}\label{W:main}
Let $K$ be as in \eqref{slabs} with $m=3$. Let $M_1,M_2,M_3$ be positive numbers
strictly below one such that the coefficients of $f_i$ have modulus at most $M_i$.
Write $R_i=1/M_i$ and $R=\min_i R_i$.
Under either of the following hypotheses, one direction
in each open coordinate orthant suffices. Thus $I(K)\le2^d$.
\begin{enumerate}
\item[(i)] $\max_i M_i\le8/11$.
\item[(ii)] $R_1+R_2+R_3+R>6-(R-1)/20$.
\end{enumerate}
\end{theorem}

For example, if two of the bounds $M_i$ are $9/10$ and the third is $3/8$, then
$R_1+R_2+R_3+R=6$. Part (ii) still
applies when the third bound is increased slightly, and part (i) does not.
Theorem~\ref{W:main} gives the upper bound alone. Theorem~\ref{V:strict}(i) characterizes equality up to $2/3+\eta$. The
characterization for all coefficients up to $8/11$ remains open.

The simplest choice of directions is the following. At a corner where some height
lies outside $(0,1)$, increase every height below $1/2$ and
decrease every height above $1/2$. This rule moves each height away from its nearer endpoint. In
Section~\ref{V:common} we show that it works for all $K$ with bounds $M_i<1$, uniformly over all dimensions, if and only if
$R_1+R_2+R_3+R\ge6$, for a suitable choice at ties. For equal bounds this means $M_i\le2/3$. So
Theorems~\ref{V:strict}(i) and~\ref{W:main} need other signs.

\subsection*{Four moving intervals}
A second description uses $d-1$ of the heights as coordinates of a base.
In this subsection $C=[0,1]^{d-1}$ is the base cube. Let $m\ge4$ and
\begin{equation}\label{moving}
 K=\{(x,t):x\in C,\quad L_i(x)\le t\le U_i(x)=L_i(x)+s_i
                     \quad (1\le i\le m)\},
\end{equation}
where $s_i>0$ are constants and $L_i$ are real affine
functions. Whenever we use \eqref{moving}, we assume that $K$ has nonempty interior and that on $K$ every
base coordinate and every height $(t-L_i(x))/s_i$ attains both zero
and one. For $\ell_{ij}$ the coefficient of $x_j$ in $L_i$, write
\[
 c_j=\max_i \ell_{ij}-\min_i \ell_{ij},\qquad
 A=\max_i L_i,\quad B=\min_i U_i,\quad g=A-B.
\]
We call $c_j$ the \emph{spread} of column $j$. Over a base point $x$ the fiber of $K$ is the interval
from $A(x)$ to $B(x)$. A corner of $C$ is \emph{open} if $g<0$, \emph{flat} if $g=0$, and \emph{positive}
if $g>0$. Flat and positive corners are also called \emph{crossed}. Let $f_0$ be the number of flat corners and
$h$ the number of positive corners. For $d=1$ the base is a point, $K$ is a segment, $h=f_0=0$ and $I(K)=2$.

\begin{theorem}\label{four}
Let $K$ be as in \eqref{moving} with $m=4$.
\begin{enumerate}
\item[(a)] If $c_j\le\min_i s_i$ for every base coordinate $j$, then \eqref{H} holds and
$I(K)\le 2^d-\lceil h/6+f_0/8\rceil$.
\item[(b)] If $c_j<\min_i s_i$ for every $j$, then moreover
$I(K)\le 2^d-\lceil (h+f_0)/3\rceil$.
\end{enumerate}
\end{theorem}

To apply this to a $d$-polytope with $d+3$ facet directions,
use $d-1$ normalized heights with independent linear
parts as $x$ and complete them to affine coordinates $(x,t)$.
Suppose each of the four remaining heights has nonzero $t$ coefficient. This is an assumption:
the product of a hexagon and an octagon with three and four facet directions has no such choice. Reflect
each height about $1/2$ if necessary to obtain a positive coefficient $1/s_i$.
Then the height equals $(t-L_i(x))/s_i$, and \eqref{moving} describes
the polytope since the inequalities include every facet inequality. This yields
\eqref{H} if the spreads satisfy the hypothesis of the theorem. Adding a common affine function
to all $L_i$ has no effect by a shear and translation. We make no additional assumption on
the individual slopes or on the ratios of the lengths. Theorem~\ref{four} allows vertices that lie on more
than $d$ facets.

The next two theorems allow more intervals, and so any number $d-1+m$ of facet directions.
Let $\Delta$ be the matrix of linear parts of
$L_i-L_1$, $2\le i\le m$. For moving intervals, independence of a set of columns always refers
to $\Delta$. Let $\theta>0$ satisfy
\begin{equation}\label{Z:threshold}
 2\theta\le\min_i s_i,\qquad
 \theta\sum_{i\in S}1/s_i\le1\quad(S\subseteq\{1,\ldots,m\},\ |S|=m-2) .
\end{equation}

\begin{theorem}\label{Z:weighted}
Let $K$ be as in \eqref{moving} with $m\ge4$, and suppose
\begin{equation}\label{Z:crit}
 \sum_{j\in F}c_j\le2\theta
 \quad\text{for every independent column set }F,\quad |F|\le m-2 .
\end{equation}
Then \eqref{H} holds and $I(K)\le2^d-(h+f_0)$.
\end{theorem}

In particular with four intervals the sum of spreads on each
independent pair may be as large as the shortest length, with
the same bound on single columns. For $m$ equal lengths $\sigma$ a uniform sufficient
condition is $c_j\le 2\sigma/(m-2)^2$, taking $\theta=\sigma/(m-2)$.

\begin{theorem}\label{Z:many}
Let $K$ be as in \eqref{moving} with $m\ge5$. Let $k=\lfloor m/2\rfloor$, and put
\[
 s=\begin{cases}
 2/(3k-3)&m=2k,\\
 2/(3k-1)&m=2k+1.
 \end{cases}
\]
In units where the shortest length is one, suppose each $c_j\le 1/(m-2)+1/(2k)$
and the sum of the $c_j$ on each independent column set of size
at most $m-2$ is at most $2s$. Then \eqref{H} holds.
\end{theorem}

For example the single-column bounds are $7/12$ for five intervals
and $5/12$ for six. A uniform bound $4/15$ works for five intervals and
$1/6$ for six. Theorem~\ref{Z:weighted} also permits a single column
with larger spread, and exploits unequal lengths. For four intervals, Proposition~\ref{Z:fan} gives a linear test
that can apply when some spread exceeds the shortest length. It asks for another polytope with the same normal fan
that satisfies the hypothesis of Theorem~\ref{four}(b).

\subsection*{Sharp one-sided rounding}
We return to the cube $C=[0,1]^d$ with $d\ge1$. The smallest cube face $F(p)$ of
$p\in C$ fixes the coordinates that are zero or one at $p$.
For a real $m\times d$ matrix $M$, $m\ge1$, put
\[
 \Lambda_j=\sum_{i=1}^m |M_{ij}|,\qquad
 w_j=(\max\{0,\sqrt{\Lambda_j}-1\})^2 .
\]
For a set $J$ of column indices let
\[
 W(J)=\max\left\{\sum_{j\in S}w_j:
 S\subseteq J,\quad |S|\le m-1,\quad
 \text{the columns in }S\text{ are linearly independent}\right\}.
\]
Write $W=W(\{1,\dots,d\})$, with the empty sum allowed.

\begin{theorem}\label{X:round}
If $W\le1$ then for every $p\in C$ some corner $b$ of $F(p)$ satisfies
\[
                         M(b-p)\le\mathbf1
\]
entrywise. If $W<1$ all inequalities can be made strict.
For prescribed nonnegative upper bounds on the $\Lambda_j$, the conclusion
with weak inequalities holds for every such matrix and every $p$
if and only if the largest $\min(d,m-1)$ weights calculated from
the bounds sum to at most one.
\end{theorem}

For example, with $m\ge2$ and $\nu=\min(d,m-1)$, the optimal
common bound for the column sums $\Lambda_j$ is $(1+1/\sqrt \nu)^2$. The error is one-sided:
the theorem says nothing about a lower bound for $M(b-p)$.
We use the floating variables method of discrepancy theory, due to Beck and Fiala
\cite{BF}, tracking just the total positive increments in the rows.
A special choice of the order of the steps gives the equality
information needed below.

\subsection*{A cube cut by $m$ slabs}
Let $K$ be as in \eqref{slabs}.
Choose $0<t_i\le1/2$ and use $M_{ij}=a_{ij}/t_i$ in $\Lambda_j,w_j,W$.
Unless specified otherwise, assume
\begin{equation}\label{X:central}
 \text{for each }i\text{ some }z_i\in K\text{ satisfies }
 t_k\le f_k(z_i)\le1-t_k\quad(k\ne i).
\end{equation}
This holds if the largest $m-1$ thresholds $t_i$ sum to at most one.
We call $z\in K$ a \emph{common witness} if it meets all $m$ intervals, that is,
$t_k\le f_k(z)\le1-t_k$ for every $k$.
One exists if $\sum_i t_i\le1$, or at all thresholds when $K$
is centrally symmetric.

\begin{theorem}\label{X:lights}
If $W\le1$, one direction in each open coordinate orthant suffices
to illuminate $K$. In particular, when $m\ge2$, it suffices that
\[
 \sum_i |a_{ij}|\le \frac{(1+1/\sqrt \nu)^2}{\max(2,m-1)}
 \quad(1\le j\le d),\qquad \nu=\min(d,m-1),
\]
using $t_i=1/\max(2,m-1)$. The denominator can be replaced by
two if all $f_i$ take the value $1/2$ at a common point of $K$.
\end{theorem}

For $m=2$ the condition is $|a_{1j}|+|a_{2j}|\le2$. It holds if the $d$ coordinate heights are chosen with maximal
absolute determinant, and we recover the upper bound of Theorem~\ref{thm:main}.
At $t_i=1/2$ we use the nearer endpoint signs. At a corner where
some height lies outside $(0,1)$, increase every height below
$1/2$ and decrease every height above $1/2$, resolving ties as
needed. The universal column test in Theorem~\ref{X:round} is sharp
for this prescription even with central symmetry, if we allow
additional columns of weight zero. The examples in Section~\ref{X:simultaneous} concern this
choice of directions only.

\begin{theorem}\label{X:pairs}
Let $K$ be as in \eqref{slabs} with $m=3$. In each
column of $(a_{ij})$ add the two largest moduli. Let $v\ge w$ be
the two largest such sums, appending a zero if necessary.
One direction per orthant suffices if
\[
                            v+w/4\le\sqrt{2v}.
\]
In particular each sum may be as large as $32/25$.
\end{theorem}

\subsection*{Omitting directions}
Let $Z$ be the set of cube corners outside $K$. Put $B_j$ equal to
the sum of the two largest moduli in column $j$ of $M$, using
zero for a missing entry. Put
\[
 W_j=\max\left\{\sum_{\ell\in S}w_\ell:
 j\notin S,\quad |S|<m-1,\quad
 \text{the columns in }S\cup\{j\}\text{ are independent}\right\},
\]
taking zero if no set qualifies.

\begin{theorem}\label{X:omit}
Suppose either
\begin{enumerate}
\item[(a)] $\Lambda_j\le1$ for all $j$, or
\item[(b)] $W<1$ and $B_j+W_j<1$ for all $j$.
\end{enumerate}
For any subset of $Z$ whose distinct members differ in at least
three coordinates, omit those orthants simultaneously and use one
direction in each remaining orthant. In particular,
\[
 I(K)\le2^d-\left\lceil |Z|/2^{\lceil\log_2(d+1)\rceil}\right\rceil .
\]
Thus $I(K)=2^d$ exactly when $K=C$. In case (b) with a common
witness it suffices for the omitted corners to differ in at least
two coordinates, giving $I(K)\le2^d-\lceil |Z|/2\rceil$.
\end{theorem}

Let $\tau(K)$ be the fewest corners of $C$ meeting every cube face
that meets $K$, including $C$ itself. The corners chosen need
not belong to $K$. Let $\tau_{<r}(K)$ use only such faces of
dimension less than $r$. A coordinate of a point of $C$ is \emph{fractional} if it lies strictly between zero and one.
A cube face is \emph{free} on $E$ if exactly the coordinates in $E$ vary on it. Its corner lights are the lights
chosen in the orthants of its corners.

\begin{theorem}\label{X:reserve}
Suppose there is a common witness. One can choose one light in
each orthant with the following property. For $p\in\partial K$
let $J$ index the fractional coordinates of $p$. If $E\subseteq J$
satisfies
\[
 \sum_{j\in E} \Lambda_j+W(J\setminus E)\le1,\qquad W(J\setminus E)<1,
\]
some subface of $F(p)$ free on exactly $E$ has all its corner lights
illuminating $p$.

Let $r$ be an integer with $1\le r\le d$. If every independent set of at most $r$ columns
has sum of its $\Lambda_j$ at most one, then
\[
 \tau(K)\le I(K)\le \tau_{<r}(K)+
           \left\lfloor\frac{2^d-\tau_{<r}(K)}{r+1}\right\rfloor .
\]
Moreover $I(K)=\tau(K)$ if for every independent column set $S$
and each $i$ we have $\sum_{j\in S}|M_{ij}|\le1$.
In particular this holds under the preceding sum hypothesis
with $r=\rank M$.
\end{theorem}

With $r=1$ the estimate saves at least half the missing corners
in case (a) of Theorem~\ref{X:omit} with a common witness. If the common witness lies in the interior of $C$,
the equality $I(K)=\tau(K)$ under the condition on the rows is a version for slabs of Theorem~\ref{thm:exact}.
The proof here is direct and allows a witness on the boundary of $C$.

\subsection*{What remains open}
None of these results covers all polytopes with $d+3$ facet directions. In
Theorems~\ref{W:main}, \ref{X:lights} and~\ref{X:pairs} we prove the bound $2^d$, but not that
equality forces a parallelotope.

\subsection*{Graph allocation polytopes and totally unimodular sections}
Let $G=(V,E)$ be a finite connected loopless multigraph with $n\ge2$
vertices and $m$ edges. Parallel copies are distinct. Each edge has one unit
to divide between its two ends. For each edge $e=uv$,
give $x_e$ to one designated end and $1-x_e$ to the other. For a real vector
$b=(b_v)_{v\in V}$ let $K(G,b)$
be the set of $x\in[0,1]^E$ giving total $b_v$ to each vertex $v$.
Assume throughout that every coordinate takes both values zero and one
on $K(G,b)$. We call this \emph{full range}. Averaging witnesses gives
a point in the open cube. The linear parts of the equations are signed
incidence rows, of rank $n-1$ by a spanning tree. Thus
$K(G,b)$ has dimension $d=m-n+1$. Full range gives $d\ge1$, since the
allocation on a bridge would be constant.

For example, let $G$ consist of $m\ge2$ parallel edges between two vertices
$u,v$, and let $x_e$ be the share of $u$. Then $K(G,b)$ is the section of
$[0,1]^m$ by $\sum_e x_e=b_u$, and full range means $1\le b_u\le m-1$.

\subsection*{Results on allocation polytopes and unimodular sections}
A \emph{fractional spanning tree packing} of weight $t$
assigns nonnegative weights to spanning trees of $G$, of sum $t$,
such that for each edge the weights of the trees containing it have sum at
most one. For instance, $t$ edge-disjoint spanning trees give a packing of
weight $t$. We write $\deg(v)$ for the degree of $v$, counting parallel edges.

\begin{theorem}\label{Y:main}
For $K=K(G,b)$ of full range and $d=\dim K$, the Hadwiger statement \eqref{H} holds
under any one of the following hypotheses.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\arabic*]
\item\label{Y:it:six} $n\le6$.
\item\label{Y:it:five} At most five of the $b_v$ are nonintegral, or exactly six
are nonintegral and their fractional parts are not all equal.
\item\label{Y:it:order} The vertices have a circular order in which edges with
four distinct ends never alternate. In other words, if the vertices are placed
on a circle in this order, no two edges cross as chords. Such an order exists
exactly when the underlying simple graph of $G$ is outerplanar.
\item\label{Y:it:nine} There is a fractional spanning tree packing of weight nine.
\item\label{Y:it:half} $b_v=\deg(v)/2$ at every vertex and there is a fractional
spanning tree packing of weight four.
\end{enumerate}
In cases \textup{(\ref{Y:it:nine})} and \textup{(\ref{Y:it:half})} the inequality
$I(K)\le2^d$ is strict.
\end{theorem}

A real matrix is \emph{totally unimodular} if each of its square submatrices has determinant
$0$, $1$ or $-1$.

\begin{corollary}\label{Y:tu}
Let $m\ge1$ and let $K=[0,1]^m\cap\{x:Ax=a\}$ have full range, that is, every
coordinate takes both values zero and one on $K$. In other words, $K$ meets every
facet of the cube. Here $A$ has $r\le3$
independent rows and no further rows. If all nonzero maximal minors of
$A$ have the same absolute value, then \eqref{H} holds in dimension
$d=m-r\ge1$. This includes totally unimodular $A$ and arbitrary real $a$.
\end{corollary}

Corollary~\ref{Y:tu} uses only graphs with at most four vertices. It applies to
polytopes given by their facets. For a $d$-polytope $K$ count one
\emph{facet direction} for each class of parallel facet hyperplanes. The
\emph{normalized height} of a facet direction is an affine function on the
affine span of $K$ that is constant on each facet in the class and has range
$[0,1]$ on $K$. A height $f$ may be replaced by $1-f$, which only changes the sign of one
column in the matrix below.

\begin{corollary}\label{Y:facets}
Let $K$ be a $d$-polytope, $d\ge1$, with exactly $d+3$ facet directions. Its
$d+3$ normalized heights satisfy exactly three independent affine relations. If all
nonzero maximal minors of the $3\times(d+3)$ coefficient matrix of these
relations have the same absolute value, then \eqref{H} holds for $K$.
\end{corollary}
\begin{proof}
Boundedness forces the linear parts of the heights to span the dual space, of
dimension $d$. Hence the heights embed $K$ affinely in $\R^{d+3}$, and their
linear parts satisfy exactly three independent linear relations, each of which
gives one affine relation among the heights. Another choice of the three
relations multiplies all maximal minors by one common nonzero factor. The image of
$K$ is the entire section of $[0,1]^{d+3}$ by the three relations, since the
bounds on the heights include all facet inequalities. The section has full
range by the normalization, and Corollary~\ref{Y:tu} applies.
\end{proof}

The condition on the minors is imposed on the relations after the heights have been
normalized. Three arbitrary relations remain outside this conclusion.
Theorem~\ref{Y:main} does not cover all graphs. For instance, six fractional parts all
equal to $1/3$ do not by themselves satisfy case~(\ref{Y:it:five}).
Theorems~\ref{Y:extensions} and~\ref{Y:blocks} give further sufficient conditions.

\paragraph{Organization.}
Section~\ref{sec:two-heights} proves Theorem~\ref{thm:main}, and
Section~\ref{sec:blocks} proves Theorem~\ref{thm:blocks}.
Section~\ref{sec:hyperplane} gives a self-contained proof of K\H{o}nig's
matching theorem and proves Theorems~\ref{thm:one} and~\ref{thm:simple}.
Section~\ref{sec:curves} proves Theorem~\ref{thm:curves}.
Sections~\ref{sec:rounding}--\ref{sec:equality} prove Theorem~\ref{thm:omit}
(adapting Schejter's cap argument \cite[p.~7]{S}, whose antecedent is Wu
\cite[pp.~18--19]{W}, for arbitrary codimension and including dimension two).
Section~\ref{sec:exact} proves Theorem~\ref{thm:exact} and
Corollary~\ref{cor:small}, Section~\ref{sec:rank-one} proves
Theorem~\ref{thm:ratio} by applying Theorem~\ref{thm:one} directly to the
lifted slab in rank one, and Section~\ref{sec:many} proves
Theorem~\ref{thm:many}.

\paragraph{Slabs, moving intervals, and one-sided rounding.}
For a boundary point $p$ of $K$ we need one direction that improves all tight inequalities at once.
A direction from the orthant of any corner of the smallest cube face $F(p)$ has the right coordinate
signs. We fix in advance, at every corner, which heights the direction increases and which it decreases, and
then we show that some corner of $F(p)$ has all the signs that $p$ requires. An extreme point argument first replaces $F(p)$
by a face whose dimension is less than the number of tight heights. With three extra heights this face
is at most a square.

For three slabs, Section~\ref{V:common} explains this reduction and determines the exact range of the nearer endpoint rule.
Section~\ref{V:windows} introduces a threshold for one height that depends on the other two heights and on the parity
of the reflections of all three. Appendices~\ref{V:margin} and~\ref{V:pairsec} prove the two parts of Theorem~\ref{V:strict}. There we also
adjust signs near the omitted corner, and a conflict between two adjustments
would require more variation than a single height can have. Appendix~\ref{W:app} proves Theorem~\ref{W:main}. For part (i) the parity of the three
reflections is matched to the parity of the corner, and part (ii) uses thresholds that depend on the parity of the reflections.

For moving intervals, Section~\ref{Z:dirs} collects the common facts on directions and vertices. Section~\ref{Z:fansec} contains the test
with a fixed normal fan, and Sections~\ref{Z:one} and~\ref{Z:two} prove
Theorems~\ref{Z:weighted} and~\ref{Z:many} by rounding in a small face of the base. The two parts of Theorem~\ref{four} are proved in
Appendices~\ref{Z:strictapp} and~\ref{AA:app}. When a spread equals the shortest length, opposite signs can be requested for the same height at
distance one. The proof then uses the second diagonal of a square and counts the saved directions
by parity, by ties among the endpoints, and by a coloring of the flat corners.

Section~\ref{X:algorithm} proves the rounding theorem. Sections~\ref{X:simultaneous} to~\ref{X:faces} prove
Theorems~\ref{X:lights}, \ref{X:pairs}, \ref{X:omit} and~\ref{X:reserve}.
The groups of sections can be read independently of each other. Each one fixes its notation at the start.

\subsection*{Further background on graph tools}
Corollary~\ref{Y:facets} goes one facet direction beyond Theorem~\ref{thm:main} under the condition on
the minors, and Theorem~\ref{Y:main} allows any number of equations (with $n=2$ already covered by Theorem~\ref{thm:one});
the graph-orientation proofs below are self-contained and independent of Sections~\ref{sec:two-heights}--\ref{sec:many}.

The graph theory uses several standard tools, for which we give short proofs in the
form needed here. These are Hall's matching condition \cite{Ha}, the characterization
of outerplanar graphs by excluded minors \cite{CH}, the uncrossing of tight cuts as
for submodular flows \cite{EG}, and the exchange argument for maximum unions of forests
\cite{E,NW}. The fact that the balanced indegree sequence has the most
orientations in a graph of even degrees, and its proof in Section~\ref{Y:six}, are due to
Csikv\'ari and Imolay \cite[Theorem~1.11 and Section~5]{CI}. Asymptotic counts
of orientations with prescribed degrees are studied in \cite{IIM}.

\paragraph{Orientations and graph allocation sections.}
A point of $K(G,b)$ allows an orientation of $G$ if every edge that gives its whole
unit to one end points to that end. If an orientation is strongly connected, a positive
circulation along it gives one direction that illuminates every point allowing it. So for the bound it suffices to find a set of
strongly connected orientations that serves every vertex of the polytope and has at most
$2^{m-n+1}$ members. Section~\ref{Y:center} uses a variant in which strong connectivity is not required.

For a vector $f$ on $V$ write $f(S)=\sum_{v\in S}f_v$. We use the integer parts and fractional parts
\[
 h_v=\floor{b_v},\qquad \alpha_v=b_v-h_v,\qquad
 D=\{v:\alpha_v>0\},\qquad k=\alpha(V).
\]
Since $b(V)=m$,
$k$ is integral. Reversing all allocations replaces $b$ by $\deg-b$,
hence $k$ by $|D|-k$. We call members of $D$ \emph{terminals}. They are the
vertices of $G$ with nonintegral totals.

Section~\ref{Y:basic} treats a single integer vector of indegrees and the outerplanar case,
and Section~\ref{Y:sec:four} the case of four vertices, which gives Corollary~\ref{Y:tu}.
In Section~\ref{Y:two} a uniform count for two vectors and a repair
of one vector handle many real totals and prove part~(\ref{Y:it:five}). The remaining
cases with six vertices require only small graph counts, given in Section~\ref{Y:six}.
Section~\ref{Y:sec:rounding} rounds at arbitrary totals by strongly connected orientations.
Section~\ref{Y:packing} bounds counts by fractional tree packings and proves part~(\ref{Y:it:nine}),
and Section~\ref{Y:center} proves part~(\ref{Y:it:half}). These arguments do not require a bound on $m$. Theorems~\ref{Y:basis} and~\ref{Y:blocks} are
further results on many terminals. They are not needed for Theorem~\ref{Y:main}, but
Section~\ref{Y:center} uses a step from the proof of Theorem~\ref{Y:blocks}.

\section{Two remaining heights}\label{sec:two-heights}

For a polytope it suffices to serve the vertices. In a convex
combination a successful step at any vertex of positive weight
can be multiplied by that weight. From a point of a section of
a cube meeting the open cube, a vector in the direction space of
the section works if it increases all zero coordinates and decreases
all unit coordinates. Indeed the other coordinates remain interior
for a sufficiently short step. We call these required signs low
and high respectively. For a box distinct corners have incompatible
sign requirements, so exactly one light per corner is necessary
and sufficient.

\paragraph{Coordinates.}
The slabs between zero and one for our chosen heights define
$K$, since all facet inequalities are included and all other
bounds hold on $K$. The linear parts of the heights span the
dual by boundedness. Thus a maximizing determinant is nonzero.
With just $d$ heights we have a box. In the remaining cases
write $f,g$ for the two extra heights, repeating the one extra
height if necessary. In the chosen coordinates
\[
 K=\{x\in[0,1]^d: 0\le f(x),g(x)\le1\}.
\]
Every coordinate and each extra height attains both endpoints
on $K$. If $a_i,b_i$ are the linear coefficients of $x_i$ in
$f,g$, replacing one or two coordinate rows gives
\begin{equation}\label{eq:minors}
 |a_i|,|b_i|\le1,\qquad |a_i b_j-a_j b_i|\le1.
\end{equation}
In particular all columns with both entries of absolute value
one are parallel, since otherwise a minor has magnitude two.

For a nonbox the largest excess
\[
 s=\max_{v\in\{0,1\}^d}\max\{-f(v), f(v)-1,-g(v),g(v)-1\}
\]
is positive. Otherwise every corner belongs to $K$. Complement
coordinates, and reflect or exchange the two heights, so the
corner to omit is zero and
\[
 f(0)=-s,\qquad g(0)\le1/2.
\]
This preserves \eqref{eq:minors}. At each neighbor $e_i$ of zero
we have $f(e_i)\le 1-s<1$. We give every remaining corner $v$
a light pointing strictly into its coordinate orthant, meaning
positive entries at zeros of $v$ and negative entries at ones.
We prescribe additional signs for $f,g$ when needed.

\paragraph{Choice of signs.}
At a retained corner whose image $(f(v),g(v))$ lies outside
the \emph{open} unit square, prescribe for each height the sign
of its nearer endpoint, low below $1/2$ and high above $1/2$.
For a tie at $g(v)=1/2$, use the same sign as for $f$ if the
columns with both entries of modulus one are parallel to
$(1,-1)$, and the opposite sign if parallel to $(1,1)$. If
there are no such columns either sign works. Ties for $f$
may be broken arbitrarily. At a neighbor $e_i$ always prescribe
low for $f$, overriding the choice above if necessary. This
never changes a sign for a height at or beyond an endpoint.

These prescriptions are feasible. Reflect the two heights
locally so the desired signs both become low. At least one
value is nonpositive and both are strictly below one. A point
of $K$ maximizing the other height strictly improves that
height and does not decrease the nonpositive one. Moving that
point slightly toward an interior point of $K$ improves both
strictly. Subtract $v$ from the resulting point to get the light.

At a corner mapping inside the open square prescribe no extra
signs unless it is a neighbor $e_i$. At such a neighbor prescribe
low for $f$ and, if $g(0)<0$, low for $g$ as well. Choose
$w\in K$ with $w_i=0$. Then $w-0$ strictly improves the required
heights, by comparison with their values at zero. Its coordinate
signs at $e_i$ are weakly correct. Perturb slightly to make
them strict. The changes in the affine heights per unit step
depend only on the vector.

\paragraph{When the omitted corner would be used.}
Let $x\in K$ and let $F$ be the smallest face of the coordinate
cube containing $x$. Every retained corner of $F$ has the
correct signs for all fixed coordinates of $x$. If $0\in F$
then $F$ has positive dimension, since $0\notin K$. In this
case whenever
\[
 g(0)\le0,\qquad g(x)=0,
\]
some neighbor of zero in $F$ has both low signs. Indeed, if
a neighbor in $F$ has $g(e_i)\le0$, it works. Otherwise all
such $g(e_i)$ are positive. It follows that $g(0)<0$ and
\[
 -g(0)=\sum_{i:x_i>0} x_i(g(e_i)-g(0))
       > -g(0)\sum_i x_i.
\]
Thus $x$ is a convex combination of the neighbors in $F$ and
zero with positive weight on zero. Since $f(x)\ge0$, some
such neighbor has $f(e_i)>0$. Both heights there are strictly
between zero and one by \eqref{eq:minors} and negativity at zero.
The rule for neighbors in the open square gives both low signs.

If neither height is active at $x$, any retained corner of $F$
works. If just one is active, take a corner of $F$ minimizing
that height for a low demand, maximizing it for a high demand.
Its height is at or beyond the desired endpoint. If the corner
is zero, the demand must be low, by our normalization. For $f$
take any neighbor in $F$, and for $g$ use the preceding argument.

\paragraph{Two active heights.}
Reflect $f,g$ separately to $Y,Z$ so that $Y(x)=Z(x)=0$.
The desired signs increase both reflected heights.
If a corner of $F$ gives $Y,Z\le0$, it works unless it is the
omitted corner. In that event $Y=f,Z=g$, and the preceding
argument supplies a neighbor.

Otherwise some edge of $F$ maps to a segment in the $(Y,Z)$-plane
crossing the nonpositive quadrant $Y,Z\le0$. Indeed,
minimize $Y$ over $F$ subject to $Z\le0$. An extreme minimizer
has $Y\le0$ and at most one fractional coordinate, since with
two one can move along a nontrivial line fixing $Z$. No corner
meets the region, so our minimizer is interior to an edge.
Its two endpoints $A,B$ have images
\[
 (Y(A),Z(A))=(-r,p),\qquad (Y(B),Z(B))=(q,-u),
 \qquad p,q>0,\qquad 0\le r,u\le s .
\]
By \eqref{eq:minors} and the intersection,
\begin{equation}\label{eq:edge}
 q+r\le1,\qquad p+u\le1,\qquad pq\le ru .
\end{equation}
Indeed the fraction of $B$ in a point of intersection must be
at least $p/(p+u)$ and at most $r/(q+r)$. In particular $r,u>0$
and $p,q<1$.

If $A=0$ then $Y=f$ and $B$ has the low sign for $f$ by the
neighbor rule, with the correct sign for $g$ since $Z(B)<0$.
We cannot have $B=0$ since $0<q<1$. Assume both are retained.
The sign at $A$ for $Y$ is correct, as is that at $B$ for $Z$.
If the $Y$ sign at $B$ fails, either $q\ge1/2$ or a forced low
sign for $f$ at a neighbor is wrong. In the first case $r\le q$
by \eqref{eq:edge}. In the second $Y=1-f$, so $q\ge s\ge r$.
Consequently
\[
 p\le ru/q\le u\le 1-p .
\]
For $p<1/2$ the $Z$ sign at $A$ works. At equality
$p=u=1/2$ and $r=q$. In the first case $q\ge1/2$, and in the
second $q\ge s\ge u=1/2$. Thus $q=r=1/2$. The edge step in
$Y,Z$ is $(1,-1)$. If the unit columns are parallel to
$(1,-1)$ in $f,g$, either both heights were reflected or
neither, so the required signs agree. If parallel to $(1,1)$,
exactly one was reflected, so they differ. The tie rule at $A$
therefore works in both cases.

This proves the stronger assertion and Theorem~\ref{thm:main}.

\section{Blocks with a common value}\label{sec:blocks}

We prove Theorem~\ref{thm:blocks}. The $g-1$ equations equating
the values to the first one are independent by disjointness,
and the open cube meets the section. Hence its dimension is
$m-g+1$. Write $[L,U]$ for the common feasible interval of $t$,
with $L<U$ since all the block functions vary and their intervals
have a common interior point. For each block $J$ let $M_J$ be
its largest weight, attained at $i_J$, and $W_J$ the sum of its
other weights. Attainment of both endpoints at $i_J$ gives
\[
 b_J\le L\le b_J+W_J,\qquad b_J+M_J\le U\le b_J+W_J+M_J.
\]

A binary word on $J$ prescribes motion inward in its coordinates.
A mixed word, with both a zero and a one, allows any derivative
of $t_J$, by choosing magnitudes. The all-zero word requires
positive derivative and the all-one word negative derivative.
Consequently a tuple with no opposing pure words admits a
direction with those signs and a common derivative.
This one direction serves every point agreeing with the words
at all its fixed coordinates.

Take a block $P$ minimizing $M_J$, and put $\delta=M_P$.
Round a target in $P$ to a binary word $v$ of height $u=t_P(v)$
preserving fixed coordinates, with
\[
 u-\delta<t\le u .
\]
Indeed start with fractional entries rounded down, then switch
them up one by one to the first height at least $t$. The
increments are at most $\delta$.

For each such $v$ retain all choices of bits except $i_J$ in
every other block $J$. For a word on the retained coordinates
of $J$ let $s$ be its height including the offset with missing
bit set to zero. Fill in the missing bit by
\[
 0\quad\text{if }s>u-\delta,\qquad
 1\quad\text{if }s\le u-\delta .
\]
If the target has $x_{i_J}=0$, round all other fractional entries
in $J$ up, obtaining $s\ge t>u-\delta$. If $x_{i_J}=1$, round
them down, obtaining $s\le t-M_J\le u-\delta$. Otherwise either
bit works. Thus all fixed entries can be respected.

A pure zero word in a block other than $P$ needs
$u-\delta<b_J\le L$, and a pure one word needs
$u-\delta\ge b_J+W_J\ge L$. In $P$ itself the zero word has
$u-\delta=b_P-\delta<L$ and the one word has
$u-\delta=b_P+W_P\ge L$. Thus choose positive common derivative
for $u-\delta<L$ and negative otherwise. The count is at most
\[
 2^{|P|}\prod_{J\ne P}2^{|J|-1}=2^d .
\]

\paragraph{Strictness.}
If $b_P<L$, omit the zero word of $P$. If $b_P+W_P+M_P>U$,
complement all coordinates and negate the heights, reducing to
the previous case. Otherwise both extreme heights of $P$ are
attained and its zero word occurs only at $t=L$.

If some $J\ne P$ satisfies $L<b_J+W_J$, omit the all-one
word on the retained coordinates of $J$ when $P$ uses its zero
word. At this single height in $J$ replace the threshold
$u-\delta$ by $L-M_J$. The rule cannot produce a pure one
since $b_J+W_J>L-M_J$. Thus the common derivative can remain
positive. With $x_{i_J}=1$ round the others down, giving
$s\le L-M_J$ and avoiding the omitted word. With $x_{i_J}$
fractional this rounding also avoids that word, since
$b_J+W_J>L$. With $x_{i_J}=0$ round the others up. If that
gives all ones, at least one retained coordinate was fractional.
Round just one such coordinate down instead. Then
$s\ge b_J+W_J-M_J>L-M_J$, as needed.
If $U>b_J+M_J$ for some $J\ne P$, the same reflection as before
gives the saving at the other end.

In the remaining case $L=b_J+W_J$ and $U=b_J+M_J$ for every
$J\ne P$. Projection to $P$ and the retained coordinates in
the other blocks gives the entire $d$-cube. Indeed the value
$t$ of the $P$ block lies in $[L,U]$, and at any retained
coordinates in $J$ we have $b_J\le s\le L$, using zero for its
omitted entry. Hence $0\le t-s\le M_J$ and the omitted entry
is uniquely determined as $(t-s)/M_J$. This gives an affine
cube and proves the theorem.

\section{Bipartite matching, hyperplane sections, and local splitting}\label{sec:hyperplane}

We recall K\H{o}nig's matching theorem with a short proof, as it is used both
for Theorem~\ref{thm:one} and later in Corollary~\ref{cor:small}.

\begin{lemma}[K\H{o}nig's matching theorem]\label{lem:konig}
In any finite bipartite graph, the minimum size of a vertex cover equals the
maximum size $\mu$ of a matching.
\end{lemma}

\begin{proof}
Every vertex cover must contain at least one endpoint of each edge in a maximum
matching, so the minimum cover size is at least $\mu$. Conversely, fix a
maximum matching and start at all unmatched vertices on the left side. Traverse
nonmatching edges from left to right and matching edges from right to left. No
unmatched right vertex is reached, since otherwise switching along a shortest
such path would enlarge the matching. The two endpoints of each matched edge
are reached together or neither is reached. Thus the unreached left vertices
and the reached right vertices select exactly one endpoint from each matched
edge and cover every edge of the graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Each vertex is either a binary point on the equation or the
intersection with an open cube edge crossing the hyperplane.
Indeed two fractional coordinates allow motion on a line, and
one fractional coordinate is determined by all the others.
Represent a binary vertex by its singleton and a fractional
vertex by the closed crossing edge containing it. All singletons
together with any maximum matching of the crossing edges are
pairwise disjoint cube faces. Each disjoint pair fixes a
coordinate at opposite values. This proves antipodality in the
section, and hence the lower bound $I(K)\ge b+\nu$.

The crossing graph is bipartite by the two strict sides of the hyperplane. By
Lemma~\ref{lem:konig} there is a set of $\nu$ endpoints meeting every crossing
edge. Use these $\nu$ words together with the $b$ binary points on the section.
Each has both a zero and a one. Indeed attainment of the two
endpoints of each coordinate implies
\[
 a_i\le c\le\sum_{j=1}^m a_j-a_i
\]
for each $i$, so neither constant word lies on the equation or is
incident to a strict crossing edge. At each chosen word select
strictly inward signs and scale the positive and negative groups
to have weighted sum zero. This gives a relative direction
serving the binary point when present and all intersection
vertices on incident crossing edges. Thus $b+\nu$ lights suffice.

In products, Cartesian products of antipodal sets remain
pairwise antipodal by projecting to a factor on which two
tuples differ. Products of the lighting lists suffice by
shortening steps, including the two directions of each segment.
This proves the exact product assertion.
\end{proof}

\paragraph{A local condition for splitting.}
We now prove Theorem~\ref{thm:simple}. Use the incident facet
heights at the specified simple vertex $v$ as coordinates
$x_1,\ldots,x_d$, each vanishing there. Their linear parts
are independent since the incident planes intersect in $v$.
The parallel mates give the upper bounds one. Every remaining
pair of facets gives another slab $0\le f(x)\le1$, with $f(v)$
strictly intermediate.

Follow the edge from $v$ along coordinate $i$ to its other
endpoint $u_i$. This vertex lies on the other $d-1$ coordinate
facets through $v$ and, by simplicity, just one further facet.
Each remaining height with nonzero $i$ coefficient changes on
this edge. It must attain zero or one at $u_i$, since its
only intermediate vertex value is $f(v)$. This requires a
further facet for each such height. Thus at most one remaining
height involves $i$.

The supports are pairwise disjoint. Every extra height uses at
least two coordinates, since parallel facets were grouped.
Unused coordinates give segments. Each remaining block is a
cube cut by a single slab. Introduce its height as one more
cube coordinate to obtain a single affine equation, reflecting
coordinates for positive coefficients. Each coordinate still
attains both endpoints. The block has dimension $m-1$ in
$m$ coordinates and at most $m$ facet directions. Applying
Theorem~\ref{thm:main} to each block and taking products gives the
claimed bound and strictness unless the product is a box.

\paragraph{Simple polytopes.}
Suppose every vertex is simple. In a block all coordinate bounds
represent distinct genuine facets because they came from distinct
facet pairs before the product splitting. A binary point on
the equation would be a vertex on $m$ facets in dimension $m-1$,
impossible since factors of a simple product are simple.

Call a subset low or high according as its weight is below or
above $c$. Two parallel edges of the same square cannot both
cross. The two fractional values of their common varying
coordinate would differ by a nonzero ratio of weights, whereas
there is at most one intermediate value at vertices of the block.
Choose a crossing edge $S$ to $S\cup\{i\}$ from low to high,
available along any maximal chain. Put $k=|S|$. Every single
extension of $S$ is high, since otherwise there is a second
crossing parallel to the first across a square. For $j\in S$
and $\ell\notin S$, the set $S\setminus\{j\}\cup\{\ell\}$ is
low, since otherwise two edges along coordinate $\ell$ cross
in the same square. The new set has a high extension by $j$.
Repeating exchanges reaches all sets of size $k$. Monotonicity
now shows that the low sets are exactly those of size at most
$k$. The endpoint conditions and absence of ties imply
$1\le k\le m-2$.

For each $i$ all $k$-sets missing $i$ have equal weight because
the fractional crossing value along $i$ is fixed. Exchanging
elements gives equality of all weights other than $a_i$.
Varying $i$ proves that all weights agree. Rescaling gives
the displayed form in Theorem~\ref{thm:simple}. The crossing graph
joins $k$-sets to their single extensions. It is biregular,
so any vertex cover has size at least the edge count divided
by the larger degree, the size of the smaller layer. That
layer itself is a cover. Theorem~\ref{thm:one} gives the asserted
number, completing the proof.

\section{A convex set of admissible block sums}\label{sec:curves}

We prove Theorem~\ref{thm:curves}. Write $W_J=\sum_{i\in J}a_i$,
so $Q=\prod_J[0,W_J]$. Let $c$ be the center of a unit cube
contained in $Y$ with sides along the block coordinates. Then
$1/2\le c_J\le W_J-1/2$. Assigning $x_i=c_J/W_J$ in block
$J$ gives a point of the open cube mapping to the interior of
$Y$. Thus $K$ is a convex body. When $Y=Q$ we have the full
cube. Otherwise $Y$ misses a corner of $Q$ by convexity.
Reflect entire blocks and the corresponding coordinates of $Y$
and $c$ in their intervals to make this the upper corner $W$. By compactness,
\[
 \rho=\min_{t\in Y}\max_J(W_J-t_J)>0,
\]
where $t_J$ here denotes the component of $t$.
Choose $\varepsilon>0$ so small that
$\varepsilon(1+W_J)<\min(\rho,1/2)$ for every block and put
\[
 h(u)=u+1/2-\varepsilon(1+u).
\]

For each binary word $v$ except the all-one word prescribe
a strictly inward vector $D(v)$ in its orthant, with
\[
 T(D(v))_J=c_J-h(T(v)_J).
\]
A mixed block can achieve any value, a zero block has positive
right-hand side since $h(0)<1/2$, and an all-one block has
negative right-hand side since $h(W_J)>W_J$.

Take any $x\in K$. In each block keep the fixed bits and start
with all fractional entries rounded down. Switch them up in
any order. The resulting word heights $u$ bracket $T(x)_J$
with successive gaps at most one. The corresponding values
$h(u)$ have gaps strictly less than one and each is at distance
strictly below $1/2$ from $u$. Thus the open intervals of radius
$1/2$ about them cover the whole bracket, even for a single word.

Choose a block with $T(x)_J\le W_J-\rho$. If its chain contains
the all-one word there must be a preceding word, since some
coordinate is below one. Its height $u$ is at least $W_J-1$,
and
\[
 h(u)+1/2=u+1-\varepsilon(1+u)> W_J-\rho.
\]
Thus one can remove the all-one word in this block if present
and still cover the required height. Combining the choices gives a retained
word $v$ agreeing at all fixed bits of $x$, with
$|T(x)_J-h(T(v)_J)|<1/2$ in every block. Hence $T(x+D(v))$
is in the open cube centered at $c$. For all sufficiently short
positive steps the image stays in the interior of $Y$ by
convexity, while the signs put the initial coordinates strictly
inside their intervals. The step therefore enters the interior
of $K$. This completes the proof.

\section{Rounding with a common displacement}\label{sec:rounding}

We now turn to the general linear-measurement model $K=C\cap A^{-1}(Y)$ of
Theorems~\ref{thm:omit}--\ref{thm:many}, with $C=[-1/2,1/2]^d$ and
$A\colon\R^d\to\R^r$ surjective. We call a coordinate \emph{fixed} at $x\in C$
when $|x_i|=1/2$ and \emph{free} otherwise. A corner agreeing at the fixed
coordinates belongs to the smallest cube face containing $x$. A light inward at
that corner sends $x$ into $\intr C$ for all sufficiently short positive steps.
For the image constraint, merely reaching $Y$ in a unit step may leave the
whole segment on its boundary. The following observation resolves all such ties
at once.

\begin{lemma}\label{lem:generic}
Let $Z\subseteq Y$ be a full-dimensional polytope and let
$\mathcal L$ be a finite set of vectors in $\R^r$. There exist
arbitrarily small $w\in\R^r$ such that for every $L\in\mathcal L$
and $y\in Y$,
\[
 y+L+w\in Z\quad\Longrightarrow\quad
 y+t(L+w)\in\intr Y\qquad(0<t<1).
\]
\end{lemma}

\begin{proof}
For each nonempty proper face $G$ of $Z$ let $\pi_G$ be the
quotient map by $\operatorname{span}(G-G)$ and write $g_G$
for the image point of $G$. Avoid the conditions
\[
 g_G-\pi_G(L+w)\in\partial\pi_G(Y)
 \qquad(L\in\mathcal L),
\]
where $G$ ranges over those faces. Each excluded set is closed
with empty interior since the quotient map is open and the
boundary in the quotient has empty interior. Finitely many
such sets can be avoided in any open ball.

If the conclusion fails, a supporting hyperplane of $Y$ at
the intermediate point contains both endpoints, also in the
case of a constant segment. It cuts out a nonempty proper face
$G$ of $Z$ containing $y+L+w$. Its normal vanishes on
$\operatorname{span}(G-G)$, so it gives a nonzero supporting
functional of $\pi_G(Y)$ at $\pi_G(y)=g_G-\pi_G(L+w)$.
This was excluded.
\end{proof}

We may always lift $w$ to a small
$u\in\R^d$ with $Au=w$ using a fixed linear right inverse.

\paragraph{An extreme point in the fiber.}
For $x\in K$ choose an extreme point $p$ in the part of $C$
where $Ap=Ax$ and $p$ agrees with $x$ on its fixed coordinates.
This is a nonempty compact polytope contained in $K$.
The columns at the free coordinates of $p$ are independent.
A dependence would allow motion in both directions preserving
all the conditions. Extend these columns to a column basis $B$.

\paragraph{A light at every corner.}
Put $Z=\conv\bigcup_B(c+Z_B)$, a full-dimensional polytope
in $Y$, and fix $z\in\intr C$ with $Az=c$. Use
Lemma~\ref{lem:generic} with $L=c-Ab$ for all cube corners $b$.
Take $w$ small enough that $z+u\in\intr C$ and the coefficients
$\beta_j$ of $w$ in every basis have modulus below $1/4$.
Use the directions $D_b=z+u-b$.

Given $x$, take $p,B$ as above. Round each $p_j+\beta_j$ for
$j\in B$ to the nearer endpoint $b_j$, taking either in a tie.
Outside $B$ put $b_j=p_j$. This preserves all fixed coordinates
of $p$ and hence of $x$. The errors
$e_j=p_j+\beta_j-b_j$ for $j\in B$ have modulus at most $1/2$.
Consequently
\[
 Ax+AD_b=c+\sum_{j\in B}e_j a_j\in c+Z_B.
\]
Lemma~\ref{lem:generic} and the fixed signs prove the first assertion of
Theorem~\ref{thm:omit}.

\section{Saving all the corners of one face}\label{sec:depart}

We first prove a statement for a face which can meet $K$.
Its useful feature is that the set of targets is separated from
that face. Use the maximum norm for distances.

\begin{lemma}\label{lem:depart}
Let $H$ be a nonempty cube face. Suppose for every coordinate $i$
fixed at $\sigma_i/2$ on $H$, with $\sigma_i\in\{-1,1\}$, that
\[
 \sup\{\sigma_i z_i:z\in\intr C,\ Az=c\}\ge 0 .
\]
For every compact $X\subseteq K$ disjoint from $H$, one light
inward at each corner outside $H$ suffices to serve $X$.
\end{lemma}

\begin{proof}
We may assume $X$ nonempty. By reflecting and permuting
coordinates let $H$ fix the first $k\ge1$ coordinates at $1/2$.
Use $a_i$ for the columns in these coordinates. Take $M\ge1$
bounding the absolute coefficients of each column expanded in
each column basis. Choose numbers satisfying
\[
 0<\delta_1<\cdots<\delta_k<\min(1/4,\operatorname{dist}(X,H)),
 \qquad dM\delta_{i-1}<\delta_i/8\quad(2\le i\le k).
\]
Put $\varepsilon_i=\delta_i/2$. For each $i\le k$ take
$z^{(i)}\in\intr C$ with $Az^{(i)}=c$ and
$z^{(i)}_i>-\varepsilon_i$.

For a corner $b$ outside $H$ let $i$ be its first negative
coordinate. Then $i\le k$. Writing $\mathbf e_i$ for a unit
coordinate vector, use
\[
 D_b=z^{(i)}-b-(1/2-\varepsilon_i)\mathbf e_i+u .
\]
Before adding $u$ all required signs are strict, including the
positive sign at $i$. Use Lemma~\ref{lem:generic} for the same $Z$
as in Section~\ref{sec:rounding}, now with the shifts
$L=c-Ab-(1/2-\varepsilon_i)a_i$
for these corners. Choose $w$ so small that $u$ preserves
the signs and all coefficients of $w$ in every basis have
modulus below $\delta_1/8$.

For a target $x\in X$ let $i\le k$ be the first index with
$1/2-x_i\ge\delta_i$. Such an index exists by separation from
$H$. Set $b_j=1/2$ for $j<i$ and $b_i=-1/2$. This agrees with
every fixed entry so far. Write $s=x_i+\varepsilon_i$, so that
$|s|\le1/2-\varepsilon_i$. We must choose the remaining bits
to place
\begin{equation}\label{eq:aux}
 Ax+AD_b
 =c+w+\sum_{j<i}(x_j-1/2)a_j+s a_i+\sum_{j>i}(x_j-b_j)a_j
\end{equation}
in $Z$.

Allow the coefficient $s$ to move toward zero while compensating
in the tail. More precisely, require
\[
 t a_i+\sum_{j>i}p_j a_j=s a_i+\sum_{j>i}x_j a_j,
\]
with $t$ between $0$ and $s$, $|p_j|\le1/2$ and $p_j=x_j$ on
the fixed tail entries of $x$. Choose an extreme minimizer of
$|t|$, a linear objective on this interval. The original data
are feasible. The free tail columns are independent by extremality.
If $t\ne0$, adjoining $a_i$ preserves independence, since
otherwise $t$ could move toward zero by adjusting only free
entries. In all cases $|t|\le1/2-\varepsilon_i$.

Extend this independent set to a basis $B$. In that basis the
coefficients $\beta_j$ of $w+\sum_{j<i}(x_j-1/2)a_j$ have
modulus below $\delta_i/4$ by the threshold choices. For $j>i$
in $B$ round $p_j+\beta_j$ to the nearer endpoint, retaining
the other tail entries unchanged. The latter are already
endpoints. The rounded bits respect all fixed entries of $x$.
In \eqref{eq:aux} after subtracting $c$, the tail coefficients in
$B$ are $p_j+\beta_j-b_j$, of modulus at most $1/2$. At $i$
if present we have $t+\beta_i$ of modulus strictly less than
$1/2$. If $i$ is absent then $t=0$. The other coefficients are
just $\beta_j$. Thus \eqref{eq:aux} belongs to $c+Z_B$, and
Lemma~\ref{lem:generic} proves the claim.
\end{proof}

\paragraph{Checking the hypothesis.}
Suppose $c\pm a_i/2\in A(C)$. For every linear functional $f$
on $\R^r$,
\[
 f(c)+|f(a_i)|/2\le\frac12\sum_j |f(a_j)|.
\]
By separation this puts $c$ in $A(C\cap\{x_i=0\})$, whose
support function is the sum on the right with term $i$ deleted.
Interpolate the resulting preimage with an open-cube preimage
of $c$ to verify the supremum condition for either sign.
This proves the saving for a missing face by taking $X=K$.
The test is automatic if $c=0$, and also if $Y\subseteq A(C)$
since every nonzero column belongs to a basis. In either case
a proper $K$ misses a corner, giving strictness.

\section{Equality for arbitrary translations and a matrix test}\label{sec:equality}

We finish Theorem~\ref{thm:omit}. First replace $C$ by the
coordinate bounding box $p+LC$ of $K$, with $L$ diagonal with
entries in $(0,1]$. In coordinates $x=p+Lu$ the body becomes
$C\cap (AL)^{-1}(Y-Ap)$, since the smaller box contains $K$
and lies in the original cube. The column bases persist and
the corresponding boxes shrink inside the original ones.
The center $c-Ap$ has a preimage in $\intr C$ in the new
coordinates since the original open preimage was interior to
$K$. Thus \eqref{eq:base} still holds. It suffices to prove strictness
when the normalized body is a proper subset of $C$.

Resume the original notation, now with every coordinate attaining
both endpoints on $K$. Choose $z\in\intr C$ with $Az=c$ and reflect
coordinates to have $z_i\ge0$ for every $i$. Let $b$ be the
all-positive corner. If $b\notin K$, Lemma~\ref{lem:depart} with
$H=\{b\}$ suffices. Suppose $b\in K$.
For any face $H$ through $b$ it suffices to serve $K_H=K\cap H$
in the ambient body with at most $2^{\dim H}-1$ lights.
Indeed, the points served form a relatively open set in $K$,
by taking the union over positive step sizes. The compact
remainder misses $H$, so Lemma~\ref{lem:depart} serves it with at
most $2^d-2^{\dim H}$ more lights using the given $z$.

\paragraph{An edge.}
If an edge at $b$ meets $K$ only at $b$, take this edge as
$H$ and serve $b$ by one light. Otherwise every such edge
contains a nontrivial initial segment in $K$. Their convex hull
contains a full simplex at $b$, so every strictly negative vector
serves $b$ by entering its interior in a short step.

If a neighbor of $b$ is missing, take the edge to that neighbor
as $H$, say in coordinate $i$. Then $K_H=[b,y]$ with
$-1/2<y_i<1/2$. There is a $q\in\intr K$ with $q_i<y_i$ by
moving slightly inward from a minimizer of coordinate $i$.
The light $q-y$ serves $y$ and is strictly negative, so serves
$b$ as well. A common short step serves both endpoints and
hence the segment by convexity.

\paragraph{A face of dimension at least two.}
Assume all neighbors of $b$ belong to $K$. Choose a missing
corner $v$ with the fewest negative entries, say $k\ge2$.
Let $H$ be the smallest cube face containing $b$ and $v$.
Every corner of $H$ other than $v$ belongs to $K$ by minimality.
In the free coordinates translated to $[0,1]^k$, the section
$P$ representing $K_H$ misses zero and contains
\[
 Q_0=\{t\in[0,1]^k:\textstyle\sum_j t_j\ge1\}.
\]
Indeed the vertices of $Q_0$ are the nonzero binary words.
Two fractional entries would allow motion preserving the sum,
and a single fractional entry cannot make the sum one.

We adapt the cap construction in the proof of Schejter's
Theorem~6 \cite[p.~7]{S}, which traces to Wu's Proposition~7.1
\cite[pp.~18--19]{W}; for $k\ge3$ the relative count on this face
also follows from Schejter's Theorem~8 \cite[p.~9]{S}, since only
one corner is missing. We give the complete self-contained proof
including $k=2$ and the uniform tilt into the ambient interior in
arbitrary codimension.

Let $\rho=\min_{t\in P}\max_j t_j>0$ and choose
$0<\eta<\min(\rho,3/4)$. For each nonempty subset $J$ of the
$k$ coordinates take a tangent vector $D_J$ equal to $-\eta$
on $J$ and $1$ elsewhere in the free coordinates. For proper
$J$ use the closed patch in $P$ defined by
\[
 t_j\ge\min(\rho,3/4)\ (j\in J),\qquad
 t_j\le3/4\ (j\notin J).
\]
For the full set take the patch with all $t_j\ge3/4$.
These patches cover $P$: take all coordinates at least $3/4$
if there are any, and otherwise a singleton of maximum value.

On a proper patch, move for time $s=1-\max_{j\notin J}t_j$,
so $1/4\le s\le1$. All coordinates are then strictly positive
and at most one in value, and some coordinate equals one.
Since $k\ge2$, the sum exceeds one. Just before time $s$
the point is in $\intr Q_0$. Hence at time $s_0=1/8$ it lies
in $\intr P$ by convexity. On the full patch at time $s_0$
every coordinate lies strictly between $1/2$ and one, which
gives the same conclusion.

Return to the original coordinates, extending the vectors
by zero on the fixed entries. The union $E$ of the images of
these closed patches at time $s_0$ is compact in the relative
interior of $K_H$ in $H$. Take $y_0\in K_H$ and $q\in\intr K$.
For all sufficiently small $\lambda>0$ and all $y\in E$,
\[
 y+\lambda(q-y_0)
 =(1-\lambda)\left(y+\frac{\lambda}{1-\lambda}(y-y_0)\right)
   +\lambda q\in\intr K.
\]
The point in parentheses stays in $K_H$ uniformly, since the
perturbation is tangent to $H$ and tends uniformly to zero.
Thus the $2^k-1$ lights $D_J+(\lambda/s_0)(q-y_0)$ serve
$K_H$. Taking $\lambda$ small also preserves the strict signs
on the free coordinates. This proves strictness and completes
Theorem~\ref{thm:omit}.

\paragraph{A matrix test.}
For any finite real matrix $M$ with $d$ columns consider
$K=\{x\in C:Mx\le \tfrac12\mathbf 1\}$.
If for every row $j$ and every independent set $B$ of columns
\[
 \sum_{i\in B}|M_{ji}|\le1,
\]
then Theorem~\ref{thm:omit} applies with $c=0$. Indeed take the
column span as the image space and intersect the given coordinate
upper bounds there with a sufficiently large closed ball containing
$M(C)$. The row test places every basis box in this intersection.
Rank zero gives the full cube directly. For instance in dimension
five the columns $(1/3,i/20,i^2/100)$ for $1\le i\le5$ satisfy
the test since at most three columns are independent. The first
row cuts off the all-positive corner, so the bound is strict.

\section{When hitting the faces is exact}\label{sec:exact}

\paragraph{The lower bound.}
For $X\subseteq K$, write $m_K(X)$ for the least number of lights
serving $X$, counting a nonempty interior target set once.
Then $m_K(K)=I(K)$ since a short step at an interior point works
in any direction. Each light determines a cube corner by taking
the signs opposite to its nonzero entries and completing zeros
arbitrarily. Every served point must agree with this corner at
all fixed coordinates, since an interior point of $K$ lies in
$\intr C$. Thus $\tau(X)\le m_K(X)$.

\paragraph{The upper bound.}
Under the doubled inclusion $c+2Z_B\subseteq Y$ for every basis $B$, take a set
of $\tau(K)$ corners meeting every cube face meeting $K$. For $x\in K$ take the
extreme point $p$ in the fiber and the basis $B$ as in Section~\ref{sec:rounding}.
The smallest cube face of $p$ meets $K$, so contains a chosen
corner $b$. Take $z\in\intr C$ with $Az=c$. The light $z-b$
has all required signs at $x$ and
\[
 Ax+A(z-b)=c+\sum_{j\in B}(p_j-b_j)a_j
           \in\intr(c+2Z_B).
\]
Indeed $p$ agrees with $b$ at its fixed entries and every
remaining difference has modulus strictly below one. Convexity
therefore gives illumination for a sufficiently short step.
This proves $I(K)=\tau(K)$. When a corner is missing, the remaining
corners meet every positive-dimensional face and all singleton
faces meeting $K$. This gives strictness for proper $K$.

\paragraph{Restricted targets.}
Still under the doubled condition, define $X^*$ as the union
over $x\in X$ of all $p\in C$ with $Ap=Ax$ that agree with
$x$ at its fixed entries. The same proof gives
\[
 \tau(X)\le m_K(X)\le \tau(X^*).
\]
In particular equality with $\tau(X)$ holds if $X=X^*$,
or if the free columns at every $x\in X$ are independent,
in which case the fiber with the fixed bits prescribed is
a singleton. The equality fails for arbitrary subsets:
take $d=3$, $A(x)=x_1+x_2+x_3$, $Y=[-1,1]$, $c=0$, and
$X=\{\pm(1/3,1/3,1/3)\}$. Both points are interior to the
cube, so $\tau(X)=1$, but they lie on opposite supports of $K$
and need two lights.

\paragraph{Sharpness of doubling.}
Let $1\le\lambda<2$. In dimension two take $A(x)=x_1+x_2$,
$Y=[-\lambda/2,\lambda/2]$, $c=0$, and $t=(\lambda-1)/2$.
Only two square corners belong to $K$, and together they meet
every edge. Thus $\tau(K)=2$. Three points are pairwise
antipodal in $K$:
\[
 (1/2,-1/2),\qquad (t,1/2),\qquad (-1/2,-t).
\]
Use the second coordinate for the first pair, the first
coordinate for the first and third points, and the sum for
the last pair. Opposite supports require incompatible strict
derivatives, giving $I(K)\ge3$. The following table assigns
the six vertices to three lights; the coordinate signs and
the change of the sum verify each entry.
\[
\begin{array}{c|cc}
 \text{light}&\multicolumn{2}{c}{\text{vertices}}\\ \hline
 (-2,1)&(1/2,-1/2)&(1/2,t)\\
 (1,-2)&(t,1/2)&(-1/2,1/2)\\
 (1,1)&(-1/2,-t)&(-t,-1/2)
\end{array}
\]
Serving all vertices suffices. In a convex combination a
successful step at one vertex of positive weight can be scaled
by that weight to enter the interior.

This hexagon also explains why the lights in Theorem~\ref{thm:omit}
may depend on the omitted corner. With the positive corner
omitted, only the light at $(1/2,-1/2)$ has the correct first
sign at $(1/2,t)$ among the remaining corners, so its coordinate
sum must be negative. With the negative corner omitted, only
the light at $(1/2,-1/2)$ has the correct second sign at
$(-t,-1/2)$, so its sum must be positive.

In the product of $r$ copies use $A$ taking the $r$ disjoint
pair sums and $Y=[-\lambda/2,\lambda/2]^r$. Every basis box
is the centered unit $r$-cube. There are $2^r$ retained corners,
and they hit every meeting face by the product description of
cube faces. Products of the three-point sets give $3^r$ pairwise
antipodal points by looking in a factor where two tuples differ.
Products of the direction lists give $3^r$ lights by shortening
the steps to a common positive value. This proves the remaining
assertion of Theorem~\ref{thm:exact}.

\paragraph{The low-rank count.}
We now prove Corollary~\ref{cor:small}. Already under \eqref{eq:base}, an
inclusion-minimal cube face $F$ meeting $K$ has fewer than $r$ free
coordinates. Every point of $F\cap K$ lies in the relative interior of $F$. A
dependence among the free columns would allow motion preserving the image until
a smaller face is reached. If there were $r$ free coordinates then $A$ would
map $F$ bijectively onto a translate of $Z_B$ with these columns. This
translate meets $Y$ but its boundary misses $Y$, so by convexity all of $Y$
lies in its interior. This is impossible by \eqref{eq:base}, for example by
comparing widths in a basis coordinate.

For $r\le2$, the minimal faces are therefore the $N$ retained
corners and exactly the edges in Corollary~\ref{cor:small}.
For $r=1$ there are no such edges, so $\nu_{\mathrm{edge}}=0$. In rank two
their graph is bipartite by the parity of the number of positive coordinates.
By Lemma~\ref{lem:konig}, the minimum size of a vertex cover equals the
maximum matching size $\nu_{\mathrm{edge}}$.

Under doubling this gives $I(K)=\tau(K)=N+\nu_{\mathrm{edge}}$. Choose the
retained corners and a point of $K$ on each matched edge.
Their minimal faces are disjoint in pairs. Two disjoint cube
faces must fix some common coordinate oppositely, giving the
claimed antipodality. The product argument above proves the
last assertion of Corollary~\ref{cor:small}.

\section{Sharp comparisons in rank one}\label{sec:rank-one}

We prove Theorem~\ref{thm:ratio}. Reflect and translate coordinates, and translate $Y$ accordingly, to write
\[
 K=\{x\in[0,1]^d:L\le f(x)\le U\},\qquad
 f(x)=\sum_{i=1}^d a_i x_i,\quad a_i\ge0,\quad S_{\mathrm{tot}}=\sum_{i=1}^d a_i.
\]
Here $[L,U]$ is the interval after intersection with $[0,S_{\mathrm{tot}}]$,
and $L<U$ since $K$ has interior. Write $W=U-L$ and
$M=\max_i a_i>0$. If the original $c=0$ or $Y\subseteq A(C)$,
then $W\ge M$. Indeed in the first case even after intersection
the slab contains the interval of length $M$ centered at
$S_{\mathrm{tot}}/2$, and in the second there is no loss of width.

\paragraph{Arbitrary translations.}
Write $R$ for the retained binary words. We have $\tau(K)=|R|$
by minimality of meeting faces in rank one, proved in Section~\ref{sec:exact}.
Every nonbinary vertex of $K$ lies inside a cube edge, since
two free coordinates allow motion preserving $f$. Each such
edge contains a retained corner, and at most one nonbinary
vertex, as the intersection is a segment containing an endpoint.
Thus there are at most $(d+1)|R|$ vertices, which suffices for
the first bound.

For $1\le\lambda<2$ take all weights one and choose
$\lambda/2<t<1$. Before clipping use the interval
$[t-\lambda,t]$, whose center lies in $(0,d)$ and which deliberately clips the
image interval $[0,d]$. This satisfies the translated inclusion with dilation
$\lambda$. The resulting simplex $f(x)\le t$ in $[0,1]^d$ retains just
the origin. Any two distinct simplex vertices lie on opposite
supports, as seen from the barycentric coordinate of one of them.
Thus $I(K)=d+1$ and $\tau(K)=1$.

\paragraph{Lifting a slab.}
Now assume $W\ge M$. We first take all weights positive.
Add a coordinate $s$ and take the hyperplane section
\[
 f(x)+Ws=U,\qquad (x,s)\in[0,1]^{d+1},
\]
affinely equivalent to $K$. Since $0\le L<U\le S_{\mathrm{tot}}$ and
$a_i\le M\le W=U-L$, we have $a_i\le W\le U\le S_{\mathrm{tot}}\le (S_{\mathrm{tot}}+W)-a_i$
for every $i$, and $W\le U\le S_{\mathrm{tot}}=(S_{\mathrm{tot}}+W)-W$, so every
coordinate of $(x,s)$ attains both $0$ and $1$ on the section. By
Theorem~\ref{thm:one}, $I(K)=b+\nu$, where $b$ counts the binary points on the
hyperplane and $\nu$ is the maximum matching size on $(d+1)$-cube edges whose
endpoints lie strictly on opposite sides of the hyperplane.

\paragraph{Counting corners used twice.}
Assign each binary point and each matched edge to a word in
$R$. A binary point projects to a word on one of the cuts.
An edge in the $s$ direction projects to a word strictly
between them. A horizontal crossing at $s=1$ goes from below
$L$ to strictly between $L$ and $U$, since no step exceeds $W$.
At $s=0$ it goes from strictly between the cuts to above $U$.
Assign each horizontal edge to its strictly intermediate word.

There are at most two assignments at any word. A double
assignment requires horizontal matched edges at both levels.
Indeed a vertical edge occupies both copies, and a word on a cut
can receive only its binary point. Let $D\subseteq R$ be the
set receiving two assignments. For $x\in D$ write its matched
outer neighbors as
\[
 y_x=x-\mathbf e_i,\qquad z_x=x+\mathbf e_j,\qquad
 f(y_x)<L,\quad f(z_x)>U .
\]
The sets $P=\{y_x:x\in D\}$ and $Q=\{z_x:x\in D\}$ are disjoint (since
$f<L$ on $P$ and $f>U$ on $Q$) and each has size $|D|$ by the matching.
For a word $v\in R$ let $p(v),q(v)$ count its cube neighbors in $P,Q$
respectively.

For each $x\in D$, the word $y_x$ has at least $1+q(x)$
neighbors in $R$. Besides $x$, every neighbor $x+\mathbf e_h\in Q$
of $x$ has $x_h=0$ whereas $x_i=1$, so $h\ne i$ and $y_x+\mathbf e_h$ is a
distinct binary word in $R$, since
\[
 L=U-W<f(x+\mathbf e_h)-a_i=f(y_x)+a_h<L+W=U .
\]
Likewise $z_x$ has at least $1+p(x)$ neighbors in $R$. Counting
the incidences from each side gives
\[
 \sum_{v\in R}(p(v)+q(v))
 \ge 2|D|+\sum_{x\in D}(p(x)+q(x)).
\]
Canceling the common terms and using the degree $d$ gives
$2|D|\le d(|R|-|D|)$. Hence
\[
 I(K)=b+\nu\le |R|+|D|
 \le \left(1+\frac d{d+2}\right)\tau(K).
\]
Zero coefficients split off segment factors. The antipodal
certificate and product lighting list show that each such
factor doubles $I(K)$, and the retained corners double as well.
The stated bound follows since $1+d/(d+2)$ increases with $d$.

\paragraph{Even dimensions.}
Let $d=2m$, take all weights one and use
$[L,U]=[m-\lambda/2,m+\lambda/2]$ for $1\le\lambda<2$.
This corresponds to the original $c=0$ and lies in the image
of the cube. The retained words are the $m$-sets, identifying
a word with the set of its ones. Each gives a vertical crossing
edge. At $s=1$ the crossings join sizes $m-1$ and $m$, and
at $s=0$ they join sizes $m$ and $m+1$.

Partition the Boolean lattice into symmetric chains. For
completeness, start with the single empty set. From a chain
$S_a\subset\cdots\subset S_b$ on $n$ elements with $|S_i|=i$
and $a+b=n$, make a chain by appending $S_b$ augmented by
the new element. The augmented copies of $S_a,\ldots,S_{b-1}$
form another symmetric chain when nonempty. This partitions
all subsets at the next step.

On $2m$ elements every chain meets size $m$. On a nonsingleton
chain match its middle word to the preceding word at $s=1$
and to the following word at $s=0$. On a singleton chain take
the vertical edge. This yields
\[
 \binom{2m}{m}+\binom{2m}{m-1}
 =\left(1+\frac{m}{m+1}\right)\tau(K)
\]
matched edges, attaining the bound. In the product of $r$
copies use $r$ disjoint sums. The original centered basis
boxes are unit $r$-cubes and the image constraint is their
$\lambda$ dilation. The retained corners hit every meeting
face by factorization, while the antipodal certificates and
lighting lists multiply. This proves the claimed limit and
completes Theorem~\ref{thm:ratio}.

\section{Several omissions at once}\label{sec:many}

We return to the centered cube $C=[-1/2,1/2]^d$ and prove Theorem~\ref{thm:many}.
For $S$ empty use Theorem~\ref{thm:omit}.
Otherwise let $\rho>0$ be the minimum of the maximum-norm
distances from $K$ to the indicated missing faces through
$v\in S$. Enlarge $Z$ of Section~\ref{sec:rounding} by taking its convex hull
with all sets in the additional inclusion of Theorem~\ref{thm:many}.
These sets are images of boxes, so the enlarged $Z$ is still
a polytope inside $Y$.

Repeat the common displacement and rounding of Section~\ref{sec:rounding}
for all corners with this enlarged $Z$, taking every basis
coefficient of $w$ smaller in modulus than $\min(1/4,\rho/3)$, and write
$e_i=p_i+\beta_i-v_i$ ($i\in B$) for the rounding errors at the selected corner
$v$. Use only the lights $z+u-b$ at corners $b\notin S$.
Suppose the rounding at $p$ selects $v\in S$. Some coordinate
outside $J_v$ differs from $v$ at $p$ by at least $\rho$.
It belongs to $B$ because no coordinates outside $B$ changed.
Choose $j\in B\setminus J_v$ maximizing $t=|e_j|$ there.
Then $2\rho/3<t\le1/2$, so $p_j$ was free, as was $x_j$.
Put $\sigma=2v_j$. We have $e_j=-\sigma t$ since an overshoot
beyond the selected endpoint has size below $\rho/3$.

Flip coordinate $j$ to obtain $b=v^j\notin S$. The new light
still has the required signs at $x$. Put
\[
 R_0=\sum_{i\in B\cap J_v}e_i a_i,\qquad
 V_0=\sum_{i\in B\setminus(J_v\cup\{j\})}e_i a_i .
\]
The image after a unit step is
\[
\begin{aligned}
 c+\sigma(1-t)a_j+R_0+V_0
 &=(1-2t)(c+\sigma a_j+R_0)\\
 &\quad+2t\left(c+(\sigma/2)a_j+R_0+V_0/(2t)\right).
\end{aligned}
\]
The first point is in $Z$ by the additional inclusion. The
second belongs to $c+Z_B$ by maximality of $t$ outside $J_v$.
Lemma~\ref{lem:generic} gives illumination. For pairwise nonadjacent
missing corners each $J_v$ is empty. If $c\pm a_i\in Y$ for
every $i$, take the larger parity class among the missing
corners. This completes the proof of Theorem~\ref{thm:many}.

\section{Prescribing directions and testing squares}\label{V:common}

In this section, in Section~\ref{V:windows} and in Appendices~\ref{V:margin} and~\ref{V:pairsec}
the polytope $K$ is as in \eqref{slabs} with three slabs. We write $f,g,h$ for the three heights, in any order,
and $A$ for the $3\times d$ matrix of their coefficients. We call them the extra heights, to
distinguish them from the coordinates. The letter $m$ does not denote the number of slabs here.
In this section it counts the heights active at a point, and in Section~\ref{V:windows} it is a threshold.

We sometimes multiply the three extra heights by a common
factor, writing $H$ for their new upper endpoint. A reflection
of a height $Y$ replaces it by $H-Y$, including its constant
term. A low sign on $Y$ means that the light strictly increases
$Y$, and a high sign means a low sign on its reflection. We
can write all prescribed signs as low signs by local reflection.
For a target $p\in K$ write each active extra height in the
reflection vanishing at $p$. Its required sign is low in this
reflection. It suffices to improve all tight inequalities
strictly, since a sufficiently short step then enters the
interior. In particular a light from the orthant of any corner
of the smallest cube face $F$ containing $p$ has the right
coordinate signs. We make all choices of lights independently
of $p$.

\paragraph{Feasibility.}
If the low signs on a list of heights $Y$ are impossible in
the orthant at $b$, there is a combination
\begin{equation}\label{V:sep}
 W=\sum_Y \lambda_Y Y,\qquad
 \lambda_Y\ge0,\quad \max_Y\lambda_Y=1,\qquad
 W(b)=\max_C W\ge H .
\end{equation}
Indeed separate the image of the open orthant under the
linear parts of these heights from the open positive orthant.
These are cones, so a separating linear functional has
nonnegative coefficients and gives nonpositive derivative
on the inward orthant, hence on its closure. Normalize its
largest coefficient to one. At a point of $K$ where the
corresponding height attains $H$, all other heights are
nonnegative. This proves \eqref{V:sep}. Thus a sum of positive
parts strictly below $H$ at $b$ suffices for feasibility.
At a coordinate neighbor $b=e_i$ of the origin $v$ we also have
\begin{equation}\label{V:zero}
 W(v)\ge0
\end{equation}
in \eqref{V:sep}. Indeed $W$ is nonincreasing in all coordinates
except possibly $i$, and $K$ meets $x_i=0$.

Call $b$ \emph{exterior} if at least one extra height there
lies outside $(0,H)$, including equality at an endpoint.
Ordinary signs at exterior corners call for an increase below
$H/2$ and a decrease above $H/2$. Ties can be left free.
We may prescribe one tie if it is the only tie, since one
prescribed value is nonpositive in the low reflections and
the two remaining positive parts sum to less than $H$.
Leaving a sign free imposes no condition on the chosen light.

\paragraph{Reduction of a target.}
Suppose $m\ge1$ extra heights are active at $p$. On $F$ minimize
their sum subject to $Y\le0$ for each active reflection $Y$.
Choose an extreme point $q$ of the minimizers, possible by
compactness and feasibility at $p$. Its smallest cube face
$Q\subseteq F$ satisfies
\begin{equation}\label{V:face}
 \dim Q\le m-1\le2,\qquad
 \min_Y Y(b)\le0\quad\text{at every corner }b\text{ of }Q .
\end{equation}
Indeed a dependence of the columns on the free coordinates
would give a line segment through $q$ preserving all active
values. With $m$ independent columns we could decrease all of
them. If they were all positive at $b$, a small move from $q$
away from $b$ within $Q$ would decrease them all. In particular
every corner of $Q$ is exterior, and on a square all three rows
are active. When no extra row is active it suffices to retain
any one corner of $F$. This is automatic even if one corner
outside $K$ is omitted.

\paragraph{Exact range of the ordinary prescription.}
In the original units $H=1$, let $0<M_i<1$ bound the moduli
in the respective three rows. The nearer signs at exterior
corners, with a single tie set low at even coordinate sum
and high at odd sum in the original heights, suffice with
one light per orthant if
\begin{equation}\label{V:recip}
 1/M_1+1/M_2+1/M_3+1/\max_i M_i\ge6 .
\end{equation}
Here multiple ties are left free. At nonexterior corners
impose only coordinate signs. We show sharpness over all
dimensions even allowing arbitrary choices at ties.

A singleton or edge in \eqref{V:face} works by taking a nearest
corner to $q$. On a square suppose at every corner some
required value is at least $1/2$, and say the corresponding
row blocks that corner. Some row $J$ blocks an adjacent
pair, since if a row blocks opposite corners the other two
values sum to at least one. Use that pair as bottom edge
in local coordinates and put $q=(\alpha,\beta)$.

No row can block three corners. For example if $J$ also
blocks the upper left we must have $\alpha+\beta>1$, since
otherwise $q$ is in the triangle of the three blocked corners.
The value at upper right is at least $1/2-M_J$.
Interpolating on the triangle of that corner and its two
neighbors gives
$0\ge J(q)\ge1/2-(\alpha+\beta-1)M_J$.
The sum distance to upper right would be at most
$1-1/(2M_J)<1/2$, precluding any blocker there.

Vertical interpolation gives $\beta\ge1/(2M_J)>1/2$.
Thus no one row can block both top corners by the same
comparison from the top. For the distinct top blockers
$L,R$ from left to right we have
\[
 \alpha+1-\beta\ge1/(2M_L),\qquad
 1-\alpha+1-\beta\ge1/(2M_R).
\]
Adding gives $1/M_L+1/M_R+2/M_J\le6$. Under \eqref{V:recip}
equality holds throughout. Both bottom $J$ values equal $1/2$.
Each top blocker attains its full distance bound with both
coefficients saturated toward its top corner. Both are strictly
below $1/2$ at the bottom. Thus the single tie in $J$ receives
opposite signs at the two ends and one corner works.

If \eqref{V:recip} fails, use the largest bound as $M_J$.
Choose
\[
 \frac1{2M_J}<\beta<
 \min\left(1,\frac32-\frac1{4M_L}-\frac1{4M_R}\right),\qquad
 \frac1{2M_L}-(1-\beta)<\alpha<
 1+(1-\beta)-\frac1{2M_R}.
\]
The intervals are nonempty and $0<\alpha,\beta<1$.
Start the three rows in two coordinates $x,y$ with
\[
 L=M_L(\alpha-x+y-\beta),\quad
 R=M_R(x-\alpha+y-\beta),\quad J=M_J(\beta-y).
\]
To each row add its bound times the sum of a separate group
of new coordinates, at least the reciprocal of that bound in
number. At $x=\alpha,y=\beta$ each row can independently
traverse its full interval, and any one new coordinate can
run from zero to one with the others zero. Realize all
heights $1/2$ by equal interior entries within each group.
To attain the endpoints of either $x$ or $y$ fix the other
at its original value. The absolute initial values are at
most the respective bounds and negative ones can be offset
independently. This checks all hypotheses.

At $(\alpha,\beta)$ with the new coordinates zero all three
heights must increase and the new coordinates must increase.
Only four orthants qualify for the coordinate signs. Their
corners are exterior, since $R$ is negative at bottom left,
$L$ at bottom right and $J$ at the top. Yet $J>1/2$ at the
bottom and $L,R$ exceed $1/2$ at their respective top corners.
Every one of these ordinary prescriptions misses the target.
Thus the uniform threshold is exactly $2/3$ for this rule.

\section{A threshold depending on the other two heights}\label{V:windows}

Use upper endpoint $H=2T$ and coefficient cap $M$. Choose a
number $m$ with $2M/3<m<T$. At every exterior corner start
with ordinary signs. When exactly one height is in $[m,2T-m]$,
distinguish it and reflect the other two toward their nearer
endpoints. Denote their resulting values by $P_1,P_2<m$.
For each reflection of the distinguished row, count the parity
of the total number of reflections in this triple relative to
one fixed choice of the three rows. Prescribe low in the
reflection whose value is below its threshold in the table,
choosing either in equality. The thresholds sum to $2T$.
Put $E=P_1+P_2+3M$.
\[
\begin{array}{c|cc}
 &\text{even}&\text{odd}\\ \hline
 \min(P_1,P_2)<-M/3 & C_*(E)&2T-C_*(E)\\
 \min(P_1,P_2)\ge-M/3 & a& b=2T-a
\end{array}
\]
Here $m<a<T$ and $C_*$ is nonincreasing, takes values in
$[m,2T-m]$ and has Lipschitz constant $k$. The prescription
is feasible since some $P_i\le0$, the other is below $m$ and
the distinguished value in low form is at most $2T-m$.

\paragraph{Recognizing the rows.}
A missed required sign has value at least $m$. Suppose on a
square $Q$ from \eqref{V:face} each corner has some required
value at least $m$. Again some row $J$ reaches $m$ on an
adjacent pair by counting and the equal diagonal sums.
Use this edge as bottom, $q=(\alpha,\beta)$ and
$\rho=1-\beta$. We have
\begin{equation}\label{V:distances}
 \beta\ge m/M,\qquad \alpha+\rho\ge m/M,\qquad
 1-\alpha+\rho\ge m/M
\end{equation}
by interpolation and distance to the top corners.
Thus $\alpha,1-\alpha\le2-2m/M<m/M$ and $\rho<m/M$.
Each top blocker must strictly increase toward that corner
in both coordinates. They are distinct rows $L,R$ on the
left and right respectively, different from $J$, which
decreases vertically.

Only the designated blocker reaches $m$ at each corner.
Indeed at the top, $J$ is at most $M$ times the horizontal
distance from $q$, and the opposite top row is at most $M\rho$.
Each top row at the bottom is at most $M$ times the horizontal
distance from $q$. At each top corner both other rows have
values at least $m-M>-M/3$, by comparison one step away.
At bottom right $L$ is strictly below $-M/3$. In fact, for
its horizontal and vertical coefficients $-p,r$ with $p,r>0$,
\[
 \alpha p+\rho r\ge m,\qquad
 L(1,0)\le-(1-\alpha)p-\beta r<-m/2
\]
since $(1-\alpha)/\alpha$ and $\beta/\rho$ exceed $1/2$.
The same holds for $R$ at bottom left. Thus the table
distinguishes bottom from top. The other two reflections
are exactly those required, so a missed sign has to reach
its threshold with one common parity for the square. A value
above $2T-m$ reaches that threshold in any case.

\paragraph{Weighted comparison.}
Let $l=L(0,1)$ and $r=R(1,1)$. Write the two top rows'
horizontal coefficients as $-(M-X_L),M-X_R$ and the
vertical ones as $M-Y_L,M-Y_R$. These four deficits
are nonnegative. Put $X=\alpha X_L+(1-\alpha)X_R$ and
$Y=Y_L+Y_R$. The values at $q$ give
\[
 l+r+X+\rho Y\le M(1+2\rho),\qquad J(\alpha,0)\le M\beta.
\]
The two bottom arguments of $C_*$ from left to right are
\[
 E_0=l+r+Y+X_R,\qquad E_1=l+r+Y+X_L.
\]
Suppose all four corners miss. For odd parity $l,r\ge b$,
so $E_0,E_1\ge2b$ and
\begin{equation}\label{V:odd}
 3M\ge l+r+2J(\alpha,0)\ge2b+2(2T-C_*(2b)).
\end{equation}
For even parity $l,r\ge a$, giving $\rho\ge a/M-1/2$.
Use the Lipschitz bound and interpolate the two bottom
thresholds with weights $1-\alpha,\alpha$. This gives
\[
 J(\alpha,0)\ge C_*(2a)-k(l+r-2a+Y+X).
\]
Consequently
\begin{align}
 3M&\ge l+r+X+\rho Y+2J(\alpha,0) \notag\\
   &\ge 2a+2C_*(2a)+(1-2k)(l+r-2a+X)+(\rho-2k)Y .
 \label{V:even}
\end{align}

\paragraph{Choice for omission.}
For small $\varepsilon>0$ take
\begin{equation}\label{V:narrow}
 M=1+\varepsilon,\quad T=3/4,\quad t=100\varepsilon,\quad
 m=T-2t,\quad a=T-t,\quad b=T+t .
\end{equation}
Use $C_*(2a)=T+t+2t/32$ and $C_*(2b)=T+t-2t/32$, 
linear between and constant outside. Then $k=1/32$,
$a/M-1/2>2k$ for small $\varepsilon$, and both right sides
are at least $3+t/8>3M$. We will use this conclusion on
squares where the failures persist under the table alone.

\section{Moving intervals: directions and vertices}\label{Z:dirs}

In Sections~\ref{Z:dirs} to~\ref{Z:two} and in Appendices~\ref{Z:strictapp} and~\ref{AA:app}
the polytope $K$ is as in \eqref{moving}, and $C=[0,1]^{d-1}$ is the base cube.

We choose directions over base corners. Such a direction must point
strictly inward in all base coordinates at the corner. Its last
velocity is unrestricted. At an open corner take two directions,
one increasing every height and one decreasing every height. This is
possible by using last velocities of opposite signs and sufficiently
large absolute value. We call them \emph{pure}. At any point with the corresponding base
constraints, these directions handle the cases when only lower ends
or only upper ends are tight, respectively.

At any base point $b$ write
\[
 D_i=A(b)-L_i(b),\qquad E_i=U_i(b)-B(b).
\]
Thus $D_i,E_i\ge0$ and $D_i+E_i=s_i+g(b)$. A lower request means
increasing the corresponding height and an upper request means
decreasing it. We also call them \emph{plus requests} and \emph{minus requests}.

\begin{lemma}\label{Z:mid}
Let $\theta$ satisfy \eqref{Z:threshold}. At a crossed corner $b$ one
direction with strictly inward base signs serves all lower requests with
$D_i<\theta+g(b)/2$ and upper requests with $E_i<\theta+g(b)/2$.
\end{lemma}
\begin{proof}
The lists are disjoint by \eqref{Z:threshold}. Reflect the upper
requests so all requested functions are to increase. At
$(b,T)$ with $T=(A(b)+B(b))/2$ the requested values
$(T-L_i(b))/s_i$ and $(U_i(b)-T)/s_i$ are strictly below
$\theta/s_i$. A maximizing lower and minimizing upper are both
requested and nonpositive. Thus the sum of the positive parts
is strictly below one.

If no such direction existed, the convex cone of vectors of
requested derivatives on base-inward directions and the open
positive orthant would be disjoint. Separation gives a nonzero
nonnegative combination of requested functions whose derivative
is nonpositive on that cone of directions. It is independent of $t$
by the unrestricted last velocity and attains its maximum on
$C\times\mathbb R$ at $(b,T)$ by continuity on the closed inward
cone. Normalize the largest coefficient to one. The maximum would
be below one, although the corresponding height after any reflection
attains one on $K$ and all the others are nonnegative there.
\end{proof}

\begin{lemma}\label{Z:open}
If all corners are open then \eqref{H} holds. More generally,
at any open corner $b$ with $g(b)>\min_C g$, a single direction
can serve the entire fiber over $b$.
\end{lemma}
\begin{proof}
Choose a point with smaller $g$. For each lower attaining $A(b)$
and each upper attaining $B(b)$ the difference has strictly negative
derivative toward that point. Perturb slightly into the open inward
cone and put the last velocity strictly between the largest of those
lower derivatives and the smallest upper derivative. This handles
the entire fiber, including its two ends since they are distinct.

If every corner is open then $g<0$ throughout $C$ by convexity.
When $g$ is nonconstant choose a corner maximizing $g$ and use the
saving there. At any point over a different base point its smallest
cube face contains another corner, whose two directions suffice.
If $g$ is constant then one affine difference $L_i-U_j$ equals it
identically, since finitely many proper affine hyperplanes cannot
cover $C$ in its affine span. Those same two endpoints determine
the whole fiber everywhere, giving a box after an affine change.
A parallelotope needs and admits $2^d$ lights by the mutually
incompatible corner signs on a cube.
\end{proof}

It suffices to illuminate the vertices. In a convex combination
a direction illuminating any positively weighted vertex works
after scaling its step by that weight. Fix a vertex $(p,t)$ and
let $I,J$ be the sets of tight lower and upper ends, respectively.
Call the vertex \emph{pure} if only one of $I,J$ is nonempty, and \emph{mixed} if both are.
Let $F$ consist of the $f$ fractional coordinates of $p$. Every
corner agreeing with $p$ off $F$ gives the required base signs.
A direction serving the requests $I,J$ there illuminates $(p,t)$
by a sufficiently small step.

\begin{lemma}\label{Z:move}
The columns on $F$ are independent, $f\le m-1$ and $|I|+|J|\ge f+1$.
If $I,J$ are both nonempty there is a base point $q$ agreeing
with $p$ off $F$, with at most $m-2$ fractional coordinates, such that
\[
 L_i(q)=A(q)\quad(i\in I),\qquad
 U_j(q)=B(q)\quad(j\in J),\qquad g(q)\ge0 .
\]
\end{lemma}
\begin{proof}
On the $f$ free coordinates and $t$ the tight equations have rank
$f+1$, or a small motion both ways would be possible. In particular
$|I|+|J|\ge f+1$. A dependence of columns on $F$
would give a motion making all lower velocities equal, so choosing
that common last velocity would contradict the rank. Each row has
at most one tight end. This proves the first assertions.

Take $q=p$ if $f\le m-2$. Otherwise all $m$ ends are tight, one
per row. Prescribe velocity one for $L_i-t$ on all $i\in I$ and
zero for $U_j-t$ on all $j\in J$. The square system is nonsingular
and some base coordinate moves since both kinds occur. Stop when the
first moving base coordinate reaches its endpoint. The lower group
has moved up relative to the last coordinate and the upper group
has remained fixed relative to it. Their other endpoints are displaced
outward by their lengths. This gives all the assertions. The
auxiliary point is allowed to lie outside $K$.
\end{proof}

\begin{lemma}\label{AA:compat}
Let $m=4$, and rescale $t$ so that the shortest length is one.
At a flat or positive corner, call a pair of nonempty plus and
minus lists compatible if $U_j-L_i<1$ for every plus $i$ and
minus $j$. For each such pair there is a direction with
the prescribed base signs serving it. Moreover at most three directions at the corner
suffice so that every compatible pair is served by one of them.
\end{lemma}
\begin{proof}
Add a fixed maximizing lower $r$ and minimizing upper $l$ to the
two lists. This preserves compatibility by extremality and no
row can have both signs since $s_i\ge1$. Starting each time from
these two signs alone, make one of the following choices.
\begin{enumerate}
\item Add all other plus signs $i$ with $U_l-L_i<1$.
\item Add all other minus signs $j$ with $U_j-L_r<1$.
\item If the two remaining rows admit an order $i,j$ with
$U_j-L_i<1$, add plus $i$ and minus $j$.
At most one order works since the two differences sum to $s_i+s_j$.
\end{enumerate}
These choices include every compatible pair of lists, each
within a single choice.

Use $(t-L_i)/s_i$ for a plus and $(U_j-t)/s_j$ for a minus,
requesting positive derivatives. If any choice were infeasible,
the image of the open base-inward cone of directions under this
derivative map would be disjoint from the open positive orthant.
Separation gives a nonzero nonnegative combination of requested
functions with nonpositive derivative on that cone. Independence
of $t$ follows from the unrestricted last velocity. By continuity
on the closed cone, the combination attains its maximum over the base
cube times the real line at this corner, at any last coordinate.
Normalize its largest multiplier to one. The maximum must be at
least one since the corresponding function attains one on $K$
and all these functions are nonnegative there.

On dividing the multipliers by the respective lengths, the sums
on the two sides agree by independence of $t$. For a singleton
side this common sum is positive and at most one. The combination
equals the common sum times a weighted average of $U_j-L_i$
across the lists, hence is below one. For the third choice evaluate
at a last coordinate in $[B,A]$ between $L_i$ and $U_j$ inclusive,
in either order. Such a point exists since $B\le U_j$ and $L_i\le A$.
The two extreme terms are nonpositive and the remaining positive
parts total at most $\max(0,U_j-L_i)<1$, again a contradiction.
\end{proof}

\section{Changing widths with fixed facet normals}\label{Z:fansec}

The following linear test can also apply when some $c_j>\min_i s_i$.
It concerns the given forms, keeping the same normal fan, that is,
the cones of linear functionals maximized on the respective faces.
Put $H_i(x,t)=t-L_i(x)$. For an affine form $f$, fix two vertices
$X_f^+,X_f^-$ maximizing and minimizing it on $K$. Given points
$Y_X\in\mathbb R^d$ indexed by the vertices, write
\[
 W_f(Y)=f(Y_{X_f^+})-f(Y_{X_f^-}).
\]
For every facet $F$ of $K$ choose its outward normal $n_F$.
Consider the following system in the points $Y_X$ and numbers $b_F$.
\begin{align}
 n_F\cdot Y_X&\le b_F\quad\text{for all }F,X,
     \quad\text{with equality for }X\in F,\label{Z:incidences}\\
 W_{H_i}(Y)&>c_j W_{x_j}(Y)\quad\text{for all }i,j.\label{Z:widths}
\end{align}

\begin{proposition}\label{Z:fan}
For $m=4$, feasibility of \eqref{Z:incidences}--\eqref{Z:widths}
implies \eqref{H}. Feasibility is equivalent to existence of a polytope
with the same normal fan satisfying the strict spread hypothesis
of Theorem~\ref{four}(b) after using the true ranges of the given
forms and normalizing each base range to $[0,1]$.
\end{proposition}

\begin{proof}
We may impose strict inequalities in \eqref{Z:incidences} for
$X\notin F$. Indeed add a small positive multiple of the original
assignment $Y_X=X$ with its supporting constants. This preserves
the finitely many strict comparisons in \eqref{Z:widths}.

With these strict inequalities the halfspaces $n_F\cdot y\le b_F$
form a polytope $Q$ with interior. The average of the assigned points
is strictly feasible and there is no nonzero recession direction
because $K$ is bounded. Each $Y_X$ is a vertex since its incident
normals span. Its normal cone is exactly that of $K$ at $X$.
Indeed for either polytope the linear parts maximized there are
precisely the nonnegative combinations of the active normals.
A vector outside that finitely generated closed cone can be separated
by a direction nonpositive on the active normals, giving a feasible
small step that increases the corresponding function.
Thus every linear functional attains its maximum on $Q$ at some
$Y_X$, by using a maximizing vertex of $K$. It follows by separation
that $Q$ is the convex hull of the $Y_X$. Its vertex cones, and hence
their faces forming the normal fan, are unchanged.

The width of $f$ on $Q$ equals $W_f(Y)$ by the same argument
for $f$ and $-f$. Using the actual ranges of the forms $x_j,H_i$
describes $Q$ exactly since they supply all facet directions.
Normalizing base ranges multiplies each $c_j$ by $W_{x_j}(Y)$.
Thus \eqref{Z:widths} is precisely the asserted strict test.
Conversely a polytope with that fan and the stated property gives
a solution by matching the vertex cones and using its supporting
constants.

In the original coordinates, corresponding vertices admit exactly
the same illuminating directions by the equal active normals.
Thus $I(K)=I(Q)$. Being a parallelotope is also preserved, as it
amounts to having exactly $d$ unoriented facet directions for a
bounded full-dimensional polytope. Theorem~\ref{four} gives
\eqref{H} by affine invariance.
\end{proof}

\section{One direction per crossing}\label{Z:one}

We give a rounding observation for an arbitrary number of free
coordinates. Write $\rho_c(x,b)=\sum_j c_j|x_j-b_j|$.

\begin{lemma}\label{Z:prefix}
Suppose $x$ is in the open unit cube on a nonempty index set $F$
with positive weights $c_j$. Call a corner near if its weighted
distance from $x$ is at most $\frac12\sum_{j\in F}c_j$.
Then $x$ is a convex combination of near corners and at most one
other corner, whose weight is less than $1/2$. If needed, this other corner can be chosen adjacent
to a near one.
\end{lemma}
\begin{proof}
Reflect so $x_j\le1/2$. A set of ones gives a near corner precisely
when its weight with coefficients $a_j=c_j(1-2x_j)$ is at most
half the total $a$-weight. If the total is zero all corners are near.
Otherwise take the shortest prefix $H$ in nonincreasing order of
$x_j$ exceeding half this weight. Choose $H$ or its complement
with equal probability. Within the chosen set keep the indices
with $x_j>u$ for a common uniform $u\in[0,1/2]$. Each index has
probability $x_j$ of being kept. A subset of the complement is near,
and within $H$ only the entire prefix can be far, since every
proper subprefix is near. Removing the last member gives a near
neighbor. The far outcome has probability strictly below $1/2$,
since $H$ contains a positive weight, hence a coordinate with
$x_j<1/2$, and selection of the entire prefix requires $u$ to
lie below this value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Z:weighted}]
Take the two pure directions at open corners and the midpoint
direction of Lemma~\ref{Z:mid} at each crossing.
If a vertex has only one kind of request, first consider the
case when all $m$ ends of that kind tie. For $f\le m-2$ a nearest
corner has weighted distance at most $\theta$ by \eqref{Z:crit}.
For $f=m-1$ drop a smallest spread and apply \eqref{Z:crit} to the
others to get
\[
 \frac12\sum_{j\in F}c_j\le \frac{m-1}{m-2}\theta<2\theta .
\]
In either case the nearest corner is open, since every lower-minus-upper
gap starts at most $-2\theta$.

Otherwise a vertex with just one kind of request has $f\le m-2$.
A nearest corner works if its distance is below $\theta$, since the
required ends at $p$ are tied at the corresponding extreme. Thus
we need consider only $\sum_{j\in F}c_j=2\theta$ with every free
coordinate equal to $1/2$. Indeed each free column is nonzero
by independence and has positive spread. Reverse $t$ and interchange
the ends if necessary so only lower ends are requested. The
midpoint prescription is invariant under this reversal.

If every corner of this face failed, all would be crossed.
At each one some requested $i$ would have $D_i\ge\theta+g/2$,
hence $D_i=\theta$ and $g=0$. This requires a difference $L_l-L_i$
to start at zero and gain the full spread in every coordinate
toward that corner. In particular the coefficient vectors of
requested rows on $F$ include all $2^f$ corners of the product
of the coefficient ranges, since each missed row is minimal
in the respective signed coordinates. For $f=m-2$ we have
$2^f\ge m$, forcing all rows requested or an impossibility.

If $f<m-2$, the columns on $F$ span all columns of $\Delta$, since
adjoining any independent column would exceed the budget.
The coefficients of any other row on $F$ are a convex combination
of those of requested rows. The same combination gives that row's
coefficients on every column. Indeed subtract the coefficients
of $L_1$ from every row, preserving the relation, and use the
column span. A row not attaining the maximum at $p$ would therefore
stay strictly below that convex combination of lower ends everywhere,
contradicting attainment of its lower end on $K$. This proves coverage
for one kind of request.

For mixed requests take $q$ as in Lemma~\ref{Z:move}, writing $F'$
for its fractional coordinates. If $F'$ is empty, $q$ is crossed
and the required distances $D_i,E_j$ there are zero. Otherwise
apply Lemma~\ref{Z:prefix} in its face. Every near corner has weighted
distance at most $\theta$. At any near crossing the requested
$D_i,E_j$ are therefore at most $\theta$. A failure requires $g=0$
there, weighted distance exactly $\theta$ and some requested distance
equal to $\theta$. By reversal assume a lower request $i$ fails.
For any $j\in J$ the difference $U_j-L_i$ started nonpositive
at $q$ and has reached at least $\theta$. It started at zero,
and every coefficient attains its full spread in the direction
toward that corner. Since this distance is at most half the sum
of the spreads, that sum equals $2\theta$ by \eqref{Z:crit}.
The distance at the opposite corner is therefore also $\theta$.
Here $L_i-U_j=\theta$, so $g\ge\theta$ and all required signs are
strictly within the midpoint thresholds.

Finally if all near corners are open, each requested gap
$L_i-U_j$ starts nonnegative at $q$ but is negative at all those
corners. The single far corner in Lemma~\ref{Z:prefix} must give
strictly positive gaps for every requested pair. Its neighbor is
open, so $g$ there at the far corner is strictly below the spread
of their differing column, hence below $2\theta$.
Consequently $D_i+E_j<g<\theta+g/2$ for every requested pair.
The midpoint direction works again. Counting gives the stated
saving, and Lemma~\ref{Z:open} supplies strictness in the all-open
case unless $K$ is a parallelotope.
\end{proof}

\section{Two choices for more than four intervals}\label{Z:two}

\begin{proof}[Proof of Theorem~\ref{Z:many}]
Normalize the shortest length to one. Put
\[
 \theta=1/(m-2),\quad W=1/k,\quad h_0=2(s-\theta),\quad
 \delta=(W-h_0)/2.
\]
By substitution $3s/4\le\theta<s$, $0<h_0\le s/2$ and
$s\le W<2\theta$. In particular $0<\delta<\theta$ and the
single-column bound is $s+\delta=\theta+W/2<2\theta$.
Use the two pure directions
over open corners. For each crossing use the two lines below.
\[
\begin{array}{c|cc}
 &\text{lower }i&\text{upper }j\\ \hline
 1&D_i\le s&E_j\le s,\quad E_j<s/2+g\\
 2&D_i\le s,\quad D_i<s/2+g&E_j\le s
\end{array}
\]
Any two opposite requests in one line give $U_j-L_i<3s/2<1$,
so the lists are disjoint. They include both extreme ends.
At $g>h_0$ use just the midpoint of Lemma~\ref{Z:mid}, which
covers both lines since $\theta+g/2>s$.

\paragraph{Feasibility.}
Take the first line with $p$ lower requests and $r$ upper ones.
In the separation argument of Lemma~\ref{Z:mid}, divide each
multiplier by its interval length. Denote the resulting coefficients
by $a_i,b_j$ for lower and upper ends. They lie in $[0,1]$.
Their sums on the two sides coincide, say at $H>0$.
The value of the combination at the corner equals
\[
 \sum_i a_i D_i+\sum_j b_j(E_j-g)
 \ \le\ s\min(H,p-1)+(s/2)\min(H,r-1),
\]
since one $D_i$ and one $E_j$ vanish. The inequality is strict for
$r\ge2$ by $E_j-g<s/2$ (also if all weight lies on the zero
distance). For $r=1$ the bound is at most $s<1$.
Since $H\le\min(p,r)$ and $p+r\le m$, for $m=2k$ both minima
are at most $k-1$. For $m=2k+1$ both are at most $k$ and at
least one is at most $k-1$. Thus the displayed bound is at most
one in either case, giving the required contradiction.
The second line follows by reversing the roles.

\paragraph{Covering.}
A vertex with one kind of request works at any corner of its
face within weighted distance $s$. If $2\le f\le m-2$ there are
at least two. Indeed
use the empty set and a singleton of least $a_j=c_j(1-2x_j)$
after reflection in Lemma~\ref{Z:prefix}. For $f=m-1$ all ends of one kind tie,
and half the sum of spreads is at most $3s/2<1$ as in the proof
of Theorem~\ref{Z:weighted}. Thus at least two corners are open.
With one free coordinate a nearest corner has distance
below $\theta$. If the other cannot serve, its distance exceeds $s$,
so the nearer distance is strictly below $\delta$. With no free
coordinate the given corner works. In particular a vertex with just
one kind of request and only one serving corner has all its requested distances from
the corresponding extreme there zero or below $\delta$.

For mixed requests use Lemma~\ref{Z:move} and consider the smallest
base face of $q$. In dimension zero $q$ itself works. Otherwise
use near corners as in Lemma~\ref{Z:prefix}, at distance at most
half the actual sum of spreads on the face. At a near crossing
every requested $D_i,E_j,-G_{ij}$ is at most $s$, where
$G_{ij}=L_i-U_j$. Failure of both
lines gives a requested pair with $D_i,E_j\ge s/2+g$. Hence
\[
 s\ge -G_{ij}=D_i+E_j-g\ge s+g .
\]
Equality forces $g=0$, distance $s$, total spread $2s$, and
saturation in every free coordinate. The opposite corner has
distance $s$ and $G_{ij}=s$, so one common direction works there.
If all near corners are open, the far corner supplied by
Lemma~\ref{Z:prefix} has every requested gap positive. At that corner
$D_i+E_j<g$ on every requested pair. If $g\le h_0\le s/2$
both lines serve. Otherwise $g<s+\delta<2\theta$ by comparison
with the adjacent open corner, so the midpoint works.

\paragraph{Saving a light.}
The all-open case is settled. Assume some corner is crossed and no
$g>h_0$ occurs, or a direction has already been saved. If an open
corner has width $w=B-A<h_0$, replace its two directions by one for
the requests $D_i\le\delta$ and $E_j\le\delta$. Indeed each pair
across these lists has $U_j-L_i\le w+2\delta<W\le1$, so the lists
are disjoint. In the separation argument the common sum $H$
is at most $k$ by disjointness, and the value is $H$ times a
weighted average of those differences, strictly below $kW=1$.
This replacement suffices for a pure vertex without another
serving corner. Mixed vertices used only crossings.

Finally suppose every open corner has width at least $h_0$.
At one crossed corner $b$ replace both directions by the midpoint.
It covers pure vertices lacking another choice since $\delta<\theta$.
For mixed requests with $q$ a corner all requested ends are extreme.
Otherwise apply the distribution of Lemma~\ref{Z:prefix}.
Every near crossing other than $b$ serves, since the exceptional
opposite corner would give $g\ge s>h_0$. If there is no such
crossing, every near outcome except possibly $b$ has all requested
gaps at most $-h_0$. The far outcome has probability less than half
and all gaps at most $h_0$. As each requested gap has nonnegative
mean, $b$ must be a near outcome and $G_{ij}(b)>-h_0$ on every
requested pair. Consequently
\[
 D_i+E_j<g(b)+h_0\le\theta+g(b)/2,
\]
since $3h_0/2\le\theta$. Thus the replacement works, proving strictness.
\end{proof}

\section{Rounding with a bound on positive increments}\label{X:algorithm}

We prove Theorem~\ref{X:round}. In Sections~\ref{X:algorithm} to~\ref{X:faces} again $C=[0,1]^d$, and $M$ is a real
$m\times d$ matrix with the numbers $\Lambda_j$, $w_j$ and $W$ of Theorem~\ref{X:round}.

Use a nonempty selection of $k$ rows of $M$, allowing changes
of sign. Consider affine functions with these linear parts
vanishing at a point $p$ of the cube. Call them the requested
rows and call their values the row values. We seek a corner
of $F(p)$ at which all these values are at most one. A strict
corner has all requested values strictly below one.

\paragraph{Preparing the face.}
On $F(p)$ minimize the sum of the requested values subject to
each being nonpositive. Take an extreme point $q$ of the set
of minimizers, which is compact, convex and nonempty by
feasibility at $p$. Let $Q=F(q)$. Its free columns are independent
even on the requested rows, since a dependence would give a
segment of minimizers through $q$ with $q$ in its relative
interior. There are fewer than $k$ of them, since a square
basis would permit all $k$ rows to decrease. In particular
they are independent in the full matrix and their total weight
is at most $W$. At each corner of $Q$ some requested value is
nonpositive. Otherwise moving a little from $q$ away from
that corner inside $Q$ decreases every requested value.

\paragraph{An estimate for one column.}
At a current point freeze every integral coordinate. Work with
a subset of the requested rows, called retained rows.
For a fractional entry $s$ of column $j$ let $P$ and $N$ be
the sums of the positive and absolute negative coefficients on
the retained rows. The sums of the positive increments on rounding
this entry up and down are respectively $P(1-s)$ and $Ns$.
Call these the two costs. Write $w=w_j$ and $D=(1+\sqrt w)^2$,
so $P+N\le \Lambda_j\le D$.

If both costs are at least $w$, then
\begin{equation}\label{X:column}
                       P(1-s)+Ns\le1+w .
\end{equation}
For $w=0$ the inequality is strict since $0<s<1$ and $P+N\le1$.
Otherwise interchange endpoints if necessary so $P\ge N>0$.
Using $s\ge w/N$ gives
\[
 P(1-s)+Ns\le D-N-(D-2N)s
 \le D-N-Dw/N+2w\le 1+w ,
\]
where $N+Dw/N\ge 2\sqrt{Dw}$. Equality requires $P+N=D$,
so no nonzero coefficient of the column lies outside the retained
rows. Also $Ns=w$ or $P=N$. In the latter case equality gives
$2(1+w)=(1+\sqrt w)^2$, forcing $w=1$, and both costs must
equal one. Thus in every equality case the two costs are $w$
and one, in some order.

\paragraph{Finishing with a budget.}
Suppose the sum of positive parts of the retained values is at most
$A\ge0$ at some stage and
\begin{equation}\label{X:budget}
                   A+\sum_{j\text{ free}}w_j\le1 .
\end{equation}
The following procedure makes every retained row at most one at
a corner. Already discarded rows have maximum strictly below one
on a face containing the current face.

\begin{enumerate}
\item If some free column has a cost at most its weight, round it
to a cheaper endpoint and increase $A$ by the cost paid.
\item Otherwise, if the number $n>0$ of free columns is at least
the number of retained rows, move to a smaller face with every
retained value nonincreasing. Use a nonzero kernel direction
if there is one, and otherwise solve for a direction decreasing
every retained value. Move until some coordinate is fixed.
\item Otherwise, if $n>0$, discard a row whose maximum on the entire
remaining face is strictly below one.
\end{enumerate}

The third step is possible. The sum of the individual maxima
is at most $A$ plus the sum of both costs over the free columns,
since each row may choose its maximizing endpoint in each column.
Here both costs in each column exceed its weight, so
\eqref{X:column} is strict and the sum of maxima is below $n+1$.
There are at least $n+1$ retained rows. All steps preserve
\eqref{X:budget} and its positive-parts bound, and decrease the
number of rows or of free coordinates. Discarding a row does not affect the
independence of the remaining free columns in the full matrix. With no free coordinates
the task is complete. If \eqref{X:budget} is strict, every final
value is strictly below one. This also works with no retained rows.

Starting at $q$ with $A=0$ gives the rounding assertion of
Theorem~\ref{X:round} by taking all rows without sign changes.
The largest-weight condition in that theorem implies $W\le1$.

\subsection*{Necessity for prescribed bounds}
Suppose some $s\le m-1$ bounds $D_j$ give a sum of weights
strictly above one, omitting terms of zero weight. Relabel
them $j=1,\ldots,s$. Choose numbers $r_j>0$ proportional
to $\sqrt{D_j}-1$, with $\sum r_j^2=1$. Then
$(1+r_j)^2<D_j$. Put $p_j=1/(1+r_j)$ on these coordinates,
and zero on the rest. Use the $s+1$ rows
\begin{equation}\label{X:star}
 F(x)=\sum_{j=1}^s r_j(1+r_j)(x_j-p_j),\qquad
 G_j(x)=(1+r_j)(p_j-x_j),
\end{equation}
adding zero rows as needed. Each column fits its bound even
after multiplying all rows by a common $\gamma>1$ sufficiently
close to one. Before multiplication, each corner with some
$x_j=0$ among these $s$ entries has $G_j=1$, while setting
all of them to one gives $F=1$. This proves necessity.
If instead the positive weights of $s\le m-1$ such bounds sum to exactly one, the same
construction with $r_j=\sqrt{D_j}-1$ and $\gamma=1$ shows why
one cannot always demand strictness.

\section{Choosing signs simultaneously}\label{X:simultaneous}

From here to Section~\ref{X:faces} the polytope $K$ is as in \eqref{slabs}, $M_{ij}=a_{ij}/t_i$, and
\eqref{X:central} is assumed unless specified otherwise.

\subsection*{The two corners at the threshold}
Assume $W\le1$ and that there is no strict corner in $Q$.
Let $U$ be the set of row indices where at least one
positive-weight column of the full matrix is nonzero. We claim
that all of $U$ is requested, and that two adjacent corners of
$Q$ each have a single requested value equal to one, on a row
of $U$, with all other requested values strictly below one.

To prove this, start over at $q$ and defer the rounding payments.
As long as possible discard a row whose maximum is strictly
below one or make a nonincreasing move as in step 2 when its
dimension condition holds. The retained rows stay nonpositive.
These operations cannot reach a corner by our assumption.
When they stop, there are $n>0$ free columns, at least $n+1$
retained rows, and every retained row has maximum at least one.
The remaining weights sum to one, since otherwise the finishing
procedure would give strictness. No endpoint cost can be strictly
below its weight, as taking that endpoint and finishing would
also give strictness.

Now \eqref{X:column} gives
\[
 n+1\le\sum_{\text{retained rows}}\max_{\text{current face}}
      \text{(row value)}\le\sum_{j\text{ free}}(1+w_j)=n+1.
\]
Thus all $n+1$ retained rows have value zero at the current
point and maximum one. Every remaining column has positive
weight, costs $w_j$ and one, and is supported entirely on the
retained rows. Each such row occurs since its maximum exceeds
its current value. If $n=m-1$ all rows are retained. Otherwise
any other positive-weight column lies in the span of these $n$
columns, since adjoining an independent one would contradict
$W\le1$. Thus the retained set is exactly $U$.

Take a cheaper endpoint in each column, breaking ties arbitrarily.
Since the positive increments total one, failure of strictness
requires all these increments to go to one row, which reaches
one. Each column increases it strictly because its cost is positive.
Reverse the choice in any one column. That row falls below one,
and the positive increments in all other rows now total at most
one, coming only from the reversed column. Again exactly one
row reaches one. This proves the claim, since every discarded
row is safe on both corners.

\subsection*{Feasible signs}
A reflection of height $i$ means either $f_i$ or $1-f_i$.
The nearer reflection at a corner is the one with smaller value,
either at a midpoint tie. We ask for the strict increase of
specified reflections, meaning positive linear part along the
chosen direction. Call a corner exterior if some reflection
is nonpositive there. An exterior corner may belong to $K$.

For a subfamily of rows a witness meeting their central intervals
exists if for every choice of their reflections there is a point
of $K$ with each chosen reflection at least its threshold.
Indeed, if the image of $K$ by the subfamily misses the box of
central intervals, strictly separate the two compact convex sets,
taking the functional smaller on the image. By reflection and
addition of a constant we can take the coefficients nonnegative.
The minimum on the box is then the weighted sum of the thresholds,
a contradiction. The converse is immediate. If the thresholds
in the subfamily sum to at most one, put weight $t_i$ on a point
of $K$ maximizing the chosen reflection of row $i$ and put any
remaining weight on any point of $K$. Since all reflections
are nonnegative on $K$ and have maximum one, this proves the
assertions on threshold sums following \eqref{X:central}.
Under central symmetry the center has every height equal to
$1/2$ by the full ranges.

At each exterior corner $b$, in addition to the coordinate
signs, we can require increase of every reflection strictly
below its threshold, and of at most one further reflection
equal to its threshold. In fact exclude an index $i$ with
a nonpositive reflection and use the point $z_i$ of
\eqref{X:central}. At $z_i$ all strict prescriptions on the
other rows have already improved, the equality prescription
is met weakly, and the excluded reflection is nonnegative.
If a threshold equality is prescribed, mix in a small positive
weight of a point of $K$ maximizing this reflection. Then mix
in a sufficiently small weight of an interior point of $K$.
The excluded comparison and all coordinate signs are now
strict as well. Take the displacement from $b$.
With a common witness the same argument without an exclusion
works at every corner, including nonexterior ones.

\subsection*{Proof of Theorem~\ref{X:lights}}
Use these strict prescriptions at every exterior corner.
Among the indices in $U$ defined above, if exactly one row has
a reflection equal to its threshold and all the other nearer
reflections in $U$ are unique, prescribe this equality as follows.
For threshold below $1/2$ prescribe the unique reflection at
threshold. For threshold $1/2$ choose the tied reflection so that
the number of choices $1-f_i$ among the nearer reflections in $U$
has the parity of the sum of the corner coordinates.
In other cases leave all ties free. At nonexterior corners just
choose the coordinate signs. Fix a vector satisfying the signs
at each corner once and for all.

Given a boundary point $p$ of $K$, request all reflections
vanishing there, each divided by its own $t_i$. A vector
increasing every requested row and pointing strictly inwards
in all the tight cube coordinates illuminates $p$, since a
short step makes all inequalities strict. The coordinate
requirements hold for every light of $F(p)$. If there are no
requested rows this suffices. Otherwise use the preparation in
Section~\ref{X:algorithm}. Each corner of $Q$ is exterior.
At a strict corner every requested reflection is strictly
below threshold, so this light works.

If there is no strict corner, use the adjacent corners above.
Each has exactly one requested value equal to one and all of
$U$ is requested. All other requested reflections are strictly
below threshold, hence are the unique nearer ones. If either
tie has threshold below $1/2$, that corner works. Otherwise the
requested choices on $U$ have one fixed parity and the adjacent
corners have opposite parities, so one light works. This proves
the assertion including the endpoint. The numerical consequences
follow by summing at most $\nu$ weights of size at most $1/\nu$.

\subsection*{Why the nearer signs can fail}
Suppose the prescribed bounds on the column sums of $2(a_{ij})$
fail the largest-weight test. Take \eqref{X:star} on the offending
columns, with added zero rows and zero entries on any other
original columns. Use these functions multiplied by $\gamma/2$
as initial heights $Y$, taking $1<\gamma<2$ sufficiently close
to one. For each $Y$ add a separate group of new coordinates
with positive coefficients summing to
\[
                          1-2Y(c),
\]
where $c$ is the center of the original cube. This is positive
since $F(c)\le0$ and $G_j(c)=(1-r_j)/2$. Split the sum into
entries of size at most $1/2$, so new columns have weight zero.
Every height is $1/2$ at the enlarged cube center. Thus $K$ has
interior and is centrally symmetric.

The original point $p$ in \eqref{X:star} with all new coordinates
zero gives every height zero and its antipode gives all ones.
Each new coordinate can be one by itself over $p$, and unused
original coordinates are unrestricted. With the other original
coordinates fixed at $p$, setting $x_j=0$ gives initial heights
$-\gamma r_j/2,\gamma/2$ in the central and $j$th rows. The
central group has total at least one, so can offset the deficit.
At $x_j=1$ these two values are $\gamma r_j^2/2,-\gamma r_j/2$.
The $j$th group has total $1-\gamma(1-r_j)/2\ge\gamma r_j/2$.
This checks the full ranges.

At the point over $p$ with the new coordinates zero, a light
must increase all the new coordinates and all heights. In its
orthant the corresponding corner must have all new coordinates
zero. Every such corner is exterior, since a one on an offending
coordinate gives a negative $G_j$ and all zeros there give
negative $F$. Yet some initial height there is $\gamma/2>1/2$
by construction. Hence the nearer rule demands a decrease
and cannot work, regardless of ties.

\section{Two entries per column for three heights}\label{X:pairsec}

We prove Theorem~\ref{X:pairs} using $t_i=1/2$, so
\eqref{X:central} is automatic. At exterior corners use the nearer
signs. At a unique midpoint tie prescribe increase of the original
height at even corners and decrease at odd ones. As before a
target with active heights gives a face $Q$, this time of
dimension at most two. Use the requested reflections here in
original units, with threshold $1/2$.

The hypothesis implies $v\le2$. If $v=2$ then $w=0$, so all
heights depend only on a single coordinate. Its full range on
$K$ implies $K=C$, giving the conclusion directly. Thus assume
$v<2$. A vertex $Q$ works at once. If $Q$ is an edge with
fraction $0<s<1$ at $q$, failure would require different requested
rows to be at least $1/2$ at opposite ends. Their moduli in
this column sum to at least $1/(2s)+1/(2(1-s))\ge2$.

Suppose a square fails. All three heights are requested.
At each corner some row reaches at least $1/2$. One row $H$
does so at adjacent corners, since a row doing so at opposite
corners also does so at a third by equal diagonal sums.
Take these adjacent corners at the bottom and choose rows
$L,R$ reaching $1/2$ or higher at top left and top right.
Allow repetitions. Let $q=(\alpha,\beta)$ in these coordinates,
with $X,Y$ the horizontal and vertical columns in this orientation
and in the requested reflections.

Round the coordinates of $q$ independently with means unchanged.
At the resulting corner take the indicated row, and subtract
the value of that same row at $q$. The expected difference
is at least $1/2$. The horizontal increments on the bottom
average to zero. Thus with pair sums $u,t$ in the vertical
and horizontal columns respectively,
\begin{align}
 \tfrac12 &\le \beta(1-\beta)
 \big((1-\alpha)(Y_L-Y_H)+\alpha(Y_R-Y_H)\big)
 +\beta\alpha(1-\alpha)(X_R-X_L) \notag\\
 &\le \beta(1-\beta)u+\beta t/4. \label{X:average}
\end{align}
The two bounds $u,t$ can be enlarged to $v,w$ in some order.
For $v>0$ the maximum over $\beta$ with $v$ first is
$(v+w/4)^2/(4v)$. With $w$ first it is $v/4$ if $v\ge4w$.
Otherwise the first maximum minus the second is
$(v-w)(7-v/w-w/v)/64\ge0$, since $1\le v/w\le4$.
For $v=0$ the upper bound vanishes. In all cases the hypothesis
bounds \eqref{X:average} above by $1/2$.

Equality requires $t>0$ since $u<2$, and $u>0$ since $t<2$.
Thus $\alpha=1/2$, $X_R-X_L=t$ and $Y_L-Y_H=Y_R-Y_H=u$.
All three rows are distinct. Each has value zero at $q$ and
each indicated corner value equals $1/2$ since all corner
probabilities are positive. The equal top values force
$-X_L=X_R=t/2$ since $Y_L=Y_R$. Their common vertical rate
is positive by $1/2=t/4+(1-\beta)Y_L$ and $t<2$.
Thus both top rows are strictly below threshold on the bottom,
where the only tie is $H$. The two bottom corners have opposite
original parities. One therefore gives the requested increase,
which is a contradiction. This proves Theorem~\ref{X:pairs}.

\paragraph{Sharpness for the nearer prescription.}
If $0\le w\le v\le2$ and $v+w/4>\sqrt{2v}$, then $v>32/25$.
Choose $32/25<v'<v$ with $w'=4(\sqrt{2v'}-v')<w$.
Set $f=\sqrt{v'/2}$, $c=f(2f-1)$ and $a=4f(1-f)$.
In two coordinates $x,y$ measured from
$(1/2,1/(2f))$, use heights $-ax+cy,ax+cy,-fy$.
The pair sums are $2a=w'$ and $f+c=v'$.
The bottom values of the last row equal $1/2$, and the
corresponding top left and right values of the first two
equal $a/2+c(1-1/(2f))=1/2$.

Multiply these heights by a common factor slightly above one,
preserving the bounds $w,v$ and all individual moduli below one.
Give each row new private coordinates with positive coefficients
of sum one, each below $\min(w,1/2)$. Over the given base
point each height can now attain either endpoint, all new
coordinates can reach one, and an interior point realizes
all midpoints. Each original coordinate can reach either end
with the other at its base value, since the initial heights
then have modulus below one and any negative value can be offset.
Every corner with the new coordinates zero is exterior by a
negative row, and one of its heights is strictly above $1/2$.
As before the nearer signs cannot serve the base point with
all new coordinates zero.

\section{Avoiding missing corners}\label{X:omitsec}

We prove Theorem~\ref{X:omit}. Call the chosen subset of $Z$ the
omitted corners, and call all other corners retained. First use
distance at least three, so a retained corner neighbors at most
one omitted corner. We give each retained corner its coordinate
signs and at every retained exterior corner impose the strict
threshold prescriptions of Section~\ref{X:simultaneous}.

\paragraph{Signs near an omission.}
Write $b$ for an omitted corner and $e$ for a neighbor, differing
in coordinate $j$. If $e$ is exterior, in case (a) use this
additional prescription. Among the reflections $Y$ of any row $i$
look for those satisfying
\begin{equation}\label{X:edge}
                        Y(b)<Y(e)=t_i.
\end{equation}
If there is exactly one, increase it at $e$. This edge comparison
distinguishes the two reflections even at a midpoint. The
feasibility argument allows this one extra sign.

If $e$ is nonexterior, in either case require increases of all
reflections strictly negative at $b$. Choose a point $z\in K$
with $z_j=b_j$ by the full range assumption. The vector $z-b$
increases all these reflections strictly and has the weak
coordinate signs at $e$, being zero in coordinate $j$.
Perturb it slightly to make the coordinate signs strict.

In case (b) with a common witness we may instead impose the
strict threshold signs everywhere. In particular every reflection
strictly negative at an omitted corner is strictly below threshold
at every neighbor, since $B_j<1$. These simultaneous choices
work even at distance two, at which every neighbor is still retained.

\paragraph{The final corner.}
Take any target $p\in\partial K$. Without active extra rows any
retained corner of $F(p)$ works. One exists since a singleton
face here is feasible and every positive-dimensional face has
an edge. Otherwise take the requested reflections divided by
their thresholds and use $q,Q$ of Section~\ref{X:algorithm}.
Run the finishing procedure to a corner without regard to
omissions. All requested values there are strictly below one
since $W<1$ in either case. All corners of $Q$ are exterior,
so we are done unless the final corner $b$ is omitted.
Reflect coordinates locally to make $b=0$ and write $e_j$
for its neighbors.

If $q=b$, every requested row at $b$ is nonpositive. Some coordinate
of $F(p)$ is free since $b\notin K$. At each neighbor in $F(p)$
all requested rows are at most one, strictly in case (b). An
equality in case (a) uses the entire column sum of one in that
row, rising from zero. Thus at every exterior neighbor in $F(p)$
we have all required signs by \eqref{X:edge}. If a requested row
vanishes at $b$, some such neighbor is exterior, since that row
also vanishes at $p\ne b$ and hence cannot increase along every
free edge from $b$. If all requested values are negative at $b$,
the nonexterior neighbors in $F(p)$ work too.

\paragraph{Entering the simplex.}
Now suppose $q\ne b$. Trace the procedure starting at $q$ to
its first entry into $\sum_j x_j\le1$, using $q$ itself if
already there. For a move of step 2 stop at the crossing.
For an endpoint choice in step 1, finish that rounding and stop.
Such a single-coordinate step cannot go directly from a sum
above one to zero. Call the resulting point $x$, so
$0<\sum_j x_j\le1$. It lies in $Q$ and on every face on which
an earlier row was discarded. Those faces also contain $b$.
Thus for each $x_j>0$ they contain $e_j$ as well.

Let $A$ be the total cost paid up to $x$, zero in case (a).
Every retained row is at most $A$ at $x$. If $x$ is a corner
it is a retained neighbor and works immediately. Otherwise each
$j$ with $x_j>0$ is still fractional and
\begin{equation}\label{X:outside}
                              A\le W_j .
\end{equation}
Indeed the columns already paid for together with $j$ belong to
the initial independent set of at most $m-1$ free columns.
Finishing a crossing step of type 1 before testing $x$ ensures
that no part of the cost of $j$ is included.

With no rows retained any indicated neighbor works. Otherwise
let $D$ be the greatest retained value at $b$. If $D\le A$,
all retained rows at any indicated neighbor $e_j$ are at most
$A+B_j$, strictly below one in case (b). In case (a), as for
$q=b$, an equality uses the entire column and receives the
required sign.

Suppose $D>A$ and let $H$ be a retained row with $H(b)=D$.
Since $x$ is a convex combination of $b$ and the indicated
neighbors and $H(x)\le A$, there is some $j$ with $x_j>0$
and $H(e_j)\le A$. Its drop uses at least $D-A$ in the column.
Each other retained value at $e_j$ is therefore at most
\[
                     D+B_j-(D-A)=A+B_j .
\]
This finishes case (b). In case (a), $A=0$ and $D\le1$.
If $D=1$, the identity $H(x)\le0$ forces a full unit drop
on every edge in the support of $x$. Every other retained row
is constant there and equals its nonpositive value at $x$.
If $0<D<1$, an equality at one in another retained row requires
an increase of at least $1-D$ in it, exhausting the column
together with the drop in $H$. Neither reflection of the row
of $H$ is at threshold at $e_j$, since $H(e_j)\le0$.
Thus \eqref{X:edge} selects exactly the needed sign. All previously
discarded rows are strictly safe. This proves the omission claims.

For $k=\lceil\log_2(d+1)\rceil$, label the coordinates by
distinct nonzero binary $k$-vectors. Color a corner by the sum
modulo two of the labels at its ones. One or two flips change
the color. Omit a largest color class in $Z$, or use ordinary
parity when distance two suffices. A proper intersection misses
a corner by convexity, while the full cube requires distinct
directions at distinct corners. This proves the counts.

\section{Keeping whole faces available}\label{X:faces}

Assume a common witness and fix one direction at every corner
satisfying all strict threshold and coordinate signs.
For Theorem~\ref{X:reserve} take the active rows at $p$ in their
requested reflections divided by their thresholds. With no
active rows the first assertion is immediate.

Hold the entries in $E$ at their target values and to each
requested row add its largest possible increment from varying
those entries in the cube. The resulting value as a function
of the other coordinates is the maximum over all choices on
$E$. The sum $A$ of the added constants satisfies
\[
                          A+W(J\setminus E)<1.
\]
Indeed $A\le\sum_{j\in E}\Lambda_j$, strictly if any entry of a
requested row on $E$ is nonzero since those coordinates of
$p$ are fractional. Otherwise $A=0$.

Apply the preparation of Section~\ref{X:algorithm} to the rows
before adding the constants, working just on $J\setminus E$
and leaving the other coordinates at $p$. At the minimizer
the adjusted positive parts sum to at most $A$. The remaining
free columns are independent and number at most $m-1$, so use
\eqref{X:budget} on the adjusted rows to finish strictly.
Restoring freedom on $E$ gives the face claimed.

\paragraph{Counting.}
A light determines a corner by its coordinate signs, completing
zero components arbitrarily. This corner lies in $F(p)$ whenever
the light serves $p$. Every proper cube face meeting $K$ meets
its boundary, and a nonempty list also hits $C$. This proves
$\tau(K)\le I(K)$ as in Section~\ref{sec:intro}.

It suffices to serve every vertex of $K$. In a convex
combination any light serving a vertex of positive coefficient
serves the combination by multiplying the step by that coefficient.
At a vertex the columns on $J$ are independent, since otherwise
a two-sided kernel motion preserves all heights.

Under the bound on sums of at most $r$ independent columns,
all weights vanish, including those on zero columns.
Choose $\tau_{<r}(K)$ corners hitting the indicated smaller faces.
Of the remaining corners add a smallest class by coordinate
sum modulo $r+1$. If $|J|<r$, reserve all of $J$ and use the
chosen corner in $F(p)$. Otherwise reserve any $r$ of them.
Every $r$-face contains every residue, so the resulting face
has a chosen corner. This gives the stated floor bound.

Finally under the row-wise assumption, at a vertex $p$ every
corner of $F(p)$ gives every requested row a value strictly
below one. Indeed each nonzero contribution is bounded strictly
in modulus by $|M_{ij}|$ since $p_j$ is fractional on $J$,
and the row starts at zero. Thus a set of $\tau(K)$ corners
suffices. This proves Theorem~\ref{X:reserve}.

\section{Orientations and one common rounding}\label{Y:basic}

At $p\in K$ freeze every edge allocated entirely to one end, allowing
only that end as its head. All other edges allow both ends. An
orientation \emph{respects} $p$ if it chooses allowed heads. Write
$F_p(S)$ for the number of edges with an allowed head in $S$, and
$F(S)$ for the number meeting $S$ without restrictions. Both functions
are integral and submodular, since the indicator that a fixed set meets
$S$ is submodular. We have
\begin{equation}\label{Y:cut}
 F_p(S)\ge b(S),\qquad F(S)\ge b(S)+1
       \quad(\varnothing\ne S\subsetneq V).
\end{equation}
For the latter inequality choose one edge of the cut and use full
range to allocate it wholly outside $S$.

A \emph{demand} is a nonnegative integral vector $c$ of sum $m$.
It respects $p$ if some orientation of indegrees $c$ respects $p$,
and is \emph{usable} if $c(S)<F(S)$ on all nonempty proper sets.
Let $N_G(c)$ count its orientations, with count zero for impossible
lists. Write $e_v$ for a unit vector.

\begin{lemma}\label{Y:hall}
A demand respects $p$ precisely when $c(S)\le F_p(S)$ for all $S$.
Each orientation of a usable demand gives one direction illuminating
every boundary point it respects.
\end{lemma}
\begin{proof}
Necessity follows by counting heads. Match $c_v$ copies of each $v$
to distinct edges allowing $v$. A set of copies supported on $S$ has
at most $c(S)$ members and, when $S$ is its exact support, $F_p(S)$
neighbors. Hall's condition \cite{Ha} suffices here and below. Indeed in a
maximum matching leaving an unmatched copy, follow alternating paths
from it, first along unmatched edges and then back along matches.
All reached neighbors are matched, since otherwise the matching can
be enlarged. They are matched to reached copies, giving fewer neighbors
than reached copies. This proves sufficiency. All $m$ edges are used.

In an orientation of indegrees $c$ exactly $F(S)-c(S)$ edges leave
$S$. Usability gives strong connectivity, since the reachable set
from any vertex has no outgoing edge. Sum a directed cycle through
each edge to get a strictly positive circulation. Transfer these amounts
from heads to tails. The resulting vector preserves all vertex totals
and moves each frozen coordinate strictly into its interval. A small
positive step suffices for all coordinates of a given point.
\end{proof}

A direction illuminating a vertex of $K$ also illuminates every point
whose frozen entries are among those of the vertex. Every point
has such a vertex by passing to the face fixing its frozen entries.
For a product of polytopes one may take all pairs of lights from
the two lists, shortening the step as needed. A parallelotope needs
and admits exactly $2^d$ directions by the distinct sign requirements
at cube corners and affine invariance.

\begin{lemma}\label{Y:single}
Every demand has $N_G(c)\le 2^d$. If a usable demand respects all
vertices of $K$, then \eqref{H} holds.
\end{lemma}
\begin{proof}
Fixing the edges outside a spanning tree forces the remaining
orientations successively at leaves. If all $2^d$ choices extend,
delete any tree edge from the tree and consider the resulting cut.
The nontree edges crossing the cut can all point either way, while
the tree edge can compensate their change in the sum of indegrees by
at most one. Thus at most one nontree edge crosses. At least one
crosses since a bridge would have fixed allocation by the cut equation.

Consequently in the real equations at $b$ each tree coordinate equals
one nontree coordinate or its complement. Indeed the cut gives slope
$\pm1$ and full range fixes the constant. The tree equations solve
uniquely for every assignment outside the tree by leaf elimination,
so the whole nontree cube occurs. This proves the equality claim
using Lemma~\ref{Y:hall}.
\end{proof}

For $k=0$ take $c=b$, and for $k=1$ take $c=h+e_v$ for any terminal
$v$. Then $|c(S)-b(S)|<1$ on all sets. Integrality and \eqref{Y:cut}
give usability and respect for every point. This also proves the
reversed cases.

\begin{proposition}\label{Y:circular}
Under hypothesis~\textup{(\ref{Y:it:order})} of Theorem~\ref{Y:main}, \eqref{H} holds.
\end{proposition}
\begin{proof}
It suffices to test usability and respect on cuts with both shores
connected. Such cuts are called bonds. Indeed $H=F-c$ or $F_p-c$ adds on components
of $S$. For any nonempty proper $S$, connected or not, let $T_i$ be the
components of $G-S$. Then
\begin{equation}\label{Y:addition}
 H(S)=\sum_i H(V\setminus T_i).
\end{equation}
Indeed, since $c(V)=m$, one gets $H(S)$ by subtracting from $c(V\setminus S)$ the number of
edges whose allowed ends all lie outside $S$. Each such edge has its allowed ends in one
$T_i$. When $S$ is connected, each $V\setminus T_i$ is connected because the other components
touch $S$. The identities hold also for real lists of sum $m$.

In a noncrossing order both shores of a bond are circular intervals.
Otherwise two disjoint paths join alternating endpoints, impossible
by drawing the simple support with straight chords in a disk and
pushing intermediate boundary contacts slightly inside. A simple
arc across the disk separates the two other endpoints.
In the given order take $c_v$ to be the successive differences of
floors of prefix sums of $b$, starting at zero. On each interval
the discrepancy is a difference of fractional parts, of modulus
less than one, also for wrapping intervals by complementation.
Apply \eqref{Y:cut} and Lemma~\ref{Y:single}.
\end{proof}

\section{Four vertices and three equations}\label{Y:sec:four}

\begin{proposition}\label{Y:four}
If $n\le4$ then \eqref{H} holds.
\end{proposition}
\begin{proof}
After possible reversal, only $n=4$, $D=V$, $k=2$ remains.
For a pair $P$ use $c_P=h+\one_P$. On proper nonempty sets
$S\ne P$ we have $c_P(S)<b(S)+1$, by inspecting singletons,
pairs and complements of singletons. Thus only $P$ itself can
witness a failure of usability or respect. For a nonadjacent pair
both edge counts add on its two singletons and we are done by
Lemma~\ref{Y:single}.

Assume the graph contains $K_4$. Fix a vertex $a$. Two pairs $P,Q$
through $a$ cannot both be unusable. Otherwise the sum of $F-h$
on them is at most four. By submodularity it is at least the sum on
their intersection and union, which is at least $2+3$ by \eqref{Y:cut}
and integrality, since the three fractions on the union sum to more
than one. Take two usable pairs $P=\{a,u\}$ and $Q=\{a,w\}$.
They cannot both fail at $p$, by the same argument for $F_p-h$
with upper bound two and lower bound $1+2$.

Any demand on $K_4$ has at most four orientations, with at most
two if a degree requirement is zero or three, since a triangle
remains. Otherwise two vertices need one and two need two. Choose
the edge direction between the former two. Its head must send both
other edges out, its tail must receive from one of the two vertices
needing two, and the last edge is determined. Both choices for the
tail's incoming edge work. In particular for a vertex needing one,
any given incident edge can be its unique incoming edge. Reversal
gives the dual assertion.

Conditioning on all edges outside one $K_4$ gives at most
$2\cdot4\cdot2^{m-6}=2^d$ orientations in our two classes. If
there is an extra edge, first choose $a$ outside that edge. At least
one of $u,w$ then meets the edge. Varying the demand and that
edge gives three consecutive residual requirements at this vertex,
so some count is strictly below four.

If $m=6$, each $b_v$ lies strictly between one and two by
\eqref{Y:cut} and nonintegrality. Name the fourth vertex $z$.
From the class $c_Q$ omit the orientation
\[
 u\to w,\quad u\to z,\quad w\to a,\quad
 z\to a,\quad z\to w,\quad a\to u .
\]
If it respects $p$ but $c_P$ fails there, $F_p(P)\le3$.
Of the five edges meeting $P$, at least two must be frozen away
from it. The orientation respects $p$, so it directs these edges out of $P$.
The only two possibilities are $u\to w,u\to z$,
forcing the total at $u$ to be at most one. This contradiction
justifies the omission and gives strictness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{Y:tu}]
Zero columns give segment factors. For $r=0$ the body is a cube.
Otherwise multiply the matrix on the left by the inverse of a column
basis. The resulting matrix includes the identity, and its entries
and smaller minors lie in $\{0,1,-1\}$ by completing with basis
columns. Column sign changes can be made by reflecting individual
cube coordinates and adjusting the right-hand side.

For $r=3$, if there is a column with three nonzero entries, change
row and basis signs to make it all ones, keeping the basis standard.
Every column now has constant sign on its support by the two-row
minors. All three two-element supports cannot occur, since the
three pair indicators have determinant of modulus two. Order the
three positions so that all supports are intervals. Map the basis
vectors to the consecutive incidence vectors of a consistently
directed path on four vertices, with one row omitted. This is
invertible, and interval sums give edges between path vertices.

In the remaining cases each two-element support admits just one
sign pattern up to overall sign. Choose row signs so that the entries
on each such support are opposite. This can be done along a forest
of supports. For a triangle make two pairs opposite first, after
which equal signs on the third would give determinant of modulus
two. Restoring basis signs now gives reduced incidence columns on
$r+1$ vertices, the basis being a star.

In either case restore the omitted row using the zero column sums
of the incidence matrix and add the constant contributions of the
complementary shares. We obtain a connected allocation problem
with real totals and full range. Proposition~\ref{Y:four} and the
product observation prove the result.
\end{proof}

\section{A strict count for two demands}\label{Y:two}

In this section cuts range over all nonempty proper vertex sets, including
single vertices.
A loop contributes one to its vertex and splits off as a segment.
There are no bridges. If two edges form a cut, their contributions
to one shore have constant sum, necessarily one by full range.
Contract either edge, merging its endpoint totals by adding them
and subtracting one. The projection is an affine isomorphism. In
fact the equation at one original endpoint recovers the deleted
variable, the merged equation guarantees the other, and the cut
identity keeps the recovered variable in its interval. Surviving
coordinates retain full range. Repeat, splitting off loops as
needed. A point at the end gives a box upon restoring the segments.
For instance, two vertices joined by two edges merge to one vertex with
total one and a single loop. Each removed segment doubles both $2^d$ and the
number of directions used, so strict inequalities are preserved.

Under contraction a respecting orientation descends to one for the
similarly merged demand. Usability descends by lifting cuts. A loop
removes a unit from both the demand and real total. Each reduced
polytope vertex lifts to a vertex of $K$ by choosing endpoints of segment factors.
These observations permit selecting demands before reducing.

\begin{lemma}\label{Y:half}
Suppose the minimum cut size, over all nonempty proper vertex sets including
singletons, is at least three, $n>4$ and
there is no circular order as in Theorem~\ref{Y:main}\textup{(\ref{Y:it:order})}. Then
$N_G(c)<2^{d-1}$ for every demand $c$.
\end{lemma}
\begin{proof}
The simple support contains $K_4$ or $K_{2,3}$ as a minor, by the
characterization of outerplanar graphs of Chartrand and Harary \cite{CH}. Here
is the standard elementary argument. At a cut vertex apply induction
to each component with that vertex added, concatenating any
noncrossing orders at the common vertex. Graphs on at most two
vertices are immediate. Otherwise take a longest cycle. A component
outside it has two distinct neighbors on it since there is no cut
vertex. They cannot be consecutive since a path through this
component lengthens that edge. The two cycle arcs and this path
give three internally disjoint paths of length at least two, hence
a $K_{2,3}$ minor. For a spanning cycle, crossing chords give a
$K_4$ minor, or its order works.

Enlarge the disjoint connected branches of a minor along edges to
partition $V$. For $s$ branches fix an internal spanning tree in
each and select $l$ edges between branches. Orient everything except
those edges and the $n-s$ tree edges. The residual indegrees for
the selected edges are fixed on each branch by summation. Each
choice on the selected edges has at most one extension to the trees.
Thus a maximum count $M$ on the selected multigraph bounds
$N_G(c)$ by $2^{m-n+s-l}M$.

Suppose there is no $K_4$ minor. For $K_{2,3}$ no two of the
three branches on the larger side can be adjacent, since the path
through the third and such an adjacency give a $K_4$ minor. Each
of the three branches has at least three edges to the two opposite
branches, called hubs. Select three split two and one at each.
For a given indegree the generating polynomial for the contribution
to the first hub is zero, a monomial, or a monomial times $1+2x$
or $2+x$. The product of the three has coefficients at most twelve
by expanding $(1+2x)^3$ and $(1+2x)^2(2+x)$ and their reversals,
with at most nine choices for fewer binomials. Now $12<2^{9-5}$.

For a $K_4$ minor take its six edges. Proposition~\ref{Y:four}'s
count gives $M=4=2^{6-4}$. At equality every prior assignment
must leave only ones and twos on $K_4$, and all four orientations
must extend. Hence each branch has at most one further external
edge, since two could vary its requirement by two. For external
degree $r=3$ the required external indegree is one or two. For
$r=4$ it must be two. Every subset of external edges of that size
may be the entering set at the branch, independently of all internal
nontree edges. Indeed first set the extra edge if present, then
use the incident-edge choices on $K_4$ proved above.

Some branch is nonsingleton. Removing a tree edge inside it gives
two pieces with $a,r-a$ external incidences and $u$ other links
between the pieces. The cut bound gives $a+u,r-a+u\ge2$.
The number entering the first piece on the $u$ links varies by $u$.
Independently the external contribution varies by at least two if
$u=0$ (then $r=4,a=2$) and at least one if $u=1$ (both pieces
have incidences). Thus the total varies by at least two, impossible
since the remaining tree edge compensates at most one.
\end{proof}

\subsection*{Repairing one demand}

\begin{lemma}\label{Y:path}
Let an acyclic directed multigraph have $s\ge2$ vertices, $l$ arcs,
one source and one sink. Suppose all undirected cuts, including those around
single vertices, have size at least three. There is a fixed list of at most $2^{l-s}$
directed paths from source to sink with the following property.
Assign arc weights in $[0,1)$, with total at least one leaving the
source, and strictly positive net weight leaving every set containing
the source and missing the sink. Then some listed path uses only
positive arcs.
\end{lemma}
\begin{proof}
A positive path exists by considering reachability on positive arcs.
If all paths fit the bound take them all. Also all paths avoiding
one specified arc fit. Choose an undirected spanning tree avoiding
that arc. Membership on the $l-s$ other nontree arcs determines such
a path, since a symmetric difference would be an even subgraph of a tree.

Process the vertices in topological order, excluding the sink.
Each arc leaving the processed prefix carries the number of paths
from the source to its tail, starting with the empty path.
Write $A$ for the sum on this frontier, and put
\[
 B=\prod_{v\text{ processed}}2^{\operatorname{outdeg}(v)-1}.
\]
At the end $A$ counts all paths and $B=2^{l-s+1}$. The ratio $A/B$
starts at $r/2^{r-1}$ for source outdegree $r$. At a vertex with
$j$ incoming and $q$ outgoing arcs, replace the incoming multiplicities
of sum $a$ by $q$ copies of $a$. Thus $A$ becomes $A+(q-1)a\le qA$
while $B$ gains a factor $2^{q-1}$. The ratio never increases,
so we may stop if it reaches $1/2$ or less.

Only $r=3$ needs attention. If all three arcs have the same head,
omit one specified first arc. At least two first arcs are positive,
so a positive path can still be used. Otherwise the first intermediate
vertex has $j\le2$. It cannot have $q=1$, since then $j\ge2$ by
degree and the next frontier would have fewer than three arcs.
For $q=2$ the ratio becomes $(3+j)/8$, for $q=3$ at most $7/16$,
and for $q\ge4$ at most $(3/4)(4/8)$. Only $j=q=2$ survives.

Now the frontier has multiplicities $1,u,u$ and $B=4u$, initially
$u=2$. At every further intermediate vertex $q=1$ is again
impossible. At $q\ge3$ the ratio is at most
$(3/4)(2u+1)/(4u)\le15/32$. For $q=2$ we have $j\le2$ by the
frontier size. Unless both $u$ arcs enter, the new sum is at most
$2u+1+(u+1)\le4u$. Otherwise the pattern repeats with $2u$ in
place of $u$. Hence if the count never suffices, the original lone
arc goes straight to the sink, bypassing a chain of parallel pairs.
Omit one specified first arc in the chain. Either the bypass is positive
or both initial parallel arcs are positive. This proves the claim.
\end{proof}

\begin{proposition}\label{Y:repair}
Suppose two demands together respect every vertex of $K$, meaning
that each vertex is respected by at least one. If the first is usable
and the second $c$ satisfies $\sum_v\max(c_v-b_v,0)<2$, then
\eqref{H} holds.
\end{proposition}
\begin{proof}
Apply the cut reductions at the start of this section. The positive
error sum cannot increase under merging and is unchanged on removing
a loop. We can assume the second demand respects a vertex, or use the
first alone. Thus the second descends as a demand. The first also
descends, since its strict cut inequalities guarantee nonnegative
merged entries by the complementary inequalities. We may suppose the reduced graph
satisfies the hypotheses of Lemma~\ref{Y:half}, by the cases already
proved. Use the reduced notation. The first demand costs strictly
less than $2^{d-1}$, as does the second if usable.

For an unusable realized $c$, contract the strongly connected components
of a realizing orientation to form its acyclic condensation, with $s$
vertices and $l$ arcs. It is the same for every such orientation,
including the identities and directions of external arcs. Indeed
changed edges are balanced in the original orientation and so
decompose into directed cycles. This holds also in reverse, and
each changed edge lies within a strong component in each orientation.
Equivalently the two orientations have identical zero-outgoing cuts,
which determine reachability. We have $s\ge2$ and the cut bound
descends.

Each sink component has $c-b$ sum at least one by \eqref{Y:cut},
and each source has $b-c$ sum at least one by complementation.
There is just one of each by the error bound. Any union $S$ of
components containing the source and missing the sink has
$b(S)-c(S)>0$, since the source contributes at least one and the positive
error outside the sink totals less than one. Thus $F(S)-c(S)\ge2$. Reversing the external arcs
along any directed source-to-sink path leaves an outgoing arc on
these sets. Each nontrivial union with no outgoing arc contains
the sink and misses the source, so gains one. Other unions that
had an outgoing arc cannot lose their last one. This gives strong
connectivity since the internal orientations are unchanged.

For a respected vertex $p$ give each external arc the share $p$
allocates away from its head. This is less than one and positive
only on free edges. Net weight leaving $S$ is $b(S)-c(S)$.
Lemma~\ref{Y:path} thus gives a listed reversal preserving respect
for $p$. There are at most $2^{(m-l)-(n-s)}$ original orientations
by internal spanning trees. Multiplying by $2^{l-s}$ paths gives
at most $2^{d-1}$ lights, proving strictness here.
\end{proof}

\subsection*{Choosing the two demands}

Join two terminals in an auxiliary graph if they have a path
with no internal terminal. Disconnected terminal sets below refer
to induced subgraphs of this auxiliary graph.

\begin{theorem}\label{Y:extensions}
Partition $D$ into $A,\{x\},\{y\},B$ with $|A|=k-1$. Suppose
\[
 a=\sum_{v\in A}(1-\alpha_v)\le1,\qquad b'=\alpha(B)\le1.
\]
Require $A$ disconnected if $a=1$ and $B$ disconnected if $b'=1$.
Then \eqref{H} holds.
\end{theorem}
\begin{proof}
Set $g=h+\one_A$, of sum $m-1$, and $\delta=g-b$.
Then $\delta(S)\le1$ on all sets, with equality possible only
for $S\cap D=A$. On sets containing $x,y$ we have
$\delta(S)\le a-\alpha_x-\alpha_y=b'-1\le0$, with equality
at zero possible only for $S\cap D=D\setminus B$.

Call $F_p(S)-b(S)$ and $F(S)-b(S)$ the margins of $S$ for respect and usability. They are
integral if $\delta(S)$ is. In either equality case $F_p(S)-b(S)\ge1$ and $F(S)-b(S)\ge3$.
Indeed in the first case the terminals of $A$ lie in at least two
components of $S$. Each component meeting $A$ has nonintegral
total since its positive errors sum to strictly between zero and
one. In the second case use components of the complement meeting
$B$ and their opposite shores in \eqref{Y:addition}. In each case
at least two margins have a positive fractional correction to the
lower bounds zero and one in \eqref{Y:cut}, and the combined margin
is integral.

Thus $F_p-g\ge0$, with strict inequality on sets containing $x,y$.
If $g+e_x$ and $g+e_y$ both fail to respect $p$, there are zero
sets containing $x$ and $y$ respectively, contradicting submodularity
on their union and intersection. Also $F-g\ge1$ on nonempty proper
sets and is at least two there when both $x,y$ occur. Two failures
of usability would yield proper nonempty sets $S,T$ containing
$x,y$ respectively with $F-g$ equal to one. Then
$\delta(S),\delta(T)\ge0$. Put $J=S\cap T$ and $U=S\cup T$.
If $J$ is empty, $\delta(U)=0$, so $(F-g)(U)\ge3$. If $U=V$,
then $\delta(J)=1$ since $\delta(V)=-1$, giving $(F-g)(J)\ge2$
in addition to $(F-g)(V)=1$. Otherwise the intersection and union
contribute at least one and two. This always contradicts submodularity.
Apply Proposition~\ref{Y:repair}, since each positive error sum is
at most $a$ plus an individual error less than one.
\end{proof}

For at most six terminals reverse if necessary so $k\le |D|/2$.
For $k=2$ take the largest fraction in $A$ and the smallest
$|D|-3$ in $B$. Their sum in $B$ is less than one except possibly
for six equal thirds. For $k=3$ with six terminals the two largest
sum to more than one and the two smallest to less than one, unless
all are halves. This proves part~(\ref{Y:it:five}) of Theorem~\ref{Y:main}, using
also the single demand for $k\le1$.

\section{Six vertices}\label{Y:six}

\subsection*{Total fractional part two}

\begin{lemma}\label{Y:separator}
Let $k=2$ and take $A\subseteq D$ with $|A|\ge2$ such that every
component $T$ of $G-A$ has $\alpha(T)<1$. On $A$ join distinct
$i,j$ if $h+e_i+e_j$ is usable. The graph so obtained is connected
and complete multipartite. The demands of any spanning tree
together respect every point.
\end{lemma}
\begin{proof}
Use $(H,r)=(F-h,2)$ for usability and $(F_p-h,1)$ for respect.
On proper sets meeting $D$ we have $H\ge r$ by \eqref{Y:cut}.
A failed pair is precisely one lying in a proper set $S$ with
$H(S)=r$, since sets missing both also satisfy the required
inequality. Such a witness has mass $\alpha(S)\le1$. Two witnesses
for the same test sharing a terminal have proper union since
their combined mass is at most two and their intersection has
positive mass. Submodularity makes their union a witness again.

No witness can contain $A$. Otherwise the components $T$ of
$G-S$ have $\alpha(T)<1$. The margin $F_p(V\setminus T)-
b(V\setminus T)$ is nonnegative and congruent to $\alpha(T)$
modulo one, so is at least $\alpha(T)$. For $F$ it is at least
$1+\alpha(T)$. Summing by \eqref{Y:addition} gives $H(S)>r$ in
either case, using $\alpha(V)=2$.

The failed pairs for each test, with the diagonal added, therefore
form an equivalence relation with more than one class. Indeed a
connected system of failures would give a single witness containing
$A$ by successive unions. The complement for usability is connected
complete multipartite. No spanning tree of it can consist of
failures at any one $p$.
\end{proof}

It remains to treat six vertices with six equal nonzero fractional parts. The values $1/6$
and $5/6$ give $k=1$ up to reversal, and $2/3$ reverses to $1/3$. This leaves $1/3$ and $1/2$.
Consider six vertices with all fractions $1/3$. If some triple is
disconnected, Theorem~\ref{Y:extensions} applies with that triple as
$B$. Otherwise no vertex has two nonneighbors. The missing edges
form a matching, so $G$ contains the octahedral graph, the complement
of a perfect matching. Any four vertices satisfy the separator
condition, giving three demands.

In any graph of even degrees the maximum
orientation count is attained at the balanced demand $\deg/2$.
This is a theorem of Csikv\'ari and Imolay \cite[Theorem~1.11]{CI}. We include
their proof, an induction on the set of edges on which two orientations
agree \cite[Section~5]{CI}.
Write $\beta(G)$ for that count. Pair an orientation of demand $c$
with one of demand $\deg-c$. Their agreement subgraph $H$ is
balanced, since the other edges contribute one per incidence
to the combined indegree. Thus
\[
 N_G(c)^2=\sum_{H\ {\rm even}} \beta(H)
             N_{G-H}(c-\deg_H/2),
\]
summing over edge subsets of even degrees with all vertices retained.
Conversely the two orientations are recovered by reversing on
$G-H$. Remove the empty term $N_G(c)$ and induct on the number
of edges to bound the other terms by $\beta(G)^2-\beta(G)$ using the
balanced identity. Since $\beta(G)\ge1$ by cycle decomposition this
proves the assertion, starting with the empty graph.

View the octahedron as a four-cycle with two nonadjacent hubs.
The two cyclic orientations give six balanced completions each.
The twelve orientations with one source and one sink on the cycle
give two each, since only the other two cycle vertices can split
their hub edges. The two alternating orientations give one each.
Hence every count is at most $38$. The three demands cost at most
$3\cdot38\cdot 2^{m-12}<2^{m-5}=2^d$.

\subsection*{Half-integral totals}

\begin{lemma}\label{Y:match}
Suppose all positive fractional parts are halves. For any perfect
matching $M$ on $D$, every vertex $p$ of $K$ is respected by two
complementary roundings, each rounding up one end of each pair.
The two roundings coincide if $D$ is empty.
For $|D|=6$ there is such an $M$ for which at least one rounding
in every complementary pair is usable.
\end{lemma}
\begin{proof}
The unfrozen edges at $p$ form a forest, since a cycle would allow
a small transfer around it in both senses. They all have shares
$1/2$ by successive leaf elimination, and their odd vertices are
exactly $D$. Pair incidences at each vertex, leaving one unpaired at
each odd vertex. The forest decomposes into paths pairing $D$.
This pairing together with $M$ consists of alternating even cycles,
including doubled edges. Two-color them and orient the paths toward
one color, or toward the other. Internal path incidences balance and
give the two roundings.

Now suppose $|D|=6$. Put $\mu=F-b$. A nonempty proper set $S$
witnessing unusability for a rounded triple must have
\begin{enumerate}
\item $\mu(S)=1$ and either the two terminals in $S$ are both
selected or the two outside are both unselected, or
\item $\mu(S)=3/2$ and the terminals in $S$ are exactly the selected
triple.
\end{enumerate}
Indeed the excess is half the number selected in $S$ minus half
the number unselected there, and must reach the margin, which
is at least one.

Mark the two-terminal side of every cut with a shore of margin
one and two or four terminals. The marked pairs are disjoint.
Otherwise witnesses of margin one for two overlapping pairs have
intersection and union with terminal counts $(1,3),(1,5)$ or
$(3,5)$. Both margins are at least $3/2$ by parity, contradicting
submodularity.

If any pair is marked extend the marks to $M$. No transversal
can have a first-type failure. For a second-type failure intersect
and unite its witness with a shore of margin one giving a mark.
The counts are $(1,4)$ or $(2,5)$ since the transversal splits
the mark. Their lower margins $3/2$ and one exhaust the available
sum. The even shore therefore produces another mark, wholly outside
the transversal in the first case and wholly inside in the second,
a contradiction.

With no marks there is at most one unordered split into two triples
for which both triples have witnesses. Otherwise take witnesses
from different splits for triples meeting in two terminals. Their
intersection and union have two and four terminals, so each margin
is at least two in the absence of marks, contradicting the sum
three. If such a split exists choose a matching with a pair inside
one of its triples. Neither triple can then be a transversal.
\end{proof}

For six vertices with six halves we thus need only four usable
demands, one from each of the four complementary pairs of roundings given by $M$.
So it suffices that each has fewer than $2^d/4$ orientations. We may assume minimum cut at least three by reduction,
as fewer vertices are settled. Two disjoint missing edges give
Theorem~\ref{Y:extensions} with those pairs as $A,B$.
Otherwise the missing edges form a star or a triangle, allowing
an empty star. Indeed an edge missing the common vertex of two
intersecting edges must join their other ends. Consequently the
graph contains $K_5$ or a triangle joined to three further vertices.
We prove $N_G(c)<2^d/4$ for every demand $c$ in each
case, apart from a product case. We may condition on extra edges
as they double both the counting bound and the budget per edge.

\paragraph{A complete five-vertex subgraph.}
On $K_5$ the balanced count is at most $6\cdot4=24$ by exposing
one vertex and using $K_4$. Other counts are at most fourteen.
A zero or four forces all incident edges. Otherwise an unbalanced
list needs both a one and a three. Of the four possible incoming
edges at the one, the edge from a specified three leaves that
vertex still needing three in $K_4$, giving at most two choices
instead of four.

If the sixth vertex has a single neighbor its incident edges give
an independent fixed-sum section of a cube. The contribution at
the neighbor is constant. Both factors inherit full range and have
at most five vertices in their allocation graphs. Otherwise keep
three edges at the sixth vertex meeting at least two neighbors.
There are at most three choices there given its indegree. If three,
at most two give the balanced list on $K_5$ since the distinguished
edge can have different neighbors. The count is at most
$2\cdot24+14=62<2^{13-5}/4$.

\paragraph{A triangle joined to an independent triple.}
Keep these twelve edges. An extreme indegree at any of the three
outside vertices leaves at most $9\cdot2$ orientations. Otherwise
start with $27$ choices there. The residual triangle has at most
one completion except at the balanced list, where it has two.
Each outside vertex contributes $e_i$ or $\one-e_i$ to the triangle
according to its required indegree, with three choices of $i$.

If all have the same requirement reverse as necessary to use $e_i$.
At most three choices balance the remaining triangle unless the
needed contribution is $(1,1,1)$, which has six choices. In this
last case the three choices using the same index throughout are
impossible because each triangle vertex needs only two. Thus there
are at most thirty orientations. In the mixed case reverse if needed
and suppress a constant vector. The varying sum $e_i+e_j-e_l$
takes each value at most five times. A negative entry forces $l$
and leaves at most two orders. A nonnegative result is a unit vector
and requires $i=l$ or $j=l$, giving $3+3-1$ choices. At least
one of the 27 choices is impossible since the contribution at one
triangle vertex ranges from zero to three. This gives at most
$27+5-1=31<2^{12-5}/4$. This completes part~(\ref{Y:it:six}) of
Theorem~\ref{Y:main}.

\section{Rounding at arbitrary fractional totals}\label{Y:sec:rounding}

We now allow arbitrarily many terminals. The following integrality
argument uses uncrossing of tight cut inequalities, as in the theory of
submodular flows \cite{EG}. We give it to
specify exactly which restrictions survive rounding.

\begin{lemma}\label{Y:strong}
At any $p\in K$ there is a probability distribution on strongly
connected orientations respecting $p$ with mean shares $p$, in
which each vertex $v$ receives $\floor{b_v}$ or $\ceil{b_v}$.
\end{lemma}
\begin{proof}
Vary the shares in their intervals, keeping the frozen entries
of $p$. With $c$ the varying vector of totals, impose
\[
 \floor{b_v}\le c_v\le\ceil{b_v},\qquad
 c(S)\le F(S)-1\quad(\varnothing\ne S\subsetneq V).
\]
This polytope contains $p$. We prove it has integral vertices.

At a vertex restrict attention to the columns for shares strictly
between zero and one. Write $R(S)$ for the row of the linear part
of $c(S)$ on these columns. The tight bounds and cuts have full
column rank here, or there would be a small feasible motion both
ways. The corresponding totals are integral. Fix a root and
represent each tight set by its shore avoiding the root, changing
the row sign on complementation since $R(V)=0$.

Two such shores cross if they intersect and neither contains the
other. A singleton bound, or the complement of the root singleton,
cannot cross any shore. For crossing cuts all four regions are
nonempty. The original tight upper cuts have tight intersection
and union, by submodularity of $F$ and additivity of $c$. Returning
to shores avoiding the root, the two new sets for crossing $U,W$
are $U\cap W,U\cup W$ or $U\setminus W,W\setminus U$.
Their rows give respectively the sum or difference of $R(U),R(W)$
by taking the same combination.

A maximal laminar subfamily of the shores spans all their rows.
Otherwise take a shore outside the span crossing as few family
members as possible. By maximality it crosses some member. Uncross
with this member. Both new shores cross fewer family members.
Indeed they are compatible with the member used, and every set
nested or disjoint with each of the two old sets is likewise
compatible with both new ones. The row relation gives a contradiction.

Take a square independent subsystem of these laminar rows. The right-hand
sides are integral after removing constants and binary entries.
Subtract from each row the original rows of its maximal selected
proper subsets. This triangular operation leaves incidence sums
over disjoint sets. Every column has at most one $+1$ and one $-1$.
A nonsingular square matrix of this form has determinant $\pm1$,
by expanding a column with a single nonzero, since otherwise the
rows sum to zero. Thus no fractional columns can remain.
Expressing $p$ as a convex combination of vertices proves the lemma.
\end{proof}

\subsection*{Selecting a spanning family}

Recall that $k=\alpha(V)$, and let $k\ge1$. A $k$-set $B\subseteq D$ stands for the demand
$h+\one_B$. Call it usable or respecting a point according to that
demand. A family of $k$-sets respects a point if at least one of its members does. Its boundary is the vector over the two-element field
indexed by $(k-1)$-subsets of $D$, with a one on each subset of $B$.

\begin{theorem}\label{Y:basis}
For $k\ge1$ and any family of usable $k$-sets, every subfamily spanning its
boundaries respects all points respected by the family. In particular
if $A\subseteq D$ and $\alpha(D\setminus A)<1$, a basis chosen from
the boundaries of usable $k$-sets $B\subseteq A$ respects every point of $K$ and
uses at most $\binom{|A|-1}{k-1}$ demands.
\end{theorem}
\begin{proof}
By Lemma~\ref{Y:strong} the expected number of increments outside
$A$ is less than one. So at every point, with positive probability, no terminal outside $A$ is
rounded up. The demand of such an orientation is usable because the orientation is strongly
connected, and it gives a usable $B$ within $A$ respecting the point. For the spanning assertion fix any respecting $B$ from
the given family at $p$. Set $H=F_p-h$. On $T\subseteq D$ let
\[
 r(T)=\min_{S\subseteq V}\{H(S)+|T\setminus S|\}.
\]
This is nondecreasing, integral and submodular. For the last property
use intersection and union of two minimizing sets, observing that
$t(1-s)$ is submodular in two membership bits. It is at most
$\min(k,|T|)$ and positive on nonempty sets since $H\ge\alpha$.
Also $r(J)=|J|$ precisely when $|J\cap S|\le H(S)$ on all $S$.
Thus by Lemma~\ref{Y:hall} a $k$-set respects $p$ precisely when
its rank is $k$.

Order $B$ and let $B_j$ be the first $j$ members. Each has
$r(B_j)=j$. Let $W_j$ be the largest superset of $B_j$ in $D$
of rank $j$, which exists by submodularity on unions of such
supersets. These sets are nested, since adjoining the next
member increases rank by at most one, and $W_0=\varnothing$,
$W_k=D$. Color the successive differences $W_j\setminus W_{j-1}$
with colors $j$. The set $B$ is a transversal. Every transversal
has rank $k$, since its $j$th element raises rank on $W_{j-1}$
by maximality, hence also on its own earlier prefix by submodularity.

Now sum the boundary coordinates containing one element of each of
the first $k-1$ colors. This linear functional is one precisely
on transversals. A missing early color gives zero. If all early
colors occur but the last is absent, a repeated color gives two
contributions which cancel. This includes $k=1$ with the empty
index. The functional is one on the boundary of $B$, so some
spanning member is a transversal and respects $p$.

Finally the boundaries of all $k$-sets on $A$ are spanned by those
through any fixed $a\in A$. For a set missing $a$, adjoin it and
sum the boundaries of all $k$-subsets of the resulting $(k+1)$-set.
The sum vanishes by double counting. This gives the claimed size.
\end{proof}

The costs $N_G(h+\one_B)$ may differ. Taking boundaries in
nondecreasing cost and keeping each that raises rank minimizes
the total among bases, since after every cost threshold the number
kept is the full rank then available.

\section{Counting with spanning trees}\label{Y:packing}

For $t>0$ put
\[
 p_t=\int_{-\pi}^{\pi}|\cos(\theta/2)|^t\,\frac{d\theta}{2\pi}.
\]
Fix one root angle at zero, with all other angles independent and
uniform on the circle. For an edge $e=uv$ put
$C_e=|\cos((\theta_u-\theta_v)/2)|$, and for an edge list $J$
put $C_J=\prod_{e\in J} C_e$.

\begin{lemma}\label{Y:integral}
For a fractional tree packing $\lambda_T$ of weight $t>0$,
\[
 2^{-m}N_G(c)\le\int C_G\le p_t^{n-1}.
\]
More generally, for nonnegative bounded measurable $Z$ we have
\[
 \int C_G Z\le p_t^{n-1}\prod_{T:\lambda_T>0}
        (\E_T Z)^{\lambda_T/t},
\]
where under $\E_T$ the edge differences along $T$ are independent
with density $|\cos(\theta/2)|^t/p_t$ relative to uniform measure.
\end{lemma}
\begin{proof}
The characteristic function for indegrees in a uniform orientation is
$2^{-m}\prod_{uv\in E}(\ee^{\ii\theta_u}+\ee^{\ii\theta_v})$. Integrating against the
inverse character for $c$ extracts its probability, since the
remaining root entry is determined by the total. Take absolute
values. The load bounds imply $C_G\le\prod_T C_T^{\lambda_T}$.
Apply H\"older with exponents $t/\lambda_T$ to
$(C_T^t Z)^{\lambda_T/t}$, omitting zero weights. Tree differences
preserve uniform measure by successive integration from the leaves.
\end{proof}

\begin{proof}[Proof of part~\textup{(\ref{Y:it:nine})} of Theorem~\ref{Y:main}]
Use all strongly connected orientations with the floor or ceiling
choices of Lemma~\ref{Y:strong}. Append a star with one new edge from
the root to each other vertex. Each counted orientation extends
uniquely to give $\ceil{b_v}$ at every nonroot vertex, by supplying
any missing unit. The root demand is then fixed. The new star adds
one to the packing weight, so
\[
 I(K)\le2^{m+n-1}p_{10}^{n-1}
       =2^d(4p_{10})^{n-1}<2^d.
\]
Here $p_{2s}=\binom{2s}{s}/2^{2s}$ by expanding the cosine power,
so $p_{10}=252/1024$.
\end{proof}

\subsection*{Disjoint terminal blocks}

\begin{theorem}\label{Y:blocks}
Let $k=\alpha(V)\ge1$ and take exactly $k$ disjoint nonempty blocks
$B_1,\ldots,B_k\subseteq D$ of sizes $r_i$. Suppose
\[
 \sum_i\max(0,1-\alpha(B_i))<1,\qquad
 F(S)-h(S)>\#\{i:B_i\cap S\ne\varnothing\}
 \quad(\varnothing\ne S\subsetneq V).
\]
For a fractional spanning tree packing of weight $t>0$ we have
\[
 \frac{I(K)}{2^d}\le
 (2p_t)^{n-1}\prod_i\sqrt{r_i+\frac{t}{t+2}r_i(r_i-1)}.
\]
In particular, under the two displayed conditions, $t=22/5$ suffices for
$I(K)<2^d$ if a block is a singleton or a vertex is outside the union of the blocks.
\end{theorem}
\begin{proof}
At $p$ match $h_v$ fixed copies of each $v$ and one flexible copy
per block to distinct edges. A flexible copy accepts edges allowing
any head in its block. For any subset of copies take $S$ to be the
union of the indicated vertices and whole blocks. If $j$ flexible
copies occur, disjointness gives $\alpha(S)>j-1$. Thus the integer
$F_p(S)$ is at least $h(S)+j$, enough for the matching. The second
hypothesis ensures usability for every transversal demand.

In Lemma~\ref{Y:integral} sum the inverse characters of transversal
demands before taking absolute values. The resulting bound for
the sum of counts divided by $2^m$ is $\int C_G |Z|$, with
\[
 Z=\prod_i\sum_{v\in B_i}\ee^{-\ii\theta_v}.
\]
On each tree use $\E_T|Z|\le(\E_T|Z|^2)^{1/2}$. For the tree edge
density let $c_j$ be its Fourier coefficients. They are real and
even with $c_0=1$. Integrating the derivative of
$\cos^{t+1}(\theta/2)\sin((j+1/2)\theta)$ from $-\pi$ to $\pi$
gives
\[
 (t-2j)c_j=(t+2j+2)c_{j+1}\quad(j\ge0).
\]
Thus $|c_j|\le\rho=t/(t+2)$ for all $j\ne0$.

In $|Z|^2$ choose an ordered pair from each block. Each unequal
pair contributes unit frequencies along its tree path, with signs
given by the traversal. If $s$ pairs are unequal, the edges of odd
resulting frequency have exactly $2s$ odd-degree vertices because
the blocks are disjoint. At least $s$ edges therefore have nonzero
frequency. By independence the absolute expectation of the term is
at most $\rho^s$. Summing gives the product of
$r_i+\rho r_i(r_i-1)$ for the second moment. Multiplying the integral
bound by $2^{m-d}$ proves the formula.

At $t=22/5$, $\rho=11/16$. Put $x=2p_t$.
H\"older interpolation using $p_4=3/8$ and $p_5=16/(15\pi)$ gives
\[
 x^5\le(3/4)^3(32/(15\pi))^2=48/(25\pi^2)<(0.72085)^5
\]
using $\pi>3.1415$. For $r=1,2,3$ the square root factors are
$1,\sqrt{27/8},\sqrt{57/8}$, respectively, each strictly below
$0.72085^{-r}$ by squaring. For $r\ge3$ the ratio of consecutive
factors is at most $(r+1)/r$, and $(4/3)0.72085<1$.
There are $n-1$ factors $x$, enough for one per block member
if a vertex is unused. A singleton needs none, so the other case
works also, with strictness even for a lone singleton since $n\ge2$.
\end{proof}

In particular for blocks with $\alpha(B_i)=1$ satisfying the cut condition,
one may first shrink any one block to any chosen representative.
The shortage stays below one and the cut condition is preserved.

\section{The centered case}\label{Y:center}

Suppose $b_v=\deg(v)/2$ for all $v$ and the packing has weight
four. The terminals are the $2k$ odd-degree vertices. If $k=0$,
the single demand and Lemma~\ref{Y:integral} give a relative bound
$(3/4)^{n-1}<1$. Take $k\ge1$.

For any perfect matching $M$ on the terminals let $N$ count balanced
orientations of $G+M$, adding all matching edges as new copies.
We have
\begin{equation}\label{Y:balanced}
 I(K)\le N/2.
\end{equation}
Indeed call a rounding \emph{transversal} if it rounds up exactly one end of each pair
of $M$. Deleting the matching is a bijection from the balanced orientations
of $G+M$ onto the orientations of $G$ whose indegrees are transversal
roundings. The inverse adds the unique balancing direction on each matching
edge. A transversal rounding may have no orientation, and it then
contributes nothing to $N$. The two classes of a complementary
pair have equally many orientations, by reversing all edges. Keep one of them. Lemma~\ref{Y:match} gives respect for
every vertex. Although strong connectivity was not imposed, the
frozen edges at a vertex of $K$ form a balanced directed subgraph in any
respecting orientation, since all free shares are halves. They
therefore lie on directed cycles. In each retained orientation sum
all simple directed cycles, including cycles on parallel pairs, and
transfer this circulation from heads to tails. It is positive on
every frozen edge of every vertex respected, so the resulting
direction suffices. Every vertex of $K$ has a frozen edge, since $K$ has
positive dimension and meets the open cube. Orientations with no directed
cycle therefore serve no vertex and can be dropped.

Write $L_T$ for the number of pairs of $M$ adjacent in a tree $T$.
Choose $M$ with $\sum_T(\lambda_T/4)L_T\le1$.
Indeed for a uniform matching each tree has at most $2k-1$ edges
joining terminals, each paired with probability $1/(2k-1)$.
By the character argument and Lemma~\ref{Y:integral},
\begin{equation}\label{Y:matchint}
 2^{-(m+k)}N\le\int C_G C_M
 \le(3/8)^{n-1}\prod_T(\E_T C_M^2)^{\lambda_T/8}.
\end{equation}
Here and below terms of zero weight are omitted.

For a uniform subset $S$ of matching edges let $D_T(S)$ be the
tree edges used an odd number of times by their paths. Since
$C_{uv}^2=(1+\cos(\theta_u-\theta_v))/2$, expand the product
as the average over $S$ and each cosine into two characters.
Whatever their signs, all edges of $D_T(S)$ have nonzero frequency.
As in Theorem~\ref{Y:blocks} we obtain
\begin{equation}\label{Y:odd}
 \E_T C_M^2\le \E_S (2/3)^{|D_T(S)|}.
\end{equation}

\begin{lemma}\label{Y:bits}
Identify the endpoints of each matching pair in $T$, obtaining
a multigraph $J$ with $L=L_T$ loops, each counting twice towards
degree. Then $D_T(S)$ is a uniform
even subgraph of $J$. Its edge indicators contain a list of $k$
independent fair bits and a disjoint list of $l\ge(k-L)/2$ bits
independent and fair among themselves. The second list is a linear function
of the first over the two-element field.
\end{lemma}
\begin{proof}
Before identification the odd vertices are exactly the endpoints
of $S$, proving both evenness afterwards and injectivity.
The connected graph $J$ has $n-k$ vertices and $n-1$ edges.
All $k$ bits off a spanning tree are free, and parity fixes tree
bits successively from the leaves. The last parity holds by the
degree sum. Thus the $2^k$ even subgraphs are equiprobable.

Choose two disjoint forests in $J$ covering a maximum number of
edges. We bound the number left uncovered by the exchange argument for unions of
forests \cite{E,NW}. Allow swaps inserting
any uncovered nonloop into either forest and removing one edge on
the unique cycle created. Such a cycle exists by maximality.
Let $R$ be the edges uncovered in some reachable state, including
the original uncovered edges and all loops. At every state, the
endpoints of each uncovered nonloop are joined in each forest by
a path entirely in $R$, since any path edge could next be uncovered.
Thus the components of each forest restricted to $R$ are invariant
under swaps. They coincide with the components of $R$ since each
edge of $R$ is uncovered somewhere.

A component of $R$ on $a$ vertices with $b$ edges has
$b-2(a-1)$ uncovered edges. It lifts into the original tree on
at most $2a$ vertices, so $b\le2a-1$. It contributes at most one.
A contributing component with no loop has $a\ge2$ and contributes
$b-a+1=a\ge2$ independent even-subgraph bits, by the same spanning
tree description. These subspaces on disjoint edge sets and the
$L$ loop bits fit in the $k$-dimensional space of even subgraphs
under symmetric difference. Thus at most $L+(k-L)/2$ edges are
uncovered.

The two forests together connect $J$ since no uncovered edge joins
different components. Transfer edges from the second to the first
until the first is a spanning tree. The second retains at least
\[
 n-1-L-(k-L)/2-(n-k-1)=(k-L)/2
\]
edges. Extend it separately to a spanning tree with edges of the
first. Use the $k$ bits outside the first tree, then the edges in
the first but outside the second tree. The latter are as numerous
as the retained edges and independent by the second tree description.
\end{proof}

\begin{proof}[Proof of part~\textup{(\ref{Y:it:half})} of Theorem~\ref{Y:main}]
The second list in Lemma~\ref{Y:bits} is a rank $l$ linear function
of the first over the two-element field. Fix $k-l$ of the first
bits so that the remaining $l$ map bijectively to the second list,
using pivot columns. Drop all bits outside the two lists from the
weight in \eqref{Y:odd}. Conditionally the two $l$-bit lists are each
uniform. Cauchy--Schwarz on their products and averaging the fixed
bits give
\[
 \E_T C_M^2\le(5/6)^{k-l}(13/18)^l
             =(5/6)^k(13/15)^l,
\]
using the first two moments of the one-bit weight. By the matching
choice the average of $l$ with weights $\lambda_T/4$ is at least
$(k-1)/2$. From \eqref{Y:balanced} and \eqref{Y:matchint},
\[
 \frac{I(K)}{2^d}\le
 2^{k-1}(3/4)^{n-1}(5/6)^{k/2}(13/15)^{(k-1)/4}.
\]
Since $n\ge2k$, this is at most $(3/4)\sqrt{5/6}$ times the
$(k-1)$-st power of $(9/8)\sqrt{5/6}(13/15)^{1/4}$. The latter
base has fourth power $(9/8)^4(25/36)(13/15)<1$. This proves
strictness and completes the theorem.
\end{proof}

\appendix

\section{Three slabs: omission beyond two thirds}\label{V:margin}

We prove Theorem~\ref{V:strict}(i), with the notation of Sections~\ref{V:common} and~\ref{V:windows}.

\paragraph{Omitting a corner.}
In this appendix and in Appendix~\ref{V:pairsec} take $K\ne C$. Its greatest excess
over the intervals is positive, since otherwise every cube
corner belongs to $K$. By reflecting coordinates and
permuting and reflecting heights take the chosen maximizing
corner to be $v=0$ and $f(v)=-S$ for that excess $S>0$ in
the scale in use. Every coefficient of $f$ is nonnegative
and every height in either reflection is at least $-S$ on $C$.
The orthant at $v$ will be omitted. Throughout, a neighbor
means a coordinate neighbor $e_i$ of $v$. Conditions on $g,h$
allow either order and either reflection, with $f$ fixed.

Suppose the omission in Theorem~\ref{V:strict}(i) fails for
arbitrarily small positive margins. Take a sequence of such
failures, scaling the extra heights to $H=3/2$ so the coefficient
bounds are $M=1+\varepsilon$ with $\varepsilon\downarrow0$.
Use \eqref{V:narrow} and $\delta=\sqrt{\varepsilon}$. We call
$S\le4/5$ the smaller range and $S>4/5$ the larger range,
taking a subsequence in one range. No dimension is fixed.
All limiting arguments concern at most a fixed number of
columns at once. In case of failures arbitrarily far along
the sequence, choose one at each such index and pass to common
row labels, reflections and incidence patterns, extracting
convergent subsequences of the indicated coordinates and
coefficients. A required row on $Q$ is bounded above there
by its value at $q$ plus $2M$. If bounded below at any one
corner it is bounded on $Q$, and otherwise we can allow
limit $-\infty$. Convergence to a given finite list of patterns
up to relabeling is uniform over the failures at each index,
since otherwise we could choose exceptions a fixed distance
away. We use the same letters for limits when passing an
inequality to the limit.

\subsection{Initial choices}

At nonexterior corners other than neighbors impose only
coordinate signs. At exterior corners in the smaller range
use ordinary signs with ties free. In the larger range use
the table of Section~\ref{V:windows} with \eqref{V:narrow}.
We now give the rules taking priority at neighbors $u=e_i$.
Always request $f$ low there. We count a free sign as a miss
when testing whether a corner serves a target. Fix one
minimizer $q$ as in \eqref{V:face} per target with active extra
heights. Except for the small-values case handled directly
in $F$ below, test its face $Q$ with the required reflections.
A failure means that no retained corner of $Q$ has all the
required signs prescribed, even if a corner elsewhere in $F$
works. These tests stay the same throughout the corrections.

\paragraph{Smaller range.}
At exterior neighbors prescribe low for each reflection $Y$
with $Y(v)\le0$. If $S>1/2$ and $h(u)<-1/4$, prescribe $g$
low also when $0<g(v)\le0.43$ and $g(u)\le M$. Keep the
ordinary signs on remaining rows. No row can qualify in
both reflections, and no sign at or beyond an endpoint is
reversed. Each prescribed value in low form is at most $M$,
and at least one is nonpositive. If infeasible, \eqref{V:sep}
requires two positive values with sum at least $3/2$.
Discard the larger positive request if $f(u)\le0$, either
in a tie. If $f(u)>0$ discard the positive request other
than $f$. This restores feasibility by the sum test.

In the latter discard case name the discarded reflection $g$.
Write $A_0=f(u)\le M-S$, $B=g(u)$ and $h(u)\le0$ in low form.
For all sufficiently large indices
\begin{equation}\label{V:loss}
 B\ge 1/2+S-\varepsilon,\qquad g(v)>0,\qquad S\le1/4+\varepsilon .
\end{equation}
The first inequality gives $S\le1/2+2\varepsilon$.
To prove the second, write $W=\lambda f+\mu g+\nu h$
as in \eqref{V:sep}. In the limit $\lambda+\mu\ge3/2$ and
both $\lambda,\mu\ge1/2$. If $g(v)\le0$ along a subsequence
then the $i$th coefficient of $g$ is positive.
The sum of coefficients of $W$ outside $i$ is at least
\begin{equation}\label{V:outside}
 \lambda(3/2-A_0)+\mu(3/2-B-S-g(v))-\nu S.
\end{equation}
Indeed use attainment for $f$. For $g$ the positive terms
outside $i$ sum to at least $3/2-B$ and the negative terms
sum to at least $-S-g(v)$. For $h$ use the lower bound
$-S-h(u)$ on the sum by increasing the remaining coordinates
to one. Thus the limiting lower bound is at least
\[
 \lambda(1/2+S)+\mu(1/2-S)-\nu S .
\]
This is positive for $S<1/2$. At $S=1/2$ necessarily
$A_0=1/2$, $B=1$ and $\lambda=\mu=1$ in the limit, giving
positivity again. This contradicts maximality at $u$.
Even with $g(v)>0$ the additional prescription for $S>1/2$
cannot account for this discard infinitely often. Otherwise
we have the same $S=1/2$ limit, now with $g(v)\le0.43$.
The $i$th coefficient is still positive, and \eqref{V:outside}
has limiting lower bound $1-0.43-1/2>0$. Consequently the
discarded request is ordinary with $B\le3/4$, proving
\eqref{V:loss}.

At nonexterior neighbors prescribe low for all $Y$ with
$Y(v)<0$. A displacement from $v$ to a point of $K$ with
$x_i=0$ strictly improves these and lies in the closed
orthant at $u$. Perturb slightly into the open orthant.

\paragraph{Larger range.}
At an exterior neighbor use the following priority rule.
When $h(u)<-1/4-\delta$, prescribe $g$ low if
\begin{equation}\label{V:change}
 g(v)\le0.09\qquad\text{or}\qquad
 \big(g(v)\le0.43\ \text{and}\ g(u)\le M\big).
\end{equation}
Only one reflection can qualify. The value $f(u)<1/5+\varepsilon$
already has the low sign. A changed value is at most
$1.09+\varepsilon$, and the negative row retains its sign.
This proves feasibility by the sum test. At nonexterior
neighbors prescribe $f$ low and prescribe low for each
reflection $Y$ of $g,h$ with $Y(v)\le0.09$ and $Y(u)<1/2$.
Again the sum test suffices.

\subsection{Faces \texorpdfstring{$Q$}{Q} avoiding \texorpdfstring{$v$}{v}}\label{V:avoid}

There is at most one neighbor $u$ in such a face, since
two force $v$ into the face. At an exterior corner a missed
sign requires a value at least $3/4-2t$, except possibly
at $u$. There the lower bound is still $1/2-\varepsilon$
in the smaller range by \eqref{V:loss} and the cap $M$ on
prescribed values. It is $0.41-\varepsilon$ in the larger
range by \eqref{V:change}. Thus a singleton works, and on an
edge the two necessary gains from $q$ would sum to more
than $M$.

Here is the limiting pattern used repeatedly below. If
every corner of a square has some required value at least
$3/4-o(1)$, use \eqref{V:distances} with that threshold. It
forces $\alpha\to1/2$, $\beta\to3/4$. The bottom row has
limiting vertical coefficient $-1$ and both bottom values
tend to $3/4$ by interpolation. Each top blocker attains
the limiting distance bound and has both slopes saturated
toward its corner. Thus in required reflections we have
\begin{equation}\label{V:array}
\begin{array}{c|rrr}
 &L&R&J\\ \hline
 \text{bottom left}&-1/4&-5/4&3/4\\
 \text{bottom right}&-5/4&-1/4&3/4\\
 \text{top left}&3/4&-1/4&-1/4\\
 \text{top right}&-1/4&3/4&-1/4
\end{array}
\qquad\text{in the limit.}
\end{equation}

\paragraph{Smaller range.}
This pattern is impossible since $S\le4/5$. Thus a failing
square contains a neighbor $u$. Use increasing coordinates
with $u=(0,0)$ and $q=(\alpha,\beta)$. In the limit use
thresholds $1/2$ at $u$ and $3/4$ elsewhere. Some row
reaches threshold on an adjacent pair. Indeed if twice at
opposite corners, their values sum to at least $5/4$. At
least one remaining value is nonpositive by the value at
$q$, so the other is at least $5/4$. Interchange axes to
make the pair horizontal.

At a corner of threshold $T_0$ scale the limiting blocking
row down to value $T_0$ there. It remains nonpositive at
$q$ and at least $-4/5$ on the square. The positive parts
of its two rates of decrease from the corner are at most one
and sum to at most $T_0+4/5$, by considering its minimum.
For coordinate distances $d_1\ge d_2$ to $q$ we need
\begin{equation}\label{V:drop}
 T_0\le d_1+(T_0-1/5)d_2 .
\end{equation}
A bottom pair gives $\beta\ge1/2+\alpha/4$ by interpolation.
At the nearer top corner the distances are
$x=\min(\alpha,1-\alpha)\le1/2$ and
$y=1-\beta\le1/2-x/4$. We have
$x+(11/20)y\le1/2+33/160<3/4$ and
$y+(11/20)x\le1/2+3/20<3/4$, contradicting \eqref{V:drop}.
A top pair gives $\beta\le1/4$. The two bottom thresholds
give $1/4\le\alpha\le1/2$ by sum distances. Adding
\eqref{V:drop} at both bottom corners gives
$5/4\le1+(3/10+11/20)\beta$, again impossible.

\paragraph{Larger range.}
If all four corners fail under the table, Section~\ref{V:windows}
already gives a contradiction. Thus we need only consider
a loss caused by the priority change at $u$, say on the
required reflection $g$. Again take $u=(0,0)$. Then
$0.41-\varepsilon\le g(u)\le3/4+2t$ since the table would
have served. Failure at $(1,1)$ gives $\alpha+\beta\le5/4+o(1)$
by distance. Thus $f$ is unreflected since
$3/2-f(u)>1.30-\varepsilon$. The trigger $h(u)<-1/4-\delta$
is in its required reflection since the other exceeds $7/4$.
At either adjacent corner $h$ is below $3/4-\delta+\varepsilon$,
strictly below the necessary $3/4-2t$ for a miss there.
This is where we need the buffer $\delta$.

Now take limits. The row $g$ cannot reach $3/4$ at both
adjacent corners, since that gives
$g(q)\ge(1-\alpha-\beta)g(u)+(3/4)(\alpha+\beta)>0$
using $0.41\le g(u)\le3/4$. Thus $f$ reaches $3/4$ at one,
say $(1,0)$. Monotonicity and the unit limiting coefficient
bound give $\alpha\le1/4$. If $f$ does so at both, then
$f(u)\ge-1/4$ and the same interpolation forces
$\alpha+\beta\le1/4$ (for sum above one use $f(u)\le1/5$).
This contradicts $g(u)\ge0.41$ by distance. Otherwise
$g(0,1)\ge3/4$ and $g(0,\beta)\ge0.41$ forces
$\alpha\ge0.41$, again impossible.

\subsection{Faces \texorpdfstring{$Q$}{Q} containing \texorpdfstring{$v$}{v}}

Put $\tau=0$ in the smaller range and $\tau=0.09$ otherwise.
We analyze the initial choices and also one relaxation that
will be used below. In the larger range allow deletion of
signs at neighbors, provided the deleted row has value
$3/4+o(1)$ both there and at $v$, uniformly over these
deletions. The following analysis concerns faces containing
$v$. The effect on avoiding faces is checked separately.

\paragraph{All required values at $v$ are at most $\tau$.}
The neighbors in $F$ are the $e_i$ with $p_i>0$, a nonempty
collection since $v\notin K$. When required, $f$ is unreflected
and is served at every such neighbor. If this is the only
request we are done. No relaxed sign matters here.

In the smaller range suppose some required $Y(v)=0$.
Then $Y$ is not $f$ and at some neighbor in $F$ we have
$Y\le0$ by affinity and $Y(p)=0$. That neighbor serves.
Indeed with $f$ positive a discard can lose only a row positive
at $v$ by \eqref{V:loss}, and with $f$ nonpositive there cannot
be two positive values. Now let every required value at $v$
be negative. Nonexterior neighbors work, as do exterior ones
with $f$ positive. At an exterior neighbor with $f$ nonpositive,
if both other rows are required then $W(v)<0$ rules out a
discard by \eqref{V:zero}. If just $g$ besides possible $f$ is
required, put $r=-g(v)>0$. Some neighbor $b$ in $F$ satisfies
\begin{equation}\label{V:compare}
 r f(b)\ge S g(b),
\end{equation}
since $rf-Sg$ vanishes at $v$ and is nonnegative at $p$.
There either $f(b)>0$ or $g(b)\le0$, so $g$ is kept.

In the larger range write $P=\sum_i p_i\ge S/M$ by $f(p)\ge0$.
Let $Z$ be the sum of the one or two required rows besides $f$.
Failure at a neighbor $u$ in $F$ implies
$Z(u)\ge1/2-\delta-2t$. For nonexterior neighbors this follows
from the prescription and positivity. At an exterior neighbor
a missed $g$ has $g(u)\ge3/4-2t$. Indeed a reverse priority
change is impossible since $3/2-g(v)\ge1.41$.
If $h$ is also required then $h(u)\ge-1/4-\delta$ by
\eqref{V:change}. Failure everywhere would imply
\[
 0=Z(p)\ge P(1/2-\delta-2t)+(1-P)Z(v)>0.
\]
For $P\ge1$ use $Z(v)\le0.18$. For $P<1$ use $Z(v)\ge-2S$
and $P\ge S/M$, giving a lower bound
$(S/M)(1/2-\delta-2t-2M+2S)>0$ since $S>4/5$.

\paragraph{Some required $Y(v)>\tau$.}
We seek a retained corner of $Q$. We have $q\ne v$.
On an edge write $q=\alpha u$ with $0<\alpha<1$.
Then $Y(u)<0$. The row $f$ if active must be unreflected
since $3/2-f(v)>M$. If $u$ misses $g$, a reverse priority
prescription is impossible since $g(v)\le M<1.07$ by
distance. Nor is a discard possible. With $f(u)\le0$ there
are already two nonpositive values, and with $f(u)>0$ a
discard would imply $g(v)>0$ and $g(u)>0$, impossible.
Thus $g(u)\ge3/4-o(1)$, whence $\alpha\le1/4+o(1)$ by
distance and $g(v)<0$. No deletion applies. In the smaller
range $g$ was prescribed. In the larger range $Y$ must
be $h$ with $h(v)>0.09$, so
$h(u)\le-(1-\alpha)h(v)/\alpha\le-0.27+o(1)$,
again forcing $g$ low.

On a failing square put $u=e_i$, $w=e_j$, $c=u+w$ and
\[
 q=\alpha u+\beta w,\qquad 0<\beta\le\alpha<1,\qquad D=\alpha+\beta.
\]
Failure at $c$ gives $M(2-D)\ge3/4-2t$, so $D\le5/4+o(1)$.
Thus every required value at $v$ is at most $5/4+o(1)$
and $f$ is required low.

If the initial signs at $u$ are all correct but a discard
is necessary, write \eqref{V:sep} in the required reflections.
Then
\[
 0\ge W(q)=(1-\alpha)W(v)+\alpha W(u)
                   +\beta\big(W(w)-W(v)\big).
\]
By \eqref{V:zero}, $W(w)-W(v)\le-3\alpha/(2\beta)$.
Since $f$ is nondecreasing, both other rows decrease by at
least $1/2-\varepsilon$ along $j$ and
$\beta\ge3\alpha/(4M)$. Thus $\alpha\le5/7+o(1)$.
For either such row $Y$ we have
\[
 Y(w)\le M\alpha-(1-\beta)(1/2-\varepsilon)
 \le (5/7+5/4-1)/2+o(1)<1/2-\varepsilon .
\]
These signs survive at $w$ in this smaller range.

Thus some $g$ is missed at $u$ even before discards,
counting any deletion. Put $a=g(v)$. An opposite priority
prescription would require $a\ge1.07$ and
$g(u)\ge1/2-\varepsilon$, since $a\ge1.41$ is impossible.
From $g(q)\le0$ this gives in the limit
$\beta\ge1.07-0.57\alpha$, hence
$D\ge 2(1.07)/1.57>5/4$ using $\alpha\ge\beta$.
A deletion would have $a,g(u)\to3/4$, forcing
$\beta\ge3/4$ in the limit, also impossible. Hence
\begin{equation}\label{V:initial}
 g(u)\ge3/4-2t,\quad \alpha-\beta\le1/4+o(1),\quad
 (1-\alpha)a+\alpha g(u)\le M\beta .
\end{equation}
The middle bound follows by distance from $u$.
Substituting $\beta\le\min(\alpha,5/4-\alpha+o(1))$ into
the last bound gives $a\le5/12+o(1)$, since the limiting
bound increases up to $\alpha=5/8$ and decreases afterwards,
and $\alpha\le3/4+o(1)$.
Also $g(u)\le M$ by the coefficient bound if $a\le0$ and
by \eqref{V:initial} otherwise. In the smaller range $a>0$
since nonpositive values at $v$ were prescribed. Whenever
$a>0$,
\begin{equation}\label{V:other}
 \beta g(w)\le-\alpha(3/4-2t)+(D-1)a\le(-7/12+o(1))\alpha
\end{equation}
since $(D-1)/\alpha\le2/5+o(1)$ for $D>1$.
Thus $S\ge7/12-o(1)$ in that case. In either range
$h(u)\ge-1/4-\delta$, since otherwise $g$ was forced low.

At $w$ a reverse priority change would likewise require
$\alpha\ge1.07-0.57\beta$ in the limit. Then
$\beta\le0.18/0.43$ and $\alpha-\beta>1/4$, impossible.
In the smaller range a discard is impossible since
\eqref{V:other} gives $g(w)<0$ and $S>1/4+\varepsilon$
excludes a discard with $f(w)>0$ by \eqref{V:loss}.

If $w$ misses $g$, both $g$ values at $u,w$ are at least
$3/4-2t$ since $a<0.43$ excludes a deletion.
Thus $0\ge(1-D)a+(3/4-2t)D$. Since
$-1/4-o(1)\le a\le0.43$, we have $a<0$ and $D\le1/4+o(1)$.
We are in the larger range and $g(w)\le M$, so
$h(w)\ge-1/4-\delta$ by \eqref{V:change}.
Hence $h(v)\le D(1/4+\delta)/(1-D)\le1/12+o(1)<0.09$,
contrary to some required value exceeding $\tau$ at $v$.

Thus $w$ misses $h$. Write $b=h(v)$. Even for a deletion
we have $h(w)\ge3/4-o(1)$, giving
\begin{equation}\label{V:hmiss}
 (3/4-o(1))\beta\le (D-1)b-\alpha h(u).
\end{equation}
Let $D\le1$. If $b\le0$ then $a>\tau$, so
$\beta g(w)\le-(3/4-2t)\alpha$, forcing $h$ low at $w$
and no deletion applies. If $b>0$, \eqref{V:hmiss} implies
$\alpha\ge(3-o(1))\beta$ and thus $a\le0$ by \eqref{V:initial},
even for $\alpha$ tending to zero. Indeed $(1-\alpha)a$ is at most
$\alpha$ times a quantity tending to $1/3-3/4$. This puts us in the
larger range. From $\alpha-\beta\le1/4+o(1)$ we get
$\beta\le1/8+o(1)$ and $D\le1/2+o(1)$. Thus in the limit
\[
 b\le(\alpha-3\beta)/(4(1-D))\le1/12 ,
\]
where the last comparison is $4\alpha-8\beta\le1$.
Again this contradicts $b>0.09$ along the sequence.

Finally let $D>1$. Use $h(u)\ge\max(-1/4-\delta,b-M)$
in \eqref{V:hmiss}. In the limit $\beta\le5/8$ and the
resulting right side is maximized at $b=3/4$ since
$D-1-\alpha=\beta-1<0$. Thus $3\beta/4\le3(D-1)/4+\alpha/4$,
or $\alpha\ge3/4$. Together with $\alpha-\beta\le1/4$
and $D\le5/4$ this forces $\alpha=3/4$, $\beta=1/2$ and
equality throughout. Thus $b=h(w)=3/4$ and $h(u)=-1/4$.
Equality in the distance comparison from $u$ for $g$ forces
$g(u)=3/4$ with coefficients $+1,-1$. At $c$ both $g,h$
are $-1/4$ in the limit. Its failure requires $f(c)\ge3/4$
in the limit. The distance bound thus forces both coefficients
of $f$ to tend to one.

Consequently all failures through $v$ approach the following
data in required row order $f,g,h$, with columns indexed by
$i,j$.
\begin{equation}\label{V:through}
\begin{array}{c|rrr}
 v&-5/4&-1/4&3/4\\
 w&-1/4&-5/4&3/4\\
 u&-1/4&3/4&-1/4\\
 c&3/4&-1/4&-1/4
\end{array}
\qquad
 A^{\rm scaled}_i\to(1,1,-1),\qquad
 A^{\rm scaled}_j\to(1,-1,0).
\end{equation}
Here the columns include any reflections. In particular
$S\to5/4$, so such failures occur only in the larger range.

\subsection{Making the corrections simultaneously}

For all failures of the initial prescription use
\eqref{V:through}. At every $w$ occurring there delete its
sign on $h$. The row is unique at $w$ as the sole value
strictly between the endpoints. The other two rows retain
their signs. This is exactly a relaxation allowed above,
since $h$ tends to $3/4$ at both $v,w$.

Now consider all failures of this relaxed list. The only
new loss possible is at a relaxed neighbor $w$ with missed
value $3/4+o(1)$. A face avoiding $v$ that contains $w$
has no other neighbor. Thus a singleton or edge still works,
and a failing square there would have pattern \eqref{V:array}.
The relaxed $w$ cannot be at its top, since it has a value
approaching $-5/4$ in one reflection and $11/4$ in the other.
It cannot be at its bottom either. Indeed $f$ there must be
unreflected, of value approaching $-1/4$. As a top blocker
it would have to reach its maximum at the corner diagonally
opposite $w$ since it is nondecreasing in the increasing
coordinates from $w$ and has both slopes saturated. Thus
it would have value approaching $-5/4$ at $w$, a contradiction.

Every failure is therefore still as in \eqref{V:through}.
Every new one has a relaxed neighbor, which can only be its
$w$ since $u$ has neither value near $-5/4$ nor its reflection.
The original failures persist, so all failures can be grouped
by their relaxed $w$. There are only finitely many faces and
sign patterns in each dimension.

If all failures at one $w$ require the same sign on $h$, give
it that sign. Otherwise, for each failure in this group
prescribe $f$ low at its $c=u+w$, leaving the sign on $h$
at $w$ free. At $c$ the other two signs are already correct
by the negative values in \eqref{V:through}. All such
prescriptions at a given $c$ agree, and the sum test gives
feasibility at both types of corner. This serves all failures
of the relaxed list.

\paragraph{Why no other target is lost.}
A new failure must lose the high sign of $f$ at a changed
$c$, since at relaxed neighbors we only added signs.
Such a loss needs value $3/4+o(1)$ in the required reflection.
It cannot spoil the small-values replacement, which uses
neighbors only, or cause a singleton or edge to fail by the
distance bounds. On a square through $v$ the opposite corner
still needs at least $3/4-o(1)$ for a miss. Hence the sum
distance from $v$ to $q$ is at most $5/4+o(1)$, incompatible
with a required $3/2-f$ at least $3/2$ at $v$. On an avoiding
square containing a neighbor, the opposite corner to that
neighbor similarly bounds the distance from the neighbor
to $q$ by $5/4+o(1)$. Yet $3/2-f$ at the neighbor exceeds
$1.30-\varepsilon$. These estimates allow all changes at once.

Thus we would have an avoiding square without neighbors, with
every threshold at least $3/4-o(1)$. Take one of its changed
corners $c$ responsible for the loss and use the reflections
$f,g,h$ of the old failure \eqref{V:through} that caused the
change. The new square has pattern \eqref{V:array}, with $c$
at its top since neither negative value there approaches
$-5/4$. Both negative rows retain their required reflections
since their opposites do not occur in \eqref{V:array}.
The new blocker at $c$ is the reflection of $f$.
Both steps along edges away from $c$ therefore have increments
of $f$ tending to $+1$. By monotonicity these are two new
indices outside $i,j$, the only ones at which $c$ has a one.

The other top blocker cannot be $g$. Otherwise it would
decrease by one in the limit on the step from $c$ to the
bottom. This step is also available at $w$ where $g(w)$
already tends to $-5/4=\lim(-S)$. Thus $h$ is the other top
blocker and $g$ the bottom one. In the old reflections the
two new columns tend to
\[
 (1,0,1),\qquad (1,1,-1)
\]
by moving along the top and down to the bottom, respectively.
But a contrary request at the same $w$ caused the choice of
$c$ for correction. Its $g$ reflection agrees by the value
at $w$, while its $h$ reflection is opposite. By
\eqref{V:through} it supplies a column tending to $(1,1,1)$,
distinct from $i,j$ and both new indices. At least five
distinct coefficients of $f$ thus approach one. Their sum
is at most the total variation $3/2+2S$ allowed on the cube,
which tends to four. This contradiction proves the uniform
positive margin in Theorem~\ref{V:strict}(i).

\section{Three slabs: the two largest moduli in each row}\label{V:pairsec}

We prove Theorem~\ref{V:strict}(ii). Return to $H=1$, keeping
the maximizing corner $v=0$ and writing $f(v)=-S$ in these
units. Use the ordinary signs leaving ties free at exterior
corners. At exterior neighbors $b=e_i$, instead prescribe
low for every reflection $Y$ with $Y(v)\le0$, and for other
rows use the nearer signs at $b$, breaking a tie by the nearer
sign at $v$ if defined. In particular $f$ is always prescribed
low. The strict individual bound keeps all prescribed values
below one in low form and preserves signs at or beyond
endpoints. At nonexterior neighbors prescribe low for every
$Y$ with $Y(v)<0$, possible by the same perturbation using
$x_i=0$ as before. At other nonexterior corners impose only
coordinate signs.

\paragraph{Discard rule.}
Infeasibility at an exterior neighbor requires two positive
values with sum at least one by \eqref{V:sep}. If $f(b)\le0$,
discard the larger positive request, preferring a row of value
at most zero at $v$ in case of a tie. If $f(b)>0$, discard
the positive request other than $f$. In either case call
the discarded reflection $g$ and the third prescribed
reflection $h$. The sum test restores feasibility.

In the case $A_0=f(b)>0$, put $B=g(b)$. We have
\begin{equation}\label{V:order}
 B>S,\qquad
 \text{if }g(v)=-r\le0\text{ then } SB>rA_0 .
\end{equation}
Indeed $A_0<1-S$ and $A_0+B\ge1$. Suppose $SB\le rA_0$
with $0\le r\le S$. Write $W=\lambda f+\mu g+\nu h$
as in \eqref{V:sep}. Then $\lambda,\mu>0$ and
$\nu\le1\le\lambda A_0+\mu B$. As in \eqref{V:outside}
the sum of coefficients outside $i$ is nonpositive and
\begin{align*}
 0&\ge\lambda(1-A_0)+\mu(1-B-S+r)-\nu S\\
  &\ge\lambda[1-(1+S)A_0]+\mu[1-S+r-(1+S)B].
\end{align*}
The first bracket is positive. For the second use
$B\le(r/S)(1-S)$, obtaining an affine lower bound in $r$
with positive endpoint values $1-S$ and $S^2$.
This proves \eqref{V:order}. In particular, when $g(v)\le0$,
on the edge from $v$ to $b$ we have $g\le0$ only where
$f\le0$, by comparing their zeros.

\paragraph{Rounding.}
Use $F,q,Q$ from \eqref{V:face} for a target with at least one
active height. Round each free coordinate of $q$ to a nearest
endpoint. The change in any required row is at most $1/2$.
We may choose a rounding $b$ with
\begin{equation}\label{V:round}
 Y(b)<1/2\quad\text{for all required }Y,\qquad
 Y(v)<1\quad\text{for all such }Y\text{ if }b\text{ is a neighbor}.
\end{equation}
A failure of the first inequality requires two coordinates
both at $1/2$ by the strict individual bound. In this square
the row blocks only its strictly maximizing corner. For the
second, suppose $b=e_i$, $Y(v)\ge1$ and $Y(b)\le1/2$.
The $i$th coefficient is $-a$ with $1/2\le a<1$, and
all others have modulus at most $1-a$. Moving from $b$
to $q$ in coordinate $i$ cannot decrease $Y$. To reach
$Y(q)\le0$ from $Y(b)\ge1-a$ requires two other coordinates
moving by exactly $1/2$, both decreasing $Y$ at rate $1-a$.
Again $b$ is the unique maximizing corner of this tied square
for that row. At most three of four choices are excluded.

\paragraph{A retained rounding.}
If $b\ne v$ it is exterior and \eqref{V:round} ensures that
all required signs are initially prescribed. If a required
$g$ was discarded then $g(b)<1/2$, so $f(b)>0$ and
\[
 S<g(b)<1/2,\qquad f(b)\ge1-g(b)>1/2,\qquad h(b)\le0
\]
by \eqref{V:order}. Thus $f$ is not active in either reflection,
using both comparisons of \eqref{V:round}. Since $q\ne b$,
\eqref{V:face} gives exactly two active rows $g,h$ in the
displayed reflections and $q$ inside an edge from $b$ to a
corner $c$. We have $g(c)<0$ and $h(c)<1/2$. Indeed if
$h(c)\ge1/2$, the common nonpositive point on this edge gives
$g(b)h(c)\le(-g(c))(-h(b))\le S^2$ by comparing the two
crossing times, impossible. If $c\ne v$ it differs in two
coordinates from $v$, so its ordinary signs work. If $c=v$,
\eqref{V:order} gives $f(q)\le0$ from $g(q)\le0$. This contradicts
$W(q)>0$ by $W(b)\ge1$ and \eqref{V:zero}.

\paragraph{Rounding to $v$ with nonpositive requests there.}
Suppose $b=v$ and all required $Y(v)\le0$. A required $f$
is unreflected. If some $Y(v)=0$, then $Y$ is not $f$ and
at some neighbor in $F$ we have $Y\le0$. There a discard
of a required sign forces $f$ positive since otherwise there
are two nonpositive values. Thus $Y=h$ in \eqref{V:order}.
But $W(v)<0$ by the positive multiplier on $f$, $g(v)\le0$
and $h(v)=0$, impossible.

If all required values at $v$ are negative, any nonexterior
neighbor in $F$ works. At an exterior neighbor with both
other rows required, $W(v)<0$ forbids discards. When just
$g$ besides possible $f$ is required, take a neighbor satisfying
\eqref{V:compare} with $r=-g(v)$. It cannot lose $g$ by
\eqref{V:order} if $f$ is positive there, or by nonpositivity
of $g$ otherwise. If only $f$ is required any neighbor in
$F$ works.

\paragraph{Rounding to $v$ with a positive request there.}
Now $q\ne v$. Write $q=\alpha u+\beta w$ for neighbors
$u=e_i,w=e_j$ with $0\le\beta\le\alpha\le1/2$ and
$\alpha>0$, omitting $w$ when $\beta=0$.
This is a convex combination with remaining weight on $v$.
All required signs at $u$ are initially correct.
For $Y(v)\le0$ this is by prescription. For $Y(v)>0$ we have
$Y(u)\le0$ if $\beta=0$, and otherwise $Y(u)\le S$ by
$Y(w)\ge-S$ and $\alpha\ge\beta$. Also $Y(u)\le1/2$.
Indeed if the $i$th coefficient is nonpositive use
\eqref{V:round} at $v$. If it is $a>0$, the $j$th is negative
of modulus $c>a$ by $Y(q)\le0$. Thus
\[
 Y(u)\le(1-\alpha)a+\beta c\le(a+c)/2\le1/2.
\]
A tie is resolved correctly since $Y(v)<1/2$.

If $\beta=0$ and a required $g$ is discarded, a row positive
at $v$ must be nonpositive at $u$. Thus that row is $h$,
$f(u)>0$ and $g(v)\le0$. Again \eqref{V:order} gives
$f(q)\le0$, contradicting $W(q)>0$.

For $\beta>0$ all rows are required. If a discard is necessary,
$W(q)\le0$ and \eqref{V:zero} imply
\begin{equation}\label{V:negative}
 W(w)\le-\alpha W(u)/\beta\le-1.
\end{equation}
If $S<1/2$, every required value at $w$ must be negative,
so it works. Let $S\ge1/2$. We show $g(w)<1/2$ and $h(w)<0$.

If $f(u)>0$ then $g(u)>S$ by \eqref{V:order}, so $g(v)\le0$
by the previous bound on rows positive at $v$. Thus
$g(w)\le g(v)+1-(g(u)-g(v))<1/2$ by the pair assumption.
If $h(w)\ge0$ then $h(w)\ge h(u)$, while
$f(w)\ge-S>f(u)-1$ and $g(w)\ge g(u)-1$. Hence
$W(w)>W(u)-\lambda-\mu\ge-1$, contrary to \eqref{V:negative}.

If $f(u)\le0$ then $g(u)\ge1/2$ and $h(u)>0$.
We have $h(v)\ge0$. Otherwise \eqref{V:zero} and the positive
multiplier on $h$ force $g(v)>0$. This gives $g(u)\le1/2$,
forcing a tie of the two positive values at $u$ in which
$h$ would have been discarded. Thus $h(w)<0$ by $h(q)\le0$.
For $g(v)\ge0$ the same reasoning using $g(q)\le0$ gives
$g(w)<0$, and for $g(v)<0$ the pair bound again gives
$g(w)\le1-g(u)+2g(v)<1/2$.

In both cases $w$ works. The low sign of $f$ is always kept,
$h(w)<0$, and $g(w)<1/2$ with $g(v)<1/2$. Its loss would
require $g(w)\ge1/2$ or $g(w)>S$. This finishes the proof
of Theorem~\ref{V:strict}.

\section{Three slabs: matching parities}\label{W:app}

We prove Theorem~\ref{W:main}. In this appendix $K$ is as in \eqref{slabs} with three heights $f_1,f_2,f_3$, and $j$ numbers the heights and
the numbers $M_j,R_j$. The letter $m$ is a threshold. We write $M_j<1$ for the bound on the coefficients of $f_j$. Distances are sums of
absolute coordinate differences. We repeat two short arguments of
Section~\ref{V:common} in the form that we need here.

\subsection{Signs on a square}\label{W:square}

A reflection replaces a height $Y$ in an interval $[0,S]$
by $S-Y$, including the constant. We sometimes rescale each
height before reflecting. Asking for an increase of the
reflection then means a decrease of the original height.
At each cube corner choose a vector strictly inward in
the cube coordinates, positive at a zero and negative at a
one. A corner is exterior if some height there is at or
beyond an endpoint of its interval. Only at exterior corners
do we impose additional signs, each written as a strict
increase by using the appropriate reflection. The nearer
choice for a row uses its smaller value among the two
reflections. Ties are left free unless specified.

\paragraph{Feasibility.}
In original unit intervals a sum of positive parts of the
prescribed values below one suffices. Indeed, if
the signs are impossible then separating the image of the
open inward orthant under the linear parts of the prescribed
heights from the open positive orthant gives a nonzero
nonnegative combination of those heights maximized at the
corner over $C$. Indeed its derivative is nonpositive on
the orthant and its closure. Normalize the largest multiplier
to one. Then the maximum is at least one since that row
attains one on $K$ where all others are nonnegative.
In particular the nearer choices work at exterior corners
since at least one value is nonpositive and the other
prescribed values are strictly below $1/2$.

\paragraph{Reduction.}
For a target $p$ take the smallest cube face containing it.
Every corner of that face supplies the correct coordinate
signs. If no extra height is active, any such corner works.
Otherwise reflect the active heights to vanish at $p$ and
call these the requested rows. A direction increasing all
of them with the correct coordinate signs illuminates $p$
since a sufficiently small step enters the interior.

On the face minimize the sum of the requested rows under
the constraint that each is nonpositive. Take an extreme
point $q$ of the minimizers, possible by compactness and
feasibility at $p$. Its own smallest cube face $Q$ has
dimension less than the number of requested rows. A dependence
of the columns at the fractional coordinates gives a line
segment through $q$ preserving all these values, and a square
basis of columns allows them all to decrease. At every corner
of $Q$ some requested row is nonpositive, since otherwise
moving slightly away from that corner within $Q$ decreases
them all. Thus all corners of $Q$ are exterior. We count
an unassigned sign as a miss and will show that one of
these corners supplies all requested signs.

\paragraph{A blocked square.}
Suppose coefficient moduli after scaling are at most one
and a missed row has requested value strictly above
$m=1/2$. A singleton or edge cannot fail since a nearest
corner to $q$ has all requested values at most $m$.
A failure therefore requires a square and all three rows.
Suppose at each corner there is a row of value above $m$,
called a blocker. We may restrict this designation by
replacing $m$ with a larger row-specific threshold whenever
each corner still has a blocker.

No row blocks three corners. Otherwise take the remaining
corner as $(1,1)$, writing $q=(\alpha,\beta)$.
Interpolation along each blocked edge gives
$\alpha,\beta>m$. The value at $(1,1)$ exceeds $m-1$ by
the coefficient bound. Interpolation on the triangle of
this corner and its two neighbors gives
$0\ge Y(q)>m-(\alpha+\beta-1)$. Thus the sum distance to
$(1,1)$ is below $m$ and no row could block it.
No row blocks opposite corners, since the equal diagonal
sums would give a third corner for that same row.
Two opposite edges cannot both have their ends blocked
by one row per edge, since $q$ would have distance above
$m$ to both. Some row must block an adjacent pair by counting.

\subsection{Matching the two parities}

For part (i) of the theorem multiply the three heights by $S=11/8$. Use
\[
 m=1/2,\qquad T=S/2=11/16,\qquad D=3/4,\qquad
 C_0=4/5,\qquad B=S-m=7/8 .
\]
The heights now range over $[0,S]$, with coefficient moduli
at most one. All decimal numbers below are exact rationals.
The parity of a cube corner is its coordinate sum modulo two.
The parity of three reflections is the number of reflected
rows modulo two, relative to the fixed original orientations.

At an exterior corner use the nearer choices except as follows.
If one row is uniquely closest to $T$, let $P,Q'$ be the
other two values in their nearer reflections. Put
$u=1+\min(P,Q')$ and read $A(u)$ from the table.
\[
 \begin{array}{c|cccc}
 u&(-\infty,T)&[T,C_0)&[C_0,B)&[B,\infty)\\ \hline
 A(u)&B&C_0&D&T
 \end{array}
\]
If the distinguished value lies strictly in $(S-A(u),A(u))$,
choose its reflection to make the parity of the triple
equal to the parity of the corner. The open interval is
invariant under reflection and is empty for $A(u)=T$.
For a changed choice of value $y$, one other value is
nonpositive and the other is strictly below $\min(y,S-y)$
by unique closeness. Thus the sum test holds after division
by $S$. Every requested value at most $m$ gets its sign.

\paragraph{Consequences of a failure.}
We would have a square as in Section~\ref{W:square} with a blocker
strictly above $m$ at each corner. Call a corner matched
if its parity is the parity of the required reflections.
The two matched corners are opposite. We use three observations.

\begin{enumerate}
\item At a missed matched corner either a value reaches $B$,
two values sum to at least $S$, or a value $y\in[T,B)$
reaches $A(u)$ with the other two rows in their nearer
reflections. Indeed absent the first two alternatives,
values all below $T$ work by parity. Otherwise a unique
row reaches $T$ and the others are strictly below its
complement. Thus it is uniquely closest and the parity rule
would serve it if $y<A(u)$.
\item At a matched corner with unique blocker, its value
$y$ is at least $T$. When $y<B$, both other values are
at least $U(y)-1$, where
\[
 U(y)=
 \begin{cases}
 T & C_0\le y<B,\\
 C_0 & D\le y<C_0,\\
 B & T\le y<D .
 \end{cases}
\]
Indeed the other values are at most $m$, so the pair
alternative cannot apply and the table implies $u\ge U(y)$.
\item At an unmatched corner with unique blocker and the
other two values at least $u_0-1$, the blocker has value
at least $S-A(u_0)$. A smaller value is below $T$ and would
retain its nearer sign since $A$ is nonincreasing.
\end{enumerate}

\paragraph{Excluding two blockers at a matched corner.}
Suppose two rows block a matched $v=(0,0)$.
The opposite $w=(1,1)$ has just the third blocker with
value $l\ge T$. That row cannot also block a neighbor of $w$.
Indeed the remaining corner would need one of the two rows
at $v$, giving opposite blocked edges. Thus these two rows
each block a different incident edge of $v$.
Interchange axes so that $q=(\alpha,\beta)$ has
$\alpha\ge\beta$. We have $\beta>m$ and $\alpha+\beta\le2-l$.

Suppose $l<B$ and put $U=U(l)$. Let $z$ be the value at
$v$ of the bottom blocker, with signed rates of decrease
$p,r$ to the right and up. Then $p\le z-m$ and
$p+r\le z+1-U$ by the value at $w$. Thus
\[
 z\le \alpha p+\beta r
 \le \alpha(z-m)+\beta(1+m-U).
\]
This forces $\beta>m/(1+m-U)$ since $z>m$ and $\alpha<1$.
For $l\ge C_0$ it gives $\alpha+\beta>16/13>2-C_0$,
and for $l<C_0$ it gives $\alpha+\beta>10/7>2-T$,
both impossible.

Thus $l\ge B$. Write $x=\alpha-m$, $y=\beta-m$.
Then $x,y>0$ and $x+y\le1-B=1/8$. The left blocker is
at most $\alpha$ at $(0,\beta)$ and greater than $m$ at
$(0,1)$. By interpolation and its analogue on the bottom,
the two blockers at $v$ have respective strict upper bounds
\[
 m+\frac{x}{m-y},\qquad m+\frac{y}{m-x}.
\]
Their sum is below $2m+1/3<S$ since each denominator is at
least $3/8$. Also each value is below $D$ since
$x/(m-y)\le(x+y)/m\le1/4$ and likewise for the other.
By observation 1 one must be in $[T,D)$ and the third row
at $v$ must be at least $B-1$ by the table. But that row
has value $l\ge B$ at $w$. From $w$ both distances to $q$
are below $m$. Writing these as $d_1\ge d_2$ with signed
rates of decrease $p,r$ in that order, $p+r\le l+1-B$ gives
\[
 l\le d_1p+d_2r\le d_1+d_2(l-B)<l
\]
since $p\le1$ and $d_1p+d_2r=(d_1-d_2)p+d_2(p+r)$. Thus each matched corner has a unique blocker.

\paragraph{Using opposite values.}
Some row blocks an edge. Use it as bottom with the matched
corner at bottom right. Write $q=(\alpha,\beta)$ in these
coordinates. Let $h$ be the bottom row's value at bottom
right and $l$ the blocking value at top left. These rows are distinct. Neither can block top
right, since this would give three corners for the bottom
row or opposite blocked edges. Thus only the third row blocks
top right, with value $r$. The two other values there are
at least $h-1,l-1$ respectively. By observations 2 and 3,
\[
 h,l\ge T,\qquad r\ge S-A(\min(h,l))\ge S-C_0=0.575 .
\]
Interpolating at the bottom and using the two top distances,
\begin{equation}\label{W:three}
 \beta>m+\alpha(h-m),\qquad \alpha\ge\beta+l-1,\qquad
 \alpha+\beta\le2-r\le1.425 .
\end{equation}
If $h<B$, the top left blocker is at least $U(h)-1$ at
bottom right. With distances $d_1\ge d_2$ from top left to
$q$ and corresponding signed rates of decrease $p,r'$,
we have $p+r'\le l+1-U(h)$, so
\[
 l\le d_1p+d_2r'\le d_1+d_2(l-U(h)),\qquad
 d_1\ge(1-d_2)l+d_2 U(h)\ge T .
\]
As $1-\beta<m$, necessarily $d_1=\alpha$.

For $l<B$ the corresponding comparison from bottom right
gives $d_1\ge(1-d_2)h+d_2 U(l)\ge T$. Here $d_1=\beta$.
Indeed if $h<B$ we already have $\alpha\ge T$.
If $h\ge B$, \eqref{W:three} gives
$\alpha>m+\alpha(B-m)+T-1$, hence $\alpha>0.3$.
Taking $d_1=1-\alpha$ would imply
$1-\alpha\ge(1-\beta)B+\beta T$, so
$\alpha\le1-B+\beta(B-T)<0.3$ since
$2\beta\le3-r-l\le3-0.575-T$.
We have proved
\begin{equation}\label{W:opposite}
 \begin{aligned}
 h<B&\ \Longrightarrow\ \alpha\ge\beta l+(1-\beta)U(h),\\
 l<B&\ \Longrightarrow\ \beta\ge\alpha h+(1-\alpha)U(l).
 \end{aligned}
\end{equation}

\paragraph{Finishing the comparison.}
If $h,l<B$, then $\alpha,\beta\ge T$. If either $h$ or $l$
reaches $C_0$, \eqref{W:opposite} gives
$\alpha+\beta\ge2T+T(C_0-T)>1.425$. Otherwise both $U$
values are at least $C_0$, giving
$\alpha+\beta\ge2C_0/(1+C_0-T)>1.425$.

If $h<B\le l$, then $\alpha\ge T+\beta(B-T)>0.78125$ by
\eqref{W:opposite}. Hence $\alpha+\beta>m+1.1875\cdot0.78125
>1.425$ by \eqref{W:three}.

If $h,l\ge B$, \eqref{W:three} gives $\alpha>0.6$ and
$\beta>0.725$. But $r\ge T$, so $\alpha+\beta\le1.3125$.

Finally let $l<B\le h$. Use $\beta\ge\alpha B+(1-\alpha)U(l)$.
\begin{itemize}
\item For $C_0\le l<B$ we have $\beta\ge T+0.1875\alpha$
and $\alpha\ge\beta-0.2$. Thus $\alpha\ge0.6$ and
$\alpha+\beta\ge1.4$, whereas $r\ge S-D$ gives
$\alpha+\beta\le1.375$.
\item For $D\le l<C_0$ we have $\beta\ge0.8+0.075\alpha$
and $\alpha\ge\beta-0.25$. Thus $\alpha\ge22/37$ and
$\alpha+\beta\ge0.8+1.075\cdot22/37>1.425$.
\item For $T\le l<D$ we have $\beta\ge B$ and
$\alpha\ge B+T-1$, so $\alpha+\beta\ge1.4375$.
\end{itemize}
This rules out every failure, proving part (i).

\subsection{Unequal row bounds}

Assume the hypothesis of part (ii). We may suppose $R_1+R_2+R_3+R<6$.
Indeed, if the sum is at least six, move the three reciprocals
linearly toward one until the sum is just below six.
The strict inequality of (ii) then holds by continuity since
$R>1$ at the crossing, and the new coefficient caps are larger.

Multiply each height by its own $R_j$ so the new intervals
are $[0,2T_j]$ for $T_j=R_j/2$ and all coefficient moduli
are at most one. Put
\[
 \mu=\min_j T_j-1/2,\qquad w=3\mu/20,\qquad t=\mu/8.
\]
Then $0<\mu<1/4$ and every $T_j<3/2$. For every ordering
$L,R',H$ of the three rows, writing $T_r=T_{R'}$,
\begin{equation}\label{W:scaled}
 T_L+T_r+2T_H\ge T_L+T_r+T_H+1/2+\mu>3-\mu/20 .
\end{equation}

\paragraph{Varying thresholds.}
At an exterior corner modify the nearer choices only if
exactly one value is within $w$ of its midpoint (including
equality), and the other two values in nearer reflections
are at least $1/5$ below their own midpoints. Denote the
latter values by $P,Q'$ and their midpoints by $U,V$ in
the same order. Let $T$ be the distinguished midpoint and
put $E=P+Q'+3-U-V$. Use the parity of the three reflections
with respect to the original rows. Prescribe an increase
of the distinguished row in the reflection whose value is
below the corresponding threshold, choosing either at equality.
\[
 \begin{array}{c|cc}
 &\text{even}&\text{odd}\\ \hline
 \min(P-U,Q'-V)<-11/10 & T+C_*(E)&T-C_*(E)\\
 \text{otherwise} & T-t&T+t
 \end{array}
\]
Here $C_*$ is constant $1.2t$ up to $-2t$, constant $0.8t$
from $2t$ on, and linear between, with slope $-1/10$.
Thus $C_*\le1.2t=w$. The thresholds add to $2T$ so either
tie choice is consistent. In the original units the distinguished
value is at most $1/2+w$. Among the other two one is
nonpositive and the other at most $1/2-1/15$ since $M_j>1/3$.
As $w<3/80$ the sum test gives feasibility.

\paragraph{Identifying the rows before using parity.}
A miss needs a required value at least $T_j-w>1/2$.
Use this inclusive threshold for each blocker in the
square argument of Section~\ref{W:square}. On a failing square a row
$H$ reaches its threshold on the bottom edge, and distinct
other rows $L,R'$ reach theirs at top left and top right.
Denote these top values by $l,r$. Write $q=(\alpha,\beta)$
and $\rho=1-\beta$. Then $\beta\ge T_H-w$ and
\[
 \alpha+\rho\ge T_L-w,\quad 1-\alpha+\rho\ge T_r-w,\quad
 \min(\alpha,1-\alpha)\ge2(\mu-w),\quad \rho\ge\mu-w,
\]
where the last bound follows by adding the top comparisons.
Write the slopes of $L,R'$ respectively as
$(-1+X_L,1-Y_L)$ and $(1-X_r,1-Y_r)$, and let $H$
have vertical slope $-1+Z$. These five deficits are
nonnegative. Put $X=\alpha X_L+(1-\alpha)X_r$, $Y=Y_L+Y_r$.
By the values at $q$,
\begin{equation}\label{W:slack}
 l+r+X+\rho Y\le1+2\rho,\qquad H(\alpha,0)+\beta Z\le\beta .
\end{equation}
Let $D_L=l-T_L+w$, $D_r=r-T_r+w$ and let $D_0,D_1$
be the bottom values of $H$ minus $T_H-w$. All are
nonnegative. By \eqref{W:scaled} and \eqref{W:slack},
\[
 D_L+D_r+2(1-\alpha)D_0+2\alpha D_1+X+\rho Y+2\beta Z
 <\mu/20+4w=0.65\mu .
\]
Every surplus or deficit on the left has coefficient at least
$\mu-w=0.85\mu$. Thus their unweighted sum is below
$13/17<0.8$.

At either top corner both other rows are at least their own
midpoint minus $(1+w)$ since each reaches its threshold one
step away. At bottom right the $L$ value is
$T_L-w-2+D_L+X_L+Y_L<T_L-1.2$, and similarly for $R'$
at bottom left. Each nondesignated value at any corner is
below its own midpoint minus $1/5$. Indeed from a designated
top corner one loses at least one unit minus the corresponding
deficits, and from a bottom $H$ value one loses $1-Z$
vertically. The starting surplus plus all deficits is below
$0.8$. Hence only the designated blocker can be missed,
and the other two rows have the required nearer reflections.
The table distinguishes bottoms from tops since $1+w<1.1$.
If the designated value exceeds its modification interval it
exceeds its threshold anyway, so all comparisons use the
same parity.

\paragraph{The two comparisons.}
At the bottom corners from left to right the arguments are
\[
 E_0=l+r-T_L-T_r+Y+X_r,\qquad
 E_1=l+r-T_L-T_r+Y+X_L .
\]
In odd parity $l+r\ge T_L+T_r+2t$, so both arguments are
at least $2t$. Thus $H(\alpha,0)\ge T_H-0.8t$ and
\[
 3\ge l+r+2H(\alpha,0)\ge T_L+T_r+2T_H+0.4t>3
\]
by $0.4t=\mu/20$.

In even parity the bottom values of $H$ reach at least
$T_H+0.8t$. This gives $T_H\le1-\rho-0.8t$, while
$1+2\rho\ge T_L+T_r-2t$. So the middle
expression of \eqref{W:scaled} is at most $5/2+\rho+\mu+1.2t$, and \eqref{W:scaled} yields
\[
 \rho>1/2-\mu-\mu/20-1.2t=1/2-1.2\mu>1/5.
\]
Now $l+r\ge T_L+T_r-2t$, so $E_0,E_1\ge-2t$.
Interpolate the bottom thresholds with weights $1-\alpha,\alpha$.
The deficits in $E_0,E_1$ then average to $Y+(1-\alpha)X_r+\alpha X_L=Y+X$.
The Lipschitz bound gives
\[
 H(\alpha,0)\ge T_H+1.2t-(l+r-T_L-T_r+2t+Y+X)/10 .
\]
Consequently
\begin{align*}
 3&\ge l+r+2H(\alpha,0)+X+\rho Y\\
  &\ge T_L+T_r+2T_H+0.4t
    +0.8(l+r-T_L-T_r+2t+X)+(\rho-0.2)Y>3 .
\end{align*}
The contradiction in both parities proves part (ii).

\section{Four intervals with strict spreads}\label{Z:strictapp}

We prove Theorem~\ref{four}(b), and with it \eqref{H} under the strict hypothesis. Let $m=4$ and
$c_j<\min_i s_i$ for every $j$. Write $\kappa=h+f_0$ for the number of crossed corners.

\begin{proof}[Proof of Theorem~\ref{four}(b)]
Rescale the last coordinate so that the shortest length is $1+\eta$
for some $0<\eta<1$ and every spread is at most one. This is possible
by the strict inequalities. We use the sum of absolute differences
as distance in the base. Any difference of endpoints, and hence
each of $D_i,E_j,g$, changes by at most this distance.

\paragraph{The two directions.}
Use both pure directions at open corners. At each crossing write
$g$ for the value there and put
\[
 P=\{i:D_i\le1,\ D_i<g+\eta\},\qquad
 N=\{j:E_j\le1,\ E_j<g+\eta\}.
\]
Choose one direction for each line of the table, with the strict
inward base signs. A line serves a vertex if it includes all its
requests and respects the fixed base coordinates.
\[
\begin{array}{c|cc}
 &\text{lower requests}&\text{upper requests}\\ \hline
 + & D_i\le1 & j\in N\\
 - & i\in P & E_j\le1
\end{array}
\]
Each line includes a maximizing lower and minimizing upper.
Across the two lists of either line,
\[
 U_j-L_i=D_i+E_j-g<1+\eta ,
\]
so the lists are disjoint.

To see feasibility suppose there is a separating combination
as in Lemma~\ref{Z:mid}, with largest multiplier one.
The sums of multipliers divided by the respective lengths on
the two sides must be equal by independence of $t$. If either
list is a singleton, the common sum is positive and at most
$1/(1+\eta)$. The combination at the corner is this sum times
a weighted average of $U_j-L_i$ across the lists, hence below one.
Otherwise there are two requests of each kind. Evaluate at $t=B$.
The two extreme terms are nonpositive. For the remaining lower
$i$ and upper $j$ the positive parts total at most
\[
 \frac{\max(0,D_i-g)+E_j}{1+\eta}<1,
\]
by the pair inequality if $D_i>g$, and by $E_j\le1$ otherwise.
This again contradicts full range.

\paragraph{One kind of request.}
First use both lines everywhere they are specified.
At a vertex with $f=0$ the base corner itself works. For $1\le f\le2$
there are two adjacent corners of the base face within distance one
of $p$. On a square reflect and order to get $0<a\le b\le1/2$
and use $00,01$. Either corner works, since the requested distances
$D_i$ or $E_j$ start at zero and increase by at most one.

For $f=3$ all four ends of the requested kind tie at $p$.
Reflect and order so $0<p_1\le p_2\le p_3\le1/2$ on the free
coordinates. We show that at least one of $000,100,010,001$
is open. Suppose all four are crossed. At each select a pair
$i,j$ witnessing $L_i-U_j\ge0$. Since all these gaps at $p$
are at most $-1-\eta$, the gain in $L_i-L_j$ from $p$ to
the selected corner is at least $1+\eta$.

Subtract common slopes to put all slope vectors in $[0,1]^3$.
At a corner $v$ the gain is at most the distance from $p$.
More precisely, in coordinate $l$ the first slope prefers bit
$v_l$ and the second prefers $1-v_l$. The loss from the distance
bound equals the sum of their absolute departures from these
bits, weighted by $|v_l-p_l|$, over all coordinates.
For each row assign a triple of majority bits among its preferences,
breaking ties arbitrarily. Let $n_l$ count mismatches between
preferences and assigned bits in coordinate $l$. Total loss is
at least $\sum_l p_l n_l$, since absolute error to a list of bits
is minimized by a majority value. The eight preferred triples are
all distinct. Each of the four rows can therefore match at most
one triple exactly, giving $\sum_l n_l\ge4$.

We also have $n_2+n_3\ge2$. Otherwise erase coordinate one.
Each projected pattern occurs twice, so each matches the projection
of an assigned triple, necessarily of a unique row. At least one
of the two pairs $\{000,100\}$ and $\{010,001\}$ has no projected
mismatch. For the first pair the same two rows would occur in the
same order. Interpolating along the edge to $(p_1,0,0)$ preserves
gain at least $1+\eta$ at distance at most one. For the second pair
the same rows would occur in reverse orders, so their difference
would change by at least $2+2\eta$ across distance two. Both are
impossible. Thus the loss is at least $2p_1+2p_2$. Subtract this
from the total distance $3+2\sum_l p_l$ to bound the total gain
by $3+2p_3\le4$, a contradiction.

\paragraph{Both kinds of request.}
Use $q$ from Lemma~\ref{Z:move} and only corners of its smallest
base face. Put $G_{ij}=L_i-U_j=g-D_i-E_j$.
For $i\in I,j\in J$ we have $G_{ij}(q)\ge0$ and
$D_i(q)=E_j(q)=0$. At a crossing within distance one of $q$,
all requested distances are at most one. If neither line serves,
some requested $i,j$ have $D_i,E_j\ge g+\eta$, so
\begin{equation}\label{Z:miss}
 G_{kj}\le-\eta\quad(k\in I),\qquad G_{il}\le-\eta\quad(l\in J).
\end{equation}
Call $i,j$ the missed lower and upper there.

If $q$ is a corner, it serves. On an edge, failure at both
endpoints would give a requested gap strictly negative at both,
contradicting interpolation. Indeed at an open endpoint all gaps
are negative, and for two failed crossings take the missed lower
from one and the missed upper from the other.

On a square reflect and order so $q=(a,b)$ with $0<a\le b\le1/2$.
Call $00,01$ near and $10,11$ far. The near corners are within
distance one. Suppose neither serves. A gap strictly negative at
both near corners and nonnegative at $q$ is positive at both
far corners, since for $u=0,1$
\begin{equation}\label{Z:segment}
 q=a(1,u)+(1-a)\left(0,\frac{b-au}{1-a}\right).
\end{equation}
If both near corners are open this applies to every requested pair.
If just one is open it applies to all pairs in \eqref{Z:miss} for
the other corner. In either case both far corners are crossed and
all requested distances there are strictly below $g$.
At the far corner adjacent to a near open one we have $g<1$,
so both lines serve there.

\paragraph{Two failed near crossings.}
Suppose both near corners are crossed and neither serves.
For any requested pair with gap negative at both, its two distances
at both far corners are strictly below $g$ by \eqref{Z:segment}.
Every missed label at either near corner belongs to such a pair,
by matching it with the missed label of opposite type from the
other corner. In fact at most one requested label can be left out.
If either requested set is a singleton then all pairs qualify by
\eqref{Z:miss}. Otherwise the sets both have size two. If the two
missed pairs coincide then \eqref{Z:miss} includes every label
at both corners with a common partner, and if they differ then
at least three labels were missed. Hence at a far corner where
all requested distances are at most one, one of the lines serves,
using its broader list on the side of any remaining label.

It remains to show that at least one far corner has no requested
distance above one.
At a near corner a requested upper $j$ cannot attain $A$,
since $U_j-L_i\le1$ for every requested lower $i$ and $s_j>1$.
Likewise a requested lower cannot attain $B$. At a far corner
$U_j-L_i\le2$, so neither $L_j-L_i$ nor $U_j-U_i$ can exceed one.

There are at least three requests since the original vertex had
at least two free coordinates and full rank there. If one row $e$
is unrequested, reverse the vertical coordinate if necessary to
make $I=\{i\}$ and $|J|=2$. Both near corners must have $L_e=A$,
since $i$ is missed and requested uppers cannot attain $A$.
Thus $L_e>L_i$ at both but $L_e\le L_i$ at $q$, so $L_e<L_i$
at both far corners by \eqref{Z:segment}. Also $U_e=A+s_e>B+1$
at both near corners, strictly above both requested uppers.
Thus $U_j-U_e<1$ for each of them at both far corners by adjacency.

Consequently a distance above one must arise from two requested
labels of the same kind. Each kind has size at most two, since a
singleton opposite three would have to be extreme at the near
corners and could not be missed. The same two labels cannot give
a distance above one at both far corners. Opposite orders would
violate the spread along the edge. Equal orders would preserve
the difference above one at $(1,b)$, at distance $1-a$ from $q$
where the ends tie.

Thus two such failures require two lowers $r,k$ and two uppers
$j,l$. After vertical reversal if needed we have
\[
 L_{r}-L_k>1\text{ at }10,\qquad U_j-U_l>1\text{ at }11.
\]
By adjacency $L_{r}>L_k$ at $00$ and $U_j>U_l$ at $01$.
The near extremes must be of the requested kind as proved above,
so $k$ is missed at $00$ and $j$ at $01$. Thus $G_{kj}<0$ along
the near edge, giving $\partial_1 L_k>\partial_1 L_j$ by comparison
with $q$. The last two displayed differences vanish at $q$.
Their second-coordinate contributions are at most $b$ and $1-b$,
respectively, hence
\[
 \partial_1(L_{r}-L_k)>\frac{1-b}{1-a},\qquad
 \partial_1(L_j-L_l)>\frac{b}{1-a}.
\]
Together these give $\partial_1(L_{r}-L_l)>1$, a contradiction.
This proves coverage with two directions per corner.

\paragraph{Three directions for all compatible requests.}
At a crossing call two nonempty lists of lower and upper requests
compatible if every pair across them satisfies $U_j-L_i<1+\eta$.
After division of $t$ by $1+\eta$ this is the notion of Lemma~\ref{AA:compat}.
So at most three directions serve every compatible pair of lists,
including each original line.

\paragraph{Saving directions.}
Let $T$ be the set of crossings where one line of the table
contains all the signs of the other. It includes every crossing
with $g>1-\eta$. One cover saves $|T|$ directions simply by
retaining a containing line there.

For a second cover choose a parity of the sum of the corner bits.
Keep both pure directions at every open corner. At crossings of
the opposite parity keep both lines outside $T$ and use the
directions of Lemma~\ref{AA:compat} inside $T$. At crossings of the chosen
parity retain only one line. In $T$ retain a containing line.
Elsewhere keep line $+$ if $|N|\ge2$, line $-$ if $|P|\ge2$,
and either if both are singletons. These instructions are consistent
since $P,N$ are disjoint and nonempty, and if both have size two
the lines coincide.

A pure vertex still works. For $f=0$ the extreme requests are kept,
for $f=1,2$ the two adjacent choices have opposite parities, and
for $f=3$ an open corner remains available.
Suppose a mixed vertex loses coverage. Among the corners of the
smallest face of $q$ where an original line served it, pick one
$w$, preferring a near corner on a square if possible.
It has the chosen parity and lies outside $T$. Interchanging lower
and upper roles by vertical reversal if necessary, suppose line
$+$ served at $w$ and was removed. Then $J\subseteq N(w)$ and
$|N(w)|=1$. Thus $J=\{j\}$ and $U_j(w)=B(w)$. Some $i\in I$
has $D_i(w)\ge g(w)+\eta$, so $G_{ij}(w)<0$.

At any corner $v$ of this face within distance one of $q$ where
neither original line served, we have
\[
 G_{kj}(v)<0\quad(k\in I)
\]
by openness or \eqref{Z:miss} with the sole upper $j$.
In particular $q\ne w$. On an edge the other endpoint has
opposite parity and retained all original coverage, so the last
inequality contradicts $G_{ij}(q)\ge0$ by interpolation.
If $w$ is far on a square, neither near corner originally served,
contradicting \eqref{Z:segment} for $G_{ij}$.

Hence $w$ is near. Let $v$ be the other near corner and $c$
the corner opposite $v$. Both are adjacent to $w$ and retain
all original coverage. We have
\[
 q=xw+yv+zc,\qquad z=a,\quad y\in\{b,1-b\},\quad x=1-y-z\ge0,
\]
where $y=b$ for $w=00$ and $y=1-b$ otherwise.
Since $y,z>0$, this gives $G_{ij}(c)>0$. Thus $c$ is crossed and
$D_i(c),E_j(c)<g(c)$. For any $k\in I$ with $G_{kj}(c)\le0$,
the same triangle forces $G_{kj}(w)>0$, whence $G_{kj}(c)>-1$
by adjacency. The requests at $c$ are therefore compatible.
If $c\in T$ the directions of Lemma~\ref{AA:compat} serve them.

Otherwise $g(c)\le1-\eta$, so $i\in P(c)$ and $j\in N(c)$.
Failure of line $+$ requires a $k\in I$ with $D_k(c)>1$.
Then $G_{kj}(c)<0$, hence
\[
 L_k(w)>U_j(w)>L_i(w),\qquad L_k(w)>L_j(w).
\]
By adjacency neither $i$ nor $j$ can exceed $L_k$ by more than
one at $c$. The fourth label must attain $A(c)$. Thus $P(c)$
contains that label and $i$, while $j\in N(c)$ excludes $j$
from the lower list of line $+$ and $D_k(c)>1$ excludes $k$.
So line $-$ contains line $+$, contradicting $c\notin T$.

For either choice of parity the saving is at least the number
of crossings of that parity minus the number of opposite crossings in $T$.
Averaging and comparing with our first cover gives a saving of
at least $\max\{|T|,(\kappa-|T|)/2\}\ge \kappa/3$. The all-open case
and equality now follow from Lemma~\ref{Z:open}.
\end{proof}

\section{Four intervals with spreads up to the shortest length}\label{AA:app}

We prove Theorem~\ref{four}(a). Let $m=4$ and $c_j\le\min_i s_i$ for every $j$.
When a spread equals the shortest length, both signs can be requested for the same height at
distance one. So we use different lists according to the type of the corner. The proof first covers
the polytope, and then chooses which directions to discard by parity, by ties among endpoints
and by a coloring of the flat corners.

Rescale $t$ so the shortest length is one. All spreads are at
most one. Distances in the base are sums of absolute coordinate
differences. Write
\[
 D_i=A-L_i,\qquad E_j=U_j-B,\qquad G_{ij}=L_i-U_j=g-D_i-E_j.
\]
All these functions and $g$ change by at most the distance.
We have $D_i+E_i=s_i+g$. We choose directions at base corners
with strictly inward base signs there. A plus request on label
$i$ means increasing height $(t-L_i)/s_i$, a minus request means
decreasing it. Pure directions of either sign, serving that sign
on all rows, exist by taking a sufficiently large last velocity
of the corresponding sign.

\subsection{Choosing the lists}

Fix the parity of each base corner by the sum of its original
bits modulo two. Reflections for local calculations may exchange
the parities. Use both pure directions at open corners. At even
flat corners use pure plus and a direction for $D_i=0$, $E_j<1$,
with plus requests on $i$ and minus requests on $j$. At odd flat
corners use pure minus and a direction for $D_i<1$, $E_j=0$.

At a positive corner start with these two lines, taking one
direction for each. The first line in each pair is called broad
plus, the second broad minus.
\[
\begin{array}{c|cc}
 &\text{plus }i&\text{minus }j\\\hline
0<g<1 & D_i<1 & E_j\le g\\
      & D_i\le g & E_j<1\\\hline
g=1 & D_i\le1 & E_j<1\\
    & D_i<1 & E_j\le1\\\hline
g>1 & D_i\le1 & E_j\le1\\
    & D_i\le1 & E_j\le1
\end{array}
\]
Call these the original lines. If $0<g<1$, two uppers attain $B$
and some lower has $D_i=1$, replace broad plus by $D_i\le1$, $E_j=0$.
Indeed the two minimizing upper labels have $D\ge1+g$, leaving just
a maximizing lower and the lower with $D_i=1$. So broad minus
already contains every sign of the old broad plus. Make the
vertically reversed adjustment if two lowers attain $A$ and some
upper has $E_j=1$. The cases cannot coincide.
All mixed lists above contain both kinds of extreme and satisfy
$U_j-L_i=D_i+E_j-g<1$, so Lemma~\ref{AA:compat} applies.
In particular these choices preserve every list originally served.

A pure vertex has just one kind of request. At any corner of its
base face it is covered when all its requested distances $D_i$
for lowers or $E_j$ for uppers are strictly below one.
Section~\ref{AA:mixed} proves mixed coverage, and Section~\ref{AA:pure} proves coverage of
pure vertices, even after some directions are removed.
We may reverse $t$ and exchange the two signs, also exchanging
the two parity conventions at flats. In any oriented base face
subtract common slopes to place every slope in $[0,1]$.

\subsection{Covering mixed vertices}\label{AA:mixed}

Use the point $q$ of Lemma~\ref{Z:move} and only corners of its
smallest base face. At $q$ all requested distances vanish and
$G_{ij}(q)=g(q)\ge0$ on $I\times J$. The extreme labels of
each kind are exactly the requested ones, since $q=p$ or all
rows were requested and the motion gave $g(q)>0$.
A corner $q$ serves directly.

\paragraph{Saturation on a square.}
Suppose some requested distance is one at a corner within distance
one of $q$. This requires a square. By reversal take $D_i=1$.
For a maximizing lower $k$ at the corner, $L_k-L_i$ must have
gained one from a tie at $q$, so $k$ is also requested. The
distance is exactly one and both coordinate gains saturate.
Reflect and permute to put $q=(a,a)$, $0<a\le1/2$, with the
corner at $01$ or $10$. The two lower slopes are $10,01$ in
some order. On the other diagonal $(z,z)$ the two lowers agree
in a function $M(z)$ of slope one. Every other endpoint there
has slope in $[0,2]$.

Some requested gap is positive at $00$ or $11$. Otherwise all
requested gaps vanish along the diagonal by affinity. This is
impossible if $g(q)>0$, and for $q=p$ following the diagonal
with last coordinate $M(z)$ would preserve all tight equations,
contrary to rank.

At either diagonal endpoint every requested lower distance is
strictly below one. Indeed any lower exceeds $M$ by at most
$1-a$ by comparison with $q$. For a third requested lower, the
two tied ones can exceed it by at most $1-a$. The only other row
is an upper request whose lower starts at least one below the
third lower at $q$ and can gain at most $2(1-a)<2$.

If some requested gap at $00$ is positive, choose $00$.
All requested upper distances there are at most $2a\le1$.
If one equals one, then $a=1/2$ and this gives another saturated
pair, of requested uppers. Both tied lowers attain $A$ there,
since each lower of an upper row starts at least one below $M$
and can gain at most $a$ relative to it. Thus the adjustment
or the rule for $g\ge1$ serves every request.

If all requested gaps at $00$ are nonpositive, choose $11$.
Every requested upper has diagonal slope at most one, since
it is at least $M$ at $00$ and at most $M$ at $q$. Hence its
distance at $11$ is at most $1-a$ by nonnegativity of all diagonal
slopes.

In the remaining cases at the chosen corner all requested distances
are below one and some requested gap is positive. A sole requested
upper then has distance below $g$, giving broad plus. Otherwise
there are just two requested lowers, both equal to $M$, so both
their distances are below $g$, giving broad minus. These conclusions
apply directly for $g\ge1$ as well.

\paragraph{Without saturation.}
All requested distances at corners within distance one of $q$
are now strictly below one. At such a positive corner where
neither original line serves, $0<g<1$ and some requested $i,j$
have $D_i,E_j>g$. Thus
\begin{equation}\label{AA:miss}
 G_{kj}<0\quad(k\in I),\qquad G_{il}<0\quad(l\in J).
\end{equation}
Call these $i,j$ the missed lower and upper there.
On an edge two failed positive endpoints give a gap strictly
negative at both, using the missed lower of one and upper of
the other. A positive failure and a nonpositive corner also
contradict interpolation by \eqref{AA:miss}. At two nonpositive
endpoints every requested gap must vanish at both. Both are
flat and all requests are extreme, so either serves.

On a square order and reflect so $q=(a,b)$, $0<a\le b\le1/2$.
Call $00,01$ near and $10,11$ far. Both near corners are within
distance one. Suppose neither serves. If a requested gap is
nonpositive at both near corners, it is nonnegative at both far
corners since for $u=0,1$
\begin{equation}\label{AA:segment}
 q=a(1,u)+(1-a)\left(0,\frac{b-au}{1-a}\right).
\end{equation}
If both near corners are nonpositive this applies to all requested
gaps. At either far corner $0\le g\le1$ by adjacency and
$D_i+E_j\le g$ on every requested pair. Both corners serve,
since at $g=1$ there cannot be unit requested distances of
both kinds. At $g=0$ only extreme signs are needed.

If just one near corner $v$ is positive, use the far corner $c$
opposite $v$. Denote the other near corner by $w$. Write
\begin{equation}\label{AA:triangle}
 q=xw+yv+zc,\qquad z=a,\quad x=1-y-z\ge0,
\end{equation}
where $y=b$ if $w=00$ and $y=1-b$ otherwise.
As $y,z>0$, every gap in \eqref{AA:miss} at $v$ is strictly
positive at $c$. Thus $0<g(c)\le1$ by adjacency to $w$, and
all requested distances are strictly below $g(c)$. Both lines work.

\paragraph{Two positive near failures.}
Every requested pair with gap negative at both near corners
has both distances strictly below $g$ at both far corners by
\eqref{AA:segment}. Each missed label qualifies in such a pair by
matching it with the opposite miss from the other corner.
At most one requested label is left out. Indeed when either side
is a singleton every pair qualifies by \eqref{AA:miss}. Otherwise
both sides have size two. Coincident missed pairs include every
label with a common partner by \eqref{AA:miss}, and distinct ones
already use at least three labels. Thus a far corner with all
requested distances below one serves by using the broader list on
the side of a possible remaining label.

We exclude distances at least one at both far corners.
At a failed near corner no upper request $j$ can attain $A$,
since this would give $E_j=g+s_j>1$, and likewise no lower
request attains $B$. At a far corner $U_j-L_i<2$ on every
requested pair by distance from $q$. Thus $L_j-L_i$ and
$U_j-U_i$ are strictly below one.

There are at least three requested labels by rank. If one row
$r$ is spare, assume $I=\{i\}$ by reversal. Both near failures
have $L_r=A>L_i$. Since $L_r(q)\le L_i(q)$, \eqref{AA:segment}
gives $L_r<L_i$ at both far corners. Also $U_r=A+s_r>B+1$
at both near corners, above both requested uppers. Hence
$U_j-U_r<1$ at both far corners by adjacency.

Thus any distance at least one requires two requested rows
of the same kind. Each kind has at most two labels, since
a singleton opposite three would be extreme at both near corners
and could not be missed. The same pair cannot give such distances
at both far corners. Opposite orders violate the spread along
the far edge and equal orders give a difference at least one
at $(1,b)$, at distance $1-a$ from the tie at $q$.

After reversal we are left with two lowers $r,k$ and two uppers
$j,l$ satisfying
\[
 L_r-L_k\ge1\text{ at }10,\qquad U_j-U_l\ge1\text{ at }11.
\]
By adjacency $L_r\ge L_k$ at $00$ and $U_j\ge U_l$ at $01$.
Ties are impossible since both near corners miss a label on
each side and the opposite type cannot supply the extreme.
Thus $k,j$ are missed at $00,01$ respectively, and $G_{kj}$
is negative along the near edge. Hence $\partial_1 L_k>\partial_1 L_j$.
Comparing the displayed differences with their zero values at $q$
gives
\[
 \partial_1(L_r-L_k)\ge(1-b)/(1-a),\qquad
 \partial_1(L_j-L_l)\ge b/(1-a)
\]
since the second-coordinate contributions are at most $b$ and
$1-b$. Summing gives $\partial_1(L_r-L_l)>1$, impossible.

\subsection{Pure vertices and flat corners}\label{AA:pure}

At every even flat corner assign as its color one maximizing
lower label. At every odd flat corner use one minimizing upper
label. We show pure coverage even if we delete the pure direction
at any subset of the flat corners of a single color.
Mixed coverage is unchanged since a pure direction never serves
both signs. Take lower requests by reversal, so we only need
to consider deletions at flats of the pure plus parity.
All other flats retain coverage for $D_i<1$.

\paragraph{At most two free coordinates.}
A pure vertex over a fixed corner requires an open corner.
On an edge both endpoints have distance below one from $p$ and
at least one retains the required signs. On a square orient the
coordinates so $p=(a,b)$ with $0<a\le b\le1/2$. For $a<b$ the
adjacent corners $00,01$ are both within distance strictly below
one and one suffices. For $a=b<1/2$ the nearest corner $00$ works
unless affected. At the center we may take any affected corner
as $00$, if one exists.

If $00,11$ are both affected, the common color $r$ maximizes $L_r$
at both. For each requested lower $i$, $L_r-L_i$ is nonnegative
at both endpoints and nonpositive at $p$ on their open diagonal.
Hence both endpoint values vanish and both remaining lines serve.

If three unaffected corners fail at the center, each failure
needs $D_i=1$ for some requested $i$. The maximizing and missed
rows must both be requested and have complementary slope patterns,
the bits of that corner and its opposite, by saturation from a tie.
Since both diagonals occur, all four binary patterns are requested.
Then all gaps start at most $-1$ at $p$, so every corner has
$g\le0$. An open corner or a surviving pure plus suffices.

It remains to handle $a=b<1/2$ with just $00$ affected.
Suppose $01,10$ fail. Saturation as above gives two requested
lowers with slopes $10,01$, agreeing on the diagonal with
common slope one. A row $j$ attaining $B(00)$ has $D_j(00)\ge1$
and is unrequested since $2a<1$. The other three rows are
requested by rank. At $11$ the tied pair have distances at most
$1-a$ by comparison with every lower from $p$. If the third
requested lower $r$ is no higher than the pair at $00$, it is
at least as high at $11$, so $11$ works. Otherwise it attains
$A(00)$. Hence
\begin{equation}\label{AA:spare}
 L_j(11)-L_r(11)\le 2-s_j-g(00)\le1 .
\end{equation}
The tied rows exceed $r$ by at most $1-a$ at $11$. Only equality
in \eqref{AA:spare} could prevent coverage there. But then $j$ is
maximizing there and every $D$ is at most one, so $g(11)\le0$.
Thus $11$ is open or has the same pure plus parity, and serves.

\paragraph{Three free coordinates.}
All four lowers tie. Suppose the face has no open corner.
We will find two flat corners of the desired parity with different
colors. Reflect and order the free coordinates to get
$p=(a,b,c)$ with $0<a\le b\le c\le1/2$. The desired parity
may now be either one. At each corner $v$ take a pair $i,j$
realizing $g(v)$, using the assigned maximizing lower as first row
at every flat of the desired parity. Keep these choices through
any further reflections. The gain in $L_i-L_j$ from $p$ to $v$
is at least $1+g(v)$.

Consider first the four corners $000,100,010,001$.
At a corner $v$ the gain is at most the distance from $p$.
More precisely, in coordinate $l$ the first slope prefers bit
$v_l$ and the second prefers $1-v_l$. The loss from the distance
bound equals the sum of their absolute departures from these
bits, weighted by $|v_l-p_l|$, over all coordinates.
For each row assign a triple of majority bits among its preferences,
breaking ties arbitrarily. Let $n_l$ count mismatches between
preferences and assigned bits in coordinate $l$. Total loss is
at least $\sum_l p_l n_l$, since absolute error to a list of bits
is minimized by a majority value. The eight preferred triples are
all distinct. Each of the four rows can therefore match at most
one triple exactly, giving $\sum_l n_l\ge4$.

At the center the total loss is at least two from a total
distance of six, so all four corners are flat. By reflection
all eight corners are flat. If one first row with slopes $u_l$
were chosen throughout a parity, the gain at each corner would
be at most the sum of $u_l/2$ for one bits and $(1-u_l)/2$ for
zero bits. The average over that parity would be at most $3/4$,
impossible. Henceforth assume $a+c<1$.

If $n_2+n_3\ge2$, total loss is at least $2a+2b$ from
$3+2(a+b+c)$. Thus $c=1/2$ and all four tested corners are
flat. Otherwise erase coordinate one. Each projected pattern
occurs twice and at most one occurrence mismatches in projection.
Thus each pattern is assigned to a unique row, and one of the
pairs $\{000,100\}$ or $\{010,001\}$ has no projected mismatch.
The first would use the same ordered pair of rows and the second
would use reversed orders.

\paragraph{Reversed orders.}
Suppose $010,001$ use reversed orders. The common difference
changes by at least two over distance two, so both corners are
flat and the two rows have final slopes $10,01$. We claim
$000,011$ are flat too. Any pair involving one of those two
rows gains at most $a+c<1$ at $000$ and at most $a+1-b\le1$
at $011$, since one of the final two coordinates contributes
nonpositively. Hence $000$ uses the other two rows.

If either $000$ or $011$ is positive they cannot use the same
pair even up to order. Reversal violates distance two, and equal
orders preserve gain at least one at $(0,b,b)$, only $a+c-b$
from $p$. So $011$ uses one of the rows with final slopes $10,01$
and is flat. If $000$ is positive its two rows are strictly
ordered in every coordinate, since any two contributions total
at most one. Neither row can therefore have both a zero and a one.
But at $011$ the rows with final slopes $10,01$ cannot be used
together, since one contribution would be strictly negative.
Using just one requires equality in the bound $a+1-b$. The
nonpositive term must vanish and the other two terms must be
maximal. Thus if that row is first the other row has slopes
$100$, and if second the other row has slopes $011$. Both are
impossible. This proves the claim.

\paragraph{Finishing the color check.}
If $000,100$ use the same ordered pair then interpolation to
$(a,0,0)$ requires $b=c=1/2$, with the last slopes of those
two rows $00,11$. Neither can be used at $010,001$ since it would
limit gain to $a+1/2<1$. Those two corners must therefore use
the other pair in reversed orders, as equal orders would preserve
gain one or more at $(0,1/2,1/2)$.

Thus we have the four flats $000,011,010,001$ in the reversed
case. In the only remaining case $c=1/2$ and all four initial
corners are flat. Reflect the third coordinate and repeat.
If the reversed case occurs, work in that orientation. Otherwise
the two tests together again give $000,011,010,001$ flat.

A common first row of slopes $u$ at $000,011$ or at $010,001$
would bound the sum of the two gains by
\[
 2a(1-u_1)+b(1-u_2)+(1-b)u_2+c(1-u_3)+(1-c)u_3
 \le 2a+2-b-c\le2.
\]
Indeed allow each second row its best slope in every coordinate.
This is strict if $a<c$. If $a=b=c<1/2$ we are in the reversed
case, with different first rows already at $010,001$. Equality
for $000,011$ would force $u_2=u_3=1$, allowing gain at most $a$
at $000$. Consequently both pairs have distinct first rows.
This proves the desired assertion for either parity.

\subsection{Two covers with fewer directions}

\begin{proof}[Proof of Theorem~\ref{four}(a)]
Call a corner tied if $A$ or $B$ is attained by more than one
label. At positive corners let $P,N$ be the plus and minus lists
shared by both original lines. They are nonempty and disjoint.
For $0<g<1$ these are $D_i\le g$ and $E_j\le g$ respectively.
At $g=1$ they are $D_i<1$ and $E_j<1$. For $g>1$ the two lines coincide,
and these are $D_i\le1$ and $E_j\le1$. Let $T$ consist of
positive corners where one original line contains the other.
They include all corners of the adjustment and all $g>1$.
Select positive corners for reduction as follows. At a selected
corner in $T$ take only a containing original line, dropping any
adjustment. At a selected positive corner outside $T$ keep only
broad plus if $|N|\ge2$, only broad minus if $|P|\ge2$, and either
if both are singletons. If both had size two the lines would
coincide by disjointness.

\paragraph{First cover.}
Select the corners of $T$ of one parity. Delete the pure direction
at flats of one color. Leave all other choices unchanged.

\paragraph{Second cover.}
Choose a parity and either tied or untied status. Select all
corners of $T$ of the chosen parity, and all other positive
corners of that parity and status. At opposite-parity corners
of $T$ use the at most three directions in Lemma~\ref{AA:compat},
preserving both lines and all adjustments. Among flats of the
chosen parity and status, delete the pure direction at those of
one color. Make no other changes.

\paragraph{Pure vertices.}
Corners in $T$ retain coverage whenever all requested distances
are below one. Thus Section~\ref{AA:pure} already handles the
first cover and the three-free-coordinate case of the second.
Consider lower requests under the second cover. The corners
that can now miss such a request despite all its distances being
below one have a single parity and tie status. They are selected
positive corners outside $T$ and flats losing pure plus.

As before, a fixed corner works and on an edge an unaffected
endpoint works. On a square $p=(a,b)$ with $0<a\le b\le1/2$,
only $a=b$ remains. If at most one corner is affected the
single-corner proof in Section~\ref{AA:pure} still applies.
Indeed the only change it needs is $g(00)\ge0$ in \eqref{AA:spare},
and equality there still forces $00$ flat. In particular, at
the center, three unaffected failures force all gaps nonpositive,
leaving an open or a surviving pure plus corner.

Thus suppose opposite corners $00,11$ are affected with
$p=(a,a)$. We may always so orient since for $a<1/2$ the
nearest corner must be affected. Two flats are already handled
by color, so assume at least one is positive. Failure at $01,10$
again gives a requested pair with slopes $10,01$ tied along
the diagonal. At $00$ all requested distances are below one.
Otherwise we would be at the center with the other complementary
pair $00,11$ also requested, forcing all corners nonpositive.
The minimizing upper at $00$ is therefore unrequested.
The remaining three rows are requested. As in \eqref{AA:spare}
all three have distances below one also at $11$, since equality
would force both endpoints nonpositive.
Consequently at both ends the one unrequested row uniquely gives
$B$, since the other three uppers exceed $A$.
The third requested lower switches order against the tied pair,
since they agree at $p$ and a permanent tie on the diagonal would
violate rank on these three requests. Thus exactly one endpoint
has a tie, a contradiction.

\paragraph{Mixed vertices with saturation.}
Return to the diagonal argument in Section~\ref{AA:mixed}, assuming the tied
pair are lowers by reversal. At the positive serving endpoint
$w$ chosen there, a requested distance of one must come from an
upper, with $q$ central. If that endpoint lost coverage, reapply
the diagonal argument to this upper saturation. This gives a
positive serving corner on the other diagonal. It has opposite
parity and retains even the adjustments.

Otherwise all requested distances at $w$ are below one. Thus an
original line served, and only selection outside $T$ can lose
coverage. Removal of broad minus could only matter with a sole
requested lower, since it would imply $I\subseteq P$ and $|P|=1$.
We have two tied lowers, so broad plus was removed. Then
$J\subseteq N$ and $|N|=1$, giving $J=\{j\}$ with $U_j(w)=B(w)$.
A loss requires $0<g(w)<1$ and $D_i(w)>g(w)$ for some requested
lower $i$. So $G_{ij}(w)<0$. There is also a positive requested
gap at $w$ by choice. This forces a third requested lower,
since the tied pair agree at $w$.

At the other diagonal endpoint $G_{ij}>0$ by interpolation.
All three lower distances are strictly below one at both endpoints
by Section~\ref{AA:mixed}. Thus $j$ uniquely gives $B$ at each, and broad
plus serves at the other endpoint. The order of the third lower
against the tied pair switches strictly by their tie at $q$ and
the opposite gap signs at $w$. Thus the other endpoint differs
in tie status and cannot lose the original line.

\paragraph{Remaining mixed vertices.}
The argument without saturation in Section~\ref{AA:mixed} uses only original
lines at positive corners and the two extreme signs at flats.
If coverage is lost, it is at a selected corner $w$ outside $T$,
in the second cover. Reverse if needed so broad plus served
there and was dropped. As before $J=\{j\}$ with $U_j(w)=B(w)$,
and for some requested $i$
\[
 G_{ij}(w)\le0,\qquad\text{with equality possible only at }g(w)=1 .
\]
A fixed $q$ cannot lose coverage. At a corner $v$ within distance
one of $q$ where none of the original choices served,
$G_{kj}(v)\le0$ for all $k\in I$, strictly for at least one $k$.
Indeed this follows from \eqref{AA:miss} at a positive corner.
At a flat, zero for all would have served.

On an edge the other endpoint $v$ retains all original choices.
Interpolation forces $G_{ij}(w)=G_{ij}(q)=0$. Thus $g(q)=0$,
but a gap attaining $g(w)=1$ is nonnegative at $v$ and hence
positive at $q$.

On a square prefer a near original choice if available. Otherwise
if both near corners are nonpositive, both far corners originally
serve and one retains its choices. If a positive near failure
occurs, take the serving far corner supplied by Section~\ref{AA:mixed}.
For a sole upper $j$ all $G_{kj}$ there are strictly positive,
by \eqref{AA:triangle} opposite a single positive failure, or
\eqref{AA:segment} for two positive failures. Thus the choice cannot
be lost there.

We are left with a near $w$. In \eqref{AA:triangle} take $v$ the
other near corner and $c$ opposite $v$. Both retain all original
choices. Thus $G_{ij}(c)\ge0$. If $G_{kj}(c)<0$ for some
$k\in I$, the triangle gives $G_{kj}(w)>0$ and adjacency gives
$G_{kj}(c)>-1$. Hence the requests are compatible at $c$.

If $G_{ij}(c)=0$, then $g(q)=G_{ij}(q)=0$ and $x=0$.
Indeed $x>0$ would force $G_{ij}(w)=0$, so a gap attaining
$g(w)=1$ would be nonnegative at both neighbors and positive
at $q$. With $x=0$, all $G_{kj}(c)$ are nonnegative and one
is strictly positive by the signs at $v$. In either case
$g(c)>0$ and $E_j(c)<g(c)$. Thus $c\in T$ suffices by the three
directions. Outside $T$, $g(c)\le1$, and in the zero case
$D_k(c)\le g(c)$ for every $k$, so broad plus serves.

Finally suppose $G_{ij}(c)>0$ outside $T$. Then $i\in P(c)$
and $j\in N(c)$. Failure of broad plus needs $D_k(c)\ge1$,
strictly above one for $g(c)=1$. Thus $G_{kj}(c)<0$ and
$G_{kj}(w)>0$. At $w$ both $L_i,L_j$ are strictly below $L_k$.
Hence neither beats it by one at $c$ by adjacency. The fourth
row must attain $A(c)$. Thus every plus sign of broad plus
is shared, since $k$ is missing and $j$ has a shared minus sign.
This places $c$ in $T$ after all, a contradiction.

\paragraph{Count.}
Average uniformly over parities, four colors and, where applicable,
two tie statuses. The first cover saves at least $|T|/2+f_0/4$
on average. For the second, the savings in $T$ on the chosen
parity pay on average for the extra directions on the other.
Thus its average saving is at least $(h-|T|)/4+f_0/16$.
The best choice saves at least a third of the first average plus
two thirds of the second, namely $h/6+f_0/8$.
Integrality and Lemma~\ref{Z:open} give the conclusion, since a
parallelotope needs $2^d$ directions.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}